\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=159mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{13,68,85}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Wenxuan Chen},pdflang={en},
 pdftitle={Prime power estimates and the generalized Riemann hypothesis for abelian surfaces},
 pdfsubject={Arithmetic geometry and zeros of Hasse--Weil L-functions}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Frob}{Frob}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\GSp}{GSp}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\NS}{NS}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\LARGE\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip7pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Prime power estimates for abelian surfaces]{Prime power estimates and the generalized\\
Riemann hypothesis for abelian surfaces}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{21 December 2026, revised 23 December 2026}
\begin{document}
\begin{abstract}
For every abelian surface over a totally real number field, we prove
that the completed $L$-function of its first cohomology is entire and
satisfies the generalized Riemann hypothesis. This includes surfaces
with geometric endomorphism ring $\mathbb Z$. Passing to Jacobians
gives the same result for every smooth projective geometrically
connected curve of genus two over such a field. Our proof for
$H^1$ of a single surface is independent of Goel's results. It combines the
Frobenius comparison and prime power estimate from our companion
paper on mixed powers with the potential modularity theorem of
Boxer, Calegari, Gee and Pilloni.

For products of two abelian surfaces over a totally real field, we
use Goel's continuation theorem. In each cohomological degree, we
divide the completed $L$-function in unitary normalization by the
completed Dedekind zeta function raised to the multiplicity of the
invariants. The quotient is entire and all its zeros lie on
$\Re s=1/2$. We also treat
the symmetric cube of the first cohomology, the third cohomology of
products of powers of two surfaces, and low cohomological degrees
of Weil restrictions.

We exclude poles on the critical line by bounding the real part of
the negative logarithmic derivative as we approach the line from
the right. Independently of the arithmetic estimate, we give
equivalent criteria in terms of finite sums over primes. For curves
of genus two, one criterion uses point counts over residue fields
and their quadratic extensions. At each positive integer scale it
requires evaluating a single sum at a prescribed frequency.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\section{Introduction}\label{in:section}

Let $C$ be a smooth projective geometrically connected curve of genus
two over a totally real number field $F$. At a place $v$ of good
reduction write $q_v$ for the size of the residue field, and put
\[
 a_{v,j}=q_v^j+1-\#C(\F_{q_v^j}) .
\]
The first two numbers $a_{v,1}$ and $a_{v,2}$ determine the local
polynomial of degree four. We will use them in two ways. The
Frobenius estimates in the companion paper \cite{Mixed} bound a
trigonometric sum formed from these numbers. A separate analytic
criterion determines exactly which limiting property of the sums
suffices for the zero statement. Both arguments must distinguish
a zero on the critical line from a pole there.

\subsection{Results for abelian surfaces}

Put $\Gamma_k=\Gal(\bar k/k)$ for a number field $k$. We write
$H^r(Y)$ for geometric \'etale cohomology with
$\overline{\Q}_\ell$ coefficients, and use geometric Frobenius in
Euler factors. The arithmetic argument $s_{\rm ar}$ and the unitary
argument $s$ are related by $s_{\rm ar}=s+r/2$ for weight $r$. Write
$\Lambda_k(M,s)$ for the product of all local factors of $M$ at
$s_{\rm ar}=s+r/2$, including those at infinity, continued from
$\Re s>1$. We put conductor powers in the functional equation.
Thus $Z_k(s)=\Lambda_k(\mathbf1,s)$ is the completed Dedekind zeta
function with its simple poles at $0$ and $1$.

\begin{theorem}\label{in:curve}
For every abelian surface $A$ over a totally real number field $F$,
the completed function of $H^1(A)$ is entire and all its zeros have
$\Re s_{\rm ar}=1$. The same holds for $H^1(C)$ for every curve
$C/F$ as above.
\end{theorem}

In particular the theorem applies when $\End_{\bar F}(A)=\Z$.
In that case real multiplication cannot separate the degree four
Euler polynomial into two quadratic factors attached to a fixed
real quadratic field. Section~\ref{ex:section} gives an example in
which two good primes suffice to verify the endomorphism hypothesis.

For a pure representation $M$ of weight $r$ occurring below, including
any indicated twist, put
\begin{equation}\label{in:mult}
 e(M)=
 \begin{cases}
   \dim_{\overline{\Q}_\ell} M(r/2)^{\Gamma_k},& r\text{ even},\\
   0,& r\text{ odd}.
 \end{cases}
\end{equation}
Our conclusions for higher degrees concern the quotient
\begin{equation}\label{in:quot}
 \mathcal L_k(M,s)=\Lambda_k(M,s)/Z_k(s)^{e(M)} .
\end{equation}

\begin{theorem}\label{in:product}
Let $F$ be totally real, and let $k$ be obtained from $F$ by a
finite tower of cyclic extensions, possibly empty. Let $A,B$ be
abelian surfaces over $k$, each geometrically isogenous to a surface
over $F$. They may be equal. For $X=A$ or $A\times B$, take
$M=H^r(X)$ or any individual K\"unneth term in that degree. One
may tensor $M$ with any character of finite order of $\Gamma_k$.

The quotient \eqref{in:quot} is entire and all its zeros have
$\Re s=1/2$. The original completed function has all its zeros on
the same line. Its only possible poles in the arithmetic variable
are at $r/2$ and $1+r/2$, each of order $e(M)$. Order zero at
either endpoint means that the value there is finite and nonzero.

These assertions hold more generally for the products of
Definition~\ref{ct:products}, in every degree and for the individual
terms \eqref{ct:kunneth}, with any finite image twist satisfying
\eqref{ct:induction}.
\end{theorem}

In particular, the theorem gives a comparison of multiplicities at
every zero of $Z_k$. For example, in the middle degree of $A\times B$
there are $70$ dimensions. When the two standard symplectic groups
act independently, the multiplicity in \eqref{in:quot} is $3$.
For the square of a surface with full symplectic group it is $6$.
We compute the five K\"unneth contributions in
Section~\ref{fa:examples}.

The same argument treats factors that one can extract
meromorphically from these functions. Write $V_A=H^1(A)$,
$\mathbf L=\overline{\Q}_\ell(-1)$ and
$P_A=\ker(\bigwedge^2 V_A\to\mathbf L)$, using a polarization over
$k$. Here are some of the resulting functions. The dimensions
precede any twist. The last column gives the real part in the
arithmetic variable.
\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Representation & Dimension & Weight & Critical line\\
\midrule
$V_A\otimes V_B$ & $16$ & $2$ & $3/2$\\
$\Sym^2 V_A$ & $10$ & $2$ & $3/2$\\
$V_A\otimes P_B$ & $20$ & $3$ & $2$\\
$P_A\otimes P_B$ & $25$ & $4$ & $5/2$\\
$\Sym^3 V_A$ & $20$ & $3$ & $2$\\
$\Sym^2 V_A\otimes V_B$ & $40$ & $3$ & $2$\\
\bottomrule
\end{tabular}
\end{center}
The first four rows follow in Section~\ref{fa:section}. For the
last two rows Theorem~\ref{cu:main} supplies a further continuation
argument. It also treats $H^3(A^a\times B^b)$ for arbitrary
nonnegative $a,b$. Theorem~\ref{wr:main} gives a family of unbounded
dimension in degrees one and two, using Weil restrictions of surfaces
and elliptic curves defined over different totally real fields.

\subsection{The proof and its inputs}

Boxer, Calegari, Gee and Pilloni \cite[Theorem~9.3.1]{BCGP}
prove potential modularity and give the meromorphic continuation and
functional equation for an abelian surface over a totally real field.
Goel \cite[Theorem~C]{GoelAS} proves the corresponding analytic
statements for products in a range that includes two arbitrary
surfaces and gives the orders at the endpoints. In these arguments
descent can write a completed function as a product with negative
integer exponents. A zero of a denominator on the critical line
can therefore give a pole of the descended function.

Our starting point for the arithmetic estimate is the construction
in the companion paper \cite{Mixed}, based on \cite{OA}. We use
the simultaneous comparison with Frobenius and the inequality in
the proof of \cite[Theorem~16.2]{Mixed}, before the final inversion
of the prime sums. Proposition~\ref{ar:frame} specifies the data
and the inequality. For the multiplicity in even weight we also use
the identification of invariant spaces in
Proposition~\ref{ar:comparison}. All applications of that comparison
here have geometric simple factors of dimension at most two.
The identification in odd weight has a shorter proof
(Proposition~\ref{ar:odd}). In particular, Theorem~\ref{in:curve}
uses the first comparison together with \cite{BCGP}.

There is a reason for keeping the estimate before inversion.
For the partial Euler product $F_M^S$ after division by the
invariant zeta factors, we obtain
\[
 \Re\!\left(-\frac{(F_M^S)'}{F_M^S}\right)(1/2+\sigma+it)
          \le C_M\log(2+\sigma+|t|)\qquad(\sigma>0).
\]
A pole of order $h$ at $1/2+it$ would contribute
$h/\sigma+O(1)$ to the left side. Holomorphy and nonvanishing in
the open half-plane alone would allow such a pole.
Lemma~\ref{an:boundary} proves the displayed bound by applying the
Poisson integral to finite sums along a sequence of lengths common
to all frequencies $t$. The sequence may be sparse. In using
an identity of completed functions to isolate a summand, we obtain
the inequality on the summand itself, where every representation
multiplicity is nonnegative.

The earlier treatment of elliptic curves in \cite[Proposition~8.4
and \S12]{Joint} also uses a bound at the critical line.
For related applications of prime power inequalities to weight two
newforms and to elliptic curves over totally real and CM fields,
see \cite{Weight,GoelEC}. In the real multiplication setting
\cite{GoelRM} the chosen field of endomorphisms gives invariant
planes. Here the Frobenius comparison applies to the full
four-dimensional representation, with no such choice.

\subsection{Tests using finite sums}

We also ask what can be proved about a completed function from its
coefficients without invoking the arithmetic estimate of
\cite{Mixed}. For a genus two curve as above omit a fixed finite
set of places containing the bad ones. With $w_X^0(u)=(1-u/X)_+$
put
\begin{equation}\label{in:count}
 S_X(t)=\sum_v\sum_{j=1}^2
 w_X^0(j\log q_v)\frac{(\log q_v)a_{v,j}}{q_v^j}
                   \cos(jt\log q_v).
\end{equation}

\begin{theorem}\label{in:counts}
The assertion of Theorem~\ref{in:curve} for $C$ is equivalent to
\begin{equation}\label{in:test}
 \liminf_{\substack{X\to\infty\\ X\in\Z}}
  \frac{1}{X}\int_{m-2}^{m+2}
       \max\{0,S_X(t)\}^2\,dt=0\qquad(m\in\Z).
\end{equation}
Each interval may use its own subsequence. A second equivalence
uses one real evaluation per positive integer $X$, with a smoothed
weight and a prescribed frequency, as in
Theorem~\ref{pc:moving}.
\end{theorem}

The sign in \eqref{in:test} retains the contribution from poles on
the line and discards that from zeros there. A zero off the line
produces large contributions of both signs. Section~\ref{wi:section}
proves this for triangular sums, and Section~\ref{gd:section}
gives an exact exponential rate for the smoothed sums, without a
growth hypothesis in the critical strip. The point count formulas
and the correction for dropping the quadratic extension appear in
Section~\ref{pc:section}. Finally, Section~\ref{ph:section} gives a
criterion that starts in the half-plane of absolute convergence.
It tests the existence of a reflected entire continuation as well
as the location of its zeros.
\section{A bound up to the critical line}\label{an:section}

Let $F$ be holomorphic and nonvanishing in $\Re s>1$. Suppose that
\begin{equation}\label{an:series}
 -\frac{F'}{F}(s)=\sum_{u>0} b_u e^{-us}
 \qquad (\Re s>1)
\end{equation}
converges absolutely there. The frequencies are positive reals, with
only finitely many in each $(0,Y]$. Combine equal frequencies before
taking the sum. The empty sum is allowed.

\begin{lemma}\label{an:boundary}
Suppose there are $X_n>0$ tending to infinity and $C>0$ such that
for every $n$ and every real $t$,
\begin{equation}\label{an:one}
 \Re\sum_{0<u<X_n}
    \left(1-\frac{u}{X_n}\right)b_u e^{-(1/2+it)u}
                 \le C\log(2+|t|).
\end{equation}
Then $F$ extends to a holomorphic, nonvanishing function on
$\Re s>1/2$. For $\sigma>0$ one has
\begin{equation}\label{an:interior}
 \Re\left(-\frac{F'}{F}\right)(1/2+\sigma+it)
                \le C'\log(2+\sigma+|t|),
\end{equation}
where $C'$ depends only on $C$. At every point of $\Re s=1/2$
where $F$ has a meromorphic continuation, that continuation is
holomorphic.
\end{lemma}

\begin{proof}
Put
\[
 D_n(z)=\sum_{0<u<X_n}(1-u/X_n)b_u e^{-u/2}e^{-uz},
 \qquad P_\sigma(y)=\frac{\sigma}{\pi(\sigma^2+y^2)}.
\]
The Fourier transform of $P_\sigma$ at $u$ is $e^{-\sigma|u|}$.
All the frequencies of $D_n$ have the same sign. Applying the
Poisson integral to the finite sum gives
\begin{align*}
 \Re D_n(\sigma+it)
 &=\int_\R P_\sigma(y)\Re D_n(i(t-y))\,dy \\
 &\le C\log(2+|t|+\sigma)
       +C\int_\R\frac{\log(1+|v|)}{\pi(1+v^2)}\,dv .
\end{align*}
Here we used \eqref{an:one} at the same length throughout the integral.
The final integral is finite.

The functions $\exp D_n$ form a locally bounded family on $\Re z>0$.
On $\Re z>1/2$, absolute convergence in \eqref{an:series} gives
$D_n(z)\to -F'(1/2+z)/F(1/2+z)$. Montel's theorem and uniqueness
therefore give locally uniform convergence of $\exp D_n$ throughout
$\Re z>0$ to a holomorphic function $E$. Since $E(1)\ne0$, Hurwitz's
theorem gives $E(z)\ne0$ everywhere in this half-plane. Now
$D_n'\to E'/E$ locally uniformly. Integrating from $1$ and using
convergence of $D_n(1)$ gives a holomorphic limit $D$ for $D_n$
itself, with the same upper bound on its real part.

The formula
\[
 F(1/2+z)=F(3/2)\exp\left(-\int_1^z D(w)\,dw\right)
\]
defines the claimed continuation, since the half-plane is simply
connected and both sides agree for $\Re z>1/2$. This proves
\eqref{an:interior}. At a pole of order $h>0$ at $s_0=1/2+it$ we
would have
\[
 \Re(-F'/F)(s_0+\sigma)=h/\sigma+O_{s_0}(1)
 \qquad(\sigma\downarrow0),
\]
contrary to \eqref{an:interior}. A zero gives the opposite sign.
\end{proof}

\begin{proposition}[Transfer to completed functions]\label{an:transfer}
Let $Z_k$ be the completed Dedekind zeta function of a number field,
with its two poles retained. Let $\Lambda,\Lambda^*$ be nonzero
meromorphic functions on $\C$ satisfying
$\Lambda(s)=\varepsilon(s)\Lambda^*(1-s)$ with $\varepsilon$ entire
and nowhere zero. Suppose that, for some integer $e\ge0$, on $\Re s>1$
\begin{equation}\label{an:units}
 \frac{\Lambda(s)}{Z_k(s)^e}=U(s)F(s),\qquad
 \frac{\Lambda^*(s)}{Z_k(s)^e}=U^*(s)F^*(s),
\end{equation}
where $U,U^*$ are holomorphic and nowhere zero on $\Re s>0$. If
$F,F^*$ each satisfy Lemma~\ref{an:boundary}, both quotients in
\eqref{an:units} are entire and have all their zeros on $\Re s=1/2$.
If $e=0$ or all zeros of $Z_k$ lie on that line, the same zero
statement holds for $\Lambda$ and $\Lambda^*$. Their only possible
poles are at $0$ and $1$, each of order exactly $e$, where order zero
means regular and nonzero.
\end{proposition}

\begin{proof}
By the meromorphic identity theorem, each quotient is holomorphic
and nonzero on $\Re s>1/2$. Near a point on the line, the left side
of \eqref{an:units} divided by the corresponding unit provides the
meromorphic continuation required in Lemma~\ref{an:boundary}. This
works even at a zero of $Z_k$. Thus the quotients are holomorphic
on the line. The functional equations carry the assertion for the
open right half-plane to the open left half-plane, exchanging the
two quotients. Multiplication by $Z_k^e$ gives the assertion about the
original functions, including the orders at the two endpoints.
\end{proof}

The proof only needs a common sequence in $t$ for each of the two
functions separately. The distinction between a quotient and its
numerator will matter when there are invariants. In particular, if $Z_k$ vanishes to
order $m$ on the line, each numerator in \eqref{an:units} vanishes
there to order at least $em$.

\subsection{The scalar term in the arithmetic estimate}

Fix a cofinite set $\mathcal P$ of rational primes and set
\begin{equation}\label{an:scalarG}
 G(X)=8(\cosh(X/2)-1)-
 \sum_{p\in\mathcal P}\sum_{j\ge1}
     (\log p)p^{-j/2}(X-j\log p)_+ ,
 \qquad X\ge0,
\end{equation}
where $y_+=\max(y,0)$. We give the argument for choosing the lengths
in \cite[Lemma~16.6]{Mixed}, since the uniformity in \eqref{an:one}
depends on this choice.

\begin{lemma}\label{an:landau}
Suppose that $H$ is locally integrable on $[0,\infty)$, is eventually
nonnegative and has a Laplace transform absolutely convergent in
some right half-plane. If the transform continues analytically along
the real axis to every positive real point, its integral converges
absolutely on $\Re z>0$.
\end{lemma}

\begin{proof}
Removing a bounded initial segment changes the transform by an entire
function. For the nonnegative tail, suppose that the abscissa of
convergence $\beta$ is positive. Analyticity at $\beta$ gives a real
$z_1>\beta$ so close to $\beta$ that the Taylor series about $z_1$
converges at a real $z_2<\beta$. Its terms at $z_2$ are
\[
 \frac{(z_1-z_2)^j}{j!}
     \int_{X_0}^\infty X^j H(X)e^{-z_1X}\,dX\ge0 .
\]
Differentiation follows by convergence at a slightly smaller real
point. Monotone convergence now gives convergence of the integral
at $z_2$, a contradiction.
\end{proof}

\begin{lemma}\label{an:scalar}
There exist $C_0>0$ and a sequence $X_n\ge1$ tending to infinity
such that $G(X_n)\le C_0X_n$. Both depend only on $\mathcal P$.
\end{lemma}

\begin{proof}
For $\Re z>1/2$ direct integration gives
\begin{equation}\label{an:laplace}
 z^2\int_0^\infty G(X)e^{-zX}\,dX
 =\frac{2z}{z^2-1/4}+\frac{\zeta'}{\zeta}(1/2+z)
     +\sum_{p\notin\mathcal P}\frac{\log p}{p^{1/2+z}-1}
 =:A(z).
\end{equation}
Indeed the transform of $(X-u)_+$ is $e^{-uz}/z^2$. The right
side is regular near every real $z\ge0$. At $z=1/2$ the first two
terms have residues $1$ and $-1$. For $1/2\le s<1$ the alternating
series gives $(1-2^{1-s})\zeta(s)>0$, and $\zeta(s)>0$ for $s>1$.

Choose $C_0>\max(0,A(0))$. If $G(X)-C_0X$ were eventually positive,
Lemma~\ref{an:landau} would give convergence of its transform at
every real $\sigma>0$. Multiplying by $\sigma^2$ and letting
$\sigma\downarrow0$, the bounded initial segment contributes zero in
the limit and the tail contributes a nonnegative quantity. This would
give $A(0)-C_0\ge0$. Thus arbitrarily large $X$ have the required
property.
\end{proof}
\section{The arithmetic input and descent to the ground field}
\label{ar:section}

The proof uses the estimate for a finite sum in the companion paper
\cite[(16.15)]{Mixed}. Proposition~\ref{ar:frame} records that
estimate and the local comparison for the same family of matrices.
We pass to the ground field while keeping the truncation and
the modulation intact. The exponent of the zeta factor is then a
dimension of invariants for a compact group. In odd weight we can
compute it directly. In even weight we use the comparison on finite
components in \cite[Theorem~19.3]{Mixed}.

\subsection{The local matrices and the finite sum}

Let $k$ be a number field, embedded in $\overline{\Q}$, and put
$\Gamma_k=\Gal(\overline{\Q}/k)$. Let $Y=\prod_i Y_i$ be a product
of polarized abelian varieties over $k$, allowing repeated factors.
Take $A/\Q$ to be $\Res_{k/\Q}Y$, with the product polarization,
possibly enlarged by auxiliary factors. In particular we include
the auxiliary CM elliptic curves with their conjugates when required
by \cite[\S17]{Mixed}. We take $\dim A=g>0$. An auxiliary elliptic
curve with its degree zero cohomology suffices if only finite
representations are needed. Fix $\overline{\Q}_\ell\simeq\C$ and write
\[
 V=V_\ell A\otimes_{\Q_\ell}\C,\qquad
 D=\End^0_{\overline{\Q}}(A),
\]
using the covariant rational Tate module and the alternating form
from the polarization. Write $\rho_\ell$ for its Galois action and
$\chi_\ell$ for the cyclotomic character.

Choose a finite Galois extension $L/\Q$ containing $k$, the fields
of definition of the geometric endomorphisms and of the isogeny
decomposition, the normal closures of the centres of the simple
endomorphism algebras and the other finite data in
\cite[\S\S15, 17]{Mixed}. Include $\Q(\mathrm i)$ and the fields
cut out by all the finite twists in use. Set
\[
 \Sigma=\Gal(L/\Q),\qquad \Sigma'=\Gal(L/k),\qquad
 C=Z_{\operatorname{Sp}(V)}(D).
\]
The group
\[
 \mathcal N=\{(u,a)\in\operatorname{Sp}(V)\times\Sigma:
      udu^{-1}=a(d)\ \text{for all }d\in D\}
\]
has label map $\lambda:(u,a)\mapsto a$ with kernel $C$, identified with
the pairs $(u,1)$. A prime on a subgroup of $\mathcal N$ will
denote the inverse image in that subgroup of $\Sigma'$.
All choices of fields and factors are made before invoking the input.

Let $\mathcal P$ be a cofinite set of rational primes, omitting
$\ell$, primes ramified in $L$, all primes of bad reduction for
the data, and any further finite set excluded in the construction.
For a place $w$ of $L$ above $p\in\mathcal P$, take a lift
$\phi_w$ of arithmetic Frobenius at the \emph{rational} prime $p$
using a place above $w$. Write
\[
 T_w=(p^{-1/2}\rho_\ell(\phi_w),\phi_w|_L)\in\mathcal N .
\]
The multiplier before normalization is $p$. We use the positive
real square root throughout the local calculations.

For probability laws $\mu_p$ of elements $y_p$ in a common compact
subgroup of $\mathcal N$, let
\[
 K=\overline{\langle\,\operatorname{supp}\mu_p:
                        p\in\mathcal P\,\rangle}.
\]
For a continuous finite dimensional unitary representation $U$ of
$K$, write $\mathbb E_p$ for integration against $\mu_p$ and put
\begin{equation}\label{ar:B}
 B_{U,t}(X)=
 \sum_{\substack{p\in\mathcal P,\ a\ge1\\ a\log p<X}}
 (X-a\log p)(\log p)\,p^{-a(1/2+\mathrm i t)}
                   \mathbb E_p U(y_p^a).
\end{equation}
This is a matrix. We use $G(X)$ from \eqref{an:scalarG} for this
same set of primes.

\begin{proposition}[Local comparison and finite sums]\label{ar:frame}
For the data above there are $\mathcal P$ and laws $\mu_p$ as
above with the following properties.
\begin{enumerate}
\item For every $p\in\mathcal P$, almost every $y_p$ has the form
$cT_wc^{-1}$ for some $w\mid p$ and some $c\in C$. The same $w,c$
work for all powers at that evaluation.
\item For every nontrivial irreducible unitary representation $\pi$
of $K$, of dimension $d_\pi$, there is an orthonormal basis such
that for each of its vectors $b$,
\begin{equation}\label{ar:diagonal}
 \frac{\epsilon_\pi^2}{16d_\pi}
       \Re\langle b,B_{\pi,t}(X)b\rangle
 \le \tfrac12 G(X)+C_\pi X\log(2+|t|)
 \qquad(X\ge1,\ t\in\R).
\end{equation}
Here the inner product is linear in its second argument,
$\epsilon_\pi>0$ and $C_\pi\ge0$ are independent of $X,t$,
and one pair of constants works for the whole basis.
\end{enumerate}
\end{proposition}

\begin{proof}
We apply \cite[Propositions~14.1 and 15.2, pp.~122 and 133]{Mixed}.
The first supplies the full symplectic frame with the finite label,
satisfying Definition~16.1 (p.~134) there. In its compact matrix coordinates the shift by $a\log p$
acts by right multiplication by the $a$th power of the same
measured pair. The integrated cost bound in that definition applies
to affine tests in the real entries and the label indicators,
uniformly in the band position and thickness. The construction uses
the restriction families of \cite[Chs.~4--9]{OA}.
Proposition~15.2 gives the first assertion,
including the centralizer condition on the conjugator.

To see which case of the estimate applies, represent the compact
symplectic group times $\Sigma$ faithfully by the sum of the
standard representation and the regular representation of
$\Sigma$. For fixed $p$, the first assertion puts the characteristic
polynomial in a finite set almost surely. Its roots are algebraic
by good reduction and the finiteness of the label. Membership in
this finite set of polynomials is closed, hence holds on the entire
support. Thus any three distinct retained primes meet the eigenvalue
hypothesis of \cite[Theorem~16.2(ii), p.~134]{Mixed}. The stabilizer in
that case is trivial, so every irreducible representation of the
group $K$ just defined is allowed. The second assertion is precisely
\cite[(16.15), p.~142]{Mixed} in the proof of that theorem.
The finite list of coordinate polynomials for the basis vectors
admits a common sampling parameter by Lemma~16.5 (p.~140) there. In
particular the parameter is chosen before the modulation by $t$.
For the application of these results to a whole abelian variety
in arbitrary dimension, see also the beginning of the proof of
\cite[Corollary~21.1, p.~158]{Mixed}.
\end{proof}

The label map $K\to\Sigma$ is onto. Indeed the image meets every
conjugacy class by the first assertion and Chebotarev's theorem.
If the image were a proper subgroup, every element of $\Sigma$
would fix at least one coset of this subgroup, and the identity
would fix more than one. The average number of fixed cosets is
one by transitivity. This proves surjectivity, and identifies the
$K$-set $K/K'$ with $\Sigma/\Sigma'$.

\begin{lemma}\label{ar:trace}
For the laws in Proposition~\ref{ar:frame}, if $U^K=0$, there are
constants
$a_U,C_U\ge0$, with $a_U>0$ when $U\ne0$, such that
\begin{equation}\label{ar:allX}
 \Re\Tr B_{U,t}(X)\le a_U G(X)+C_U X\log(2+|t|)
       \qquad(X\ge1,\ t\in\R).
\end{equation}
There is a sequence $X_n\to\infty$ with $X_n\ge1$, depending
only on $\mathcal P$, for which
\begin{equation}\label{ar:sequence}
 \frac{1}{X_n}\Re\Tr B_{U,t}(X_n)\le C'_U\log(2+|t|)
       \qquad(n\ge1,\ t\in\R).
\end{equation}
\end{lemma}
\begin{proof}
Sum \eqref{ar:diagonal} over the basis and multiply by
$16d_\pi/\epsilon_\pi^2$. The coefficient of $G(X)$ becomes
$8d_\pi^2/\epsilon_\pi^2$. Now sum with the nonnegative
multiplicities of the irreducible constituents of $U$.
Only nontrivial constituents occur. Apply Lemma~\ref{an:scalar}
to this same $\mathcal P$ and use $G(X_n)\le C_0X_n$.
\end{proof}

\subsection{The representation before induction}

Take geometric Frobenius on cohomology. As a first example let
\begin{equation}\label{ar:modules}
 M=\left(\bigotimes_i H^{r_i}(Y_i)\right)\otimes\tau,\qquad
 W=\left(\bigotimes_i\bigwedge^{r_i} e_i V\right)\otimes\tau^\vee,
 \qquad r=\sum_i r_i ,
\end{equation}
where $\tau$ is any continuous finite image representation of
$\Gamma_k$, viewed through $\Sigma'$. Here $e_i\in D$ projects to
$Y_i$ at the chosen embedding of $k$ in $\overline{\Q}$. The
projectors are fixed by $\Sigma'$ and self-adjoint for the product
polarization. Thus $\mathcal N'$ acts on each $e_i V$, preserving
its alternating form. In particular $W$ is an algebraic
representation of $\mathcal N'$.

More generally we allow direct sums of one weight, tensor powers
of the first cohomology spaces of total degree $r$, and images of
idempotents on the covariant side commuting with $\mathcal N'$,
taking the transpose idempotents on the dual spaces on the
cohomology side. This includes symmetric and exterior powers,
permutation projectors and the primitive summands cut out by the
polarizations. The full $H^r$ of a product can also be obtained
by taking the $r$th exterior power of the direct sum. Throughout,
$W$ denotes the covariant space corresponding to $M$ in this
sense. Define
\[
 m_K=\dim W^{K'},\qquad W_0=W\ominus W^{K'},\qquad
 I=\Ind_{K'}^K W_0
\]
using an invariant Hermitian metric on $W|_{K'}$. By Frobenius
reciprocity $I^K=0$. Removing the fixed space before induction
subtracts $m_K$ from the trace at each place of $k$. Equivalently
the removed representation of $K$ is $m_K$ copies of the
permutation representation on $K/K'$.

Let $S$ consist of the archimedean places of $k$ and all places
above rational primes outside $\mathcal P$. For $v\notin S$ put
\[
 q_v=Nv,\qquad T_v=q_v^{-r/2}\rho_M(\Frob_v),
\]
where $\rho_M$ denotes the Galois action on $M$ and $\Frob_v$ is
geometric Frobenius. The subscript $v$ here refers to the original
cohomology space, while $T_w$ in the input acts on $V$ and carries
a label.

\begin{lemma}\label{ar:orbits}
For each $p\in\mathcal P$ and almost every $y=y_p$ the following
identity holds for all $a\ge1$, with $f_v=[\kappa(v):\mathbb F_p]$:
\begin{equation}\label{ar:coeff}
 (\log p)\Tr I(y^a)=
 \sum_{\substack{v\mid p\\f_v\mid a}}(\log q_v)
     \big(\Tr T_v^{a/f_v}-m_K\big).
\end{equation}
For each $v\mid p$ there is an element of $K'$ acting on $W$ with
the same characteristic polynomial as $T_v$.
\end{lemma}

\begin{proof}
We give the computation of \cite[(20.1)--(20.4), pp.~156--157]{Mixed} with
the projectors and the integer $m_K$ retained. Fix a value
$y=cT_wc^{-1}$ as in Proposition~\ref{ar:frame}. Write $\sigma$
for its label. The orbits of $y$ on $K/K'$ are the orbits of
$\langle\sigma\rangle$ on $\Sigma/\Sigma'$. An orbit represented
by $xK'$ with label $b=\lambda(x)$ corresponds to
$v=(b^{-1}w)|_k$. Indeed the decomposition group of $w$ over $p$
is $\langle\sigma\rangle$, and the places of $L$ over a given $v$
form one $\Sigma'$-orbit. The stabilizer of $b\Sigma'$ in the
decomposition group is
$\langle\sigma\rangle\cap b\Sigma'b^{-1}$. Its index is $f_v$
since $p$ is unramified. This gives each $v$ exactly once.

On that orbit the return after $f_v$ steps acts by
$h_v=x^{-1}y^{f_v}x\in K'$ in the copy at $xK'$. To identify
its action, lift $b$ to $\gamma_x\in\Gamma_\Q$ and put
\[
 g_x=(z^{-1}\rho_\ell(\gamma_x),b),\qquad
 z^2=\chi_\ell(\gamma_x).
\]
Then $g_x\in\mathcal N$ and
\begin{equation}\label{ar:return}
 h_v=(x^{-1}cg_x)(g_x^{-1}T_w^{f_v}g_x)(x^{-1}cg_x)^{-1}.
\end{equation}
The outside conjugator has label $1$, hence lies in $C$. It
preserves all the selected spaces and projectors. The scalar $z$
cancels in the middle term. On the chosen $k$ factors that term
acts by arithmetic Frobenius at $v$, normalized on $V$ by
$p^{-f_v/2}=q_v^{-1/2}$. Indeed
$\gamma_x^{-1}\phi_w^{f_v}\gamma_x$ fixes $k$ and acts on the
residue field by the $q_v$th power.

For the covariant Tate module the transpose of the arithmetic
Frobenius matrix is the matrix of geometric Frobenius on $H^1$
in the dual basis. On the finite factor the matrix of $\tau^\vee$
at arithmetic Frobenius is likewise the transpose of that of
$\tau$ at geometric Frobenius. Tensoring, taking the paired
projectors and using the factor $q_v^{-r/2}$ gives equality of
characteristic polynomials on $W$ and $M$. Consequently for $j\ge1$
\[
 \Tr W(h_v^j)=\Tr T_v^j,\qquad
 \Tr W_0(h_v^j)=\Tr T_v^j-m_K .
\]
The conjugacy in \eqref{ar:return} was used on $W$ itself.
The second identity follows since $h_v$ fixes $W^{K'}$ pointwise.

In the induced space a cycle contributes to the trace of $y^a$
only when $f_v\mid a$. Then the $f_v$ diagonal blocks are conjugate
to $W_0(h_v^{a/f_v})$. Multiplication by $\log p$ gives
\eqref{ar:coeff} because $f_v\log p=\log q_v$.
\end{proof}

\begin{proposition}\label{ar:descent}
For the spaces above and the laws of Proposition~\ref{ar:frame},
the partial
product
\begin{equation}\label{ar:partial}
 F_M^S(s)=\frac{L^S(M,s+r/2)}{\zeta_k^S(s)^{m_K}}
     =\prod_{v\notin S}
       \frac{(1-q_v^{-s})^{m_K}}{\det(1-q_v^{-s}T_v)}
\end{equation}
satisfies the hypotheses of Lemma~\ref{an:boundary}, including
\eqref{an:one}. The same holds for $M^*=M^\vee(-r)$ with the
same $m_K$ and the same truncations.
\end{proposition}

\begin{proof}
The eigenvalues of $T_v$ have modulus one. In $\Re s>1$ the
product is holomorphic and nonzero by absolute convergence, and
\begin{equation}\label{ar:log}
 -\frac{(F_M^S)'}{F_M^S}(s)=
 \sum_{\substack{v\notin S\\j\ge1}}(\log q_v)
              \big(\Tr T_v^j-m_K\big)q_v^{-js}.
\end{equation}
In \eqref{ar:coeff} the right side is independent of the
evaluation, so we may integrate the left side. Substituting
$a=f_vj$ preserves the whole frequency $a\log p=j\log q_v$.
Thus \eqref{ar:sequence} for $I$ gives
\begin{equation}\label{ar:triangle}
 \Re\!\!\sum_{\substack{v\notin S,\ j\ge1\\ j\log q_v<X_n}}
 \left(1-\frac{j\log q_v}{X_n}\right)(\log q_v)
       \big(\Tr T_v^j-m_K\big)q_v^{-j(1/2+\mathrm i t)}
 \le C'_I\log(2+|t|).
\end{equation}
Grouping equal frequencies in \eqref{ar:log} gives locally finite
coefficients and \eqref{ar:triangle} is exactly \eqref{an:one}.
Each $X_n$ works for all real $t$. A finite change of the good
places changes the left side by a bounded amount, by the convergence
of $\sum_{j\ge1}q_v^{-j/2}$ for each such place.

The normalized Frobenius on $M^*$ has matrix
${}^{t}(T_v^{-1})$ in the dual basis. We may therefore use
$W^\vee$ in the calculation of return traces. Its fixed space
has the same dimension by compactness of $K'$. Lemma~\ref{ar:trace}
applies to the corresponding induction with the same sequence.
\end{proof}

In particular, whenever the local completions and the reflection
for $M,M^*$ satisfy the remaining hypotheses of
Proposition~\ref{an:transfer}, that proposition applies with
exponent $m_K$. The order of the pole of the completed function
at $1$ then determines $m_K$ independently of the realization.
This argument holds in arbitrary dimension and requires no
comparison of the two groups of invariants.

\subsection{Identifying the constant term}

The spectrum of one return at a suitable prime suffices in odd
weight. We give the proof in arbitrary dimension.

\begin{proposition}\label{ar:odd}
For any number field $k$ and odd $r$, the spaces in
Proposition~\ref{ar:descent} have $m_K=0$.
\end{proposition}
\begin{proof}
If $m_K>0$, Lemma~\ref{ar:orbits} gives the eigenvalue $1$ for
every $T_v$ with $v\notin S$. Put
\[
 R=H^1_{\mathrm{\acute et}}(Y_{\bar k},\Q_\ell)^{\otimes r}.
\]
After killing the finite twist, $M$ is a subquotient of a direct
sum of copies of $R$ after scalar extension. Fix a Galois stable
$\Z_\ell$-lattice in $R$, and take $n=1$ if $\ell$ is odd and
$n=2$ if $\ell=2$. Choose a finite Galois extension of $\Q$
containing $L$ and the field cut out over $k$ by the action on
this lattice modulo $\ell^n$. Chebotarev gives a $p\in\mathcal P$
split completely in this extension. This choice uses the original
$K$ and the original set of retained primes.

For $v\mid p$ we have $q_v=p$ and $\tau(\Frob_v)=1$. Hence
$p^{r/2}$ is an eigenvalue of geometric Frobenius on $R$.
Its characteristic polynomial has rational coefficients, since
the characteristic polynomial on $H^1$ has integer coefficients
and the symmetric functions of the products of $r$ roots are
symmetric functions of the original roots. As $r$ is odd, the
conjugate $-p^{r/2}$ must occur as well. In the chosen lattice
the Frobenius matrix has the form $1+\ell^n B$ with $B$ integral.
All its eigenvalues lie in $1+\ell^n\mathcal O_{\overline{\Q}_\ell}$.
Adding the two congruences for the opposite roots would give
$2\in\ell^n\mathcal O_{\overline{\Q}_\ell}$, a contradiction.
\end{proof}

\begin{remark}\label{ar:real}
If $k$ has a real place, one can instead use complex conjugation.
At every retained place the multiplicity of $1$ in $T_v$ is at
least $m_K$. Squaring this matrix and using
$\chi_\ell(\Frob_v)=q_v^{-1}$ gives, by Chebotarev,
\[
 (1-X)^{m_K}\ \mid\
 \det\big(1-X\chi_\ell(\gamma)^r\rho_M(\gamma)^2\big)
 \qquad(\gamma\in\Gamma_k).
\]
Indeed the remainder coefficients are continuous $\ell$-adic class
functions vanishing on the retained Frobenius classes. At a complex
conjugation and for odd $r$, the determinant is $(1+X)^{\dim M}$.
\end{remark}

For the general comparison put
\begin{equation}\label{ar:G}
 \mathcal G=\overline{\{(z^{-1}\rho_\ell(\gamma),\gamma|_L):
          \gamma\in\Gamma_\Q,\ z^2=\chi_\ell(\gamma)\}}^{\,\mathrm{Zar}}
       \ \subseteq\mathcal N .
\end{equation}
Both choices of $z$ are included. The finite labels in the next
result are needed even when they act trivially on $D$.

\begin{proposition}[Comparison on the finite components]
\label{ar:comparison}
Suppose every geometric simple isogeny factor of $Y$ has dimension
at most three. Take only the auxiliary CM elliptic curves used for
this comparison in \cite[\S17]{Mixed} as additional factors of $A$.
For the data of Proposition~\ref{ar:frame}, chosen
as in the companion paper for this comparison, every finite
dimensional algebraic representation $W$ of $\mathcal N'$ satisfies
\begin{equation}\label{ar:invariants}
                 \dim W^{K'}=\dim W^{\mathcal G'}.
\end{equation}
\end{proposition}
\begin{proof}
This is \cite[Theorem~19.3, p.~155]{Mixed}, applied to the
subgroup $\Sigma'\le\Sigma$. Over $\overline{\Q}$ the Weil
restriction is the product of the conjugates of $Y$, so its
geometric factors satisfy the same bound. The auxiliary CM curves
are also in the range of that theorem. The compact group in the
theorem is generated by the supports used in
Proposition~\ref{ar:frame}. Its assertion on each label, averaged
over $\Sigma'$, gives \eqref{ar:invariants}.
\end{proof}

\begin{proposition}\label{ar:identify}
In the range of Proposition~\ref{ar:comparison} one has
\[
 m_K=e(M)=
 \begin{cases}
 \dim M(r/2)^{\Gamma_k},&r\ \text{even},\\
 0,&r\ \text{odd}.
 \end{cases}
\]
In particular this holds for every finite image twist in the
arithmetic estimate, independently of the range of twists for which
a completed functional equation is available.
\end{proposition}
\begin{proof}
In even weight $r=2c$, restriction to the pairs in \eqref{ar:G}
over $\Gamma_k$ acts on the covariant tensors by the scalar
$z^{-2c}=\chi_\ell(\gamma)^{-c}$ times the unnormalized action.
Together with the contragredient finite twist this is precisely
the dual of $M(c)$. The same identity holds on the selected
summands by transpose duality. The pairs over $\Gamma_k$ are
Zariski dense in $\mathcal G'$ since the condition on the label
is open and closed in $\mathcal G$.

By Faltings's semisimplicity theorem \cite{Faltings} the rational
Tate module of the product is semisimple. The identity component
of its algebraic monodromy group is therefore reductive. The same
holds after adjoining finite labels, since passing to the kernel
of a finite quotient leaves the identity component unchanged.
The cyclotomic character is the multiplier of the polarization.
Consequently the indicated tensor constructions and Tate twists
are semisimple, by complete reducibility on the identity component
and averaging over the finite component group. A semisimple
representation and its dual have equal invariant dimensions.
Now apply \eqref{ar:invariants}. In odd weight one can use
Proposition~\ref{ar:odd}, or note that $(-1,1)\in\mathcal G'$
acts as $-1$ on $W$.
\end{proof}

\subsection{The Dedekind zeta factor}

\begin{proposition}\label{ar:zeta}
For the ground field $k$, the completed Dedekind zeta function
$Z_k$ has only its simple poles at $0,1$, and all its zeros lie on
$\Re s=1/2$. This follows from Proposition~\ref{ar:frame} and the
classical continuation and functional equation of Dedekind zeta
functions.
\end{proposition}
\begin{proof}
First take the nontrivial character of
$\Gal(\Q(\mathrm i)/\Q)$, inflated to $K$ through $\Sigma$.
It stays nontrivial by surjectivity. Call it $\pi$.
For $0<\delta<\log 2$, put
\[
 h(t)=\frac{1}{2\pi\delta}
            \left|\int_0^\delta e^{\mathrm i ut}\,du\right|^2 .
\]
With the transform $\widehat h(\xi)=\int_\R h(t)e^{-\mathrm i t\xi}\,dt$,
the overlap of the interval with its translate gives
$\widehat h(\xi)=(1-|\xi|/\delta)_+$. Thus $h$ is nonnegative,
has integral one and satisfies
$\int_\R h(t)\log(2+|t|)\,dt<\infty$.

Integrate \eqref{ar:allX} for $\pi$ against $h(t)\,dt$ at each
$X\ge1$. The left side integrates to zero since all its frequencies
are at least $\log 2$. As $a_\pi>0$, this gives
\[
                       G(X)+C_1X\ge0\qquad(X\ge1)
\]
for a constant $C_1$. This step uses the bound before restriction
to the sequence $X_n$. By \eqref{an:laplace} the Laplace transform
of the left side equals $(A(z)+C_1)/z^2$ on $\Re z>1/2$ and
continues analytically along the positive real axis.
Lemma~\ref{an:landau} now gives absolute convergence on $\Re z>0$.
Subtracting the transform of $C_1X$ shows that $A(z)$ is holomorphic
there. In \eqref{an:laplace} the omitted prime terms are regular
in this half-plane, and the rational term has only the pole
cancelling that of $\zeta'/\zeta$ at $z=1/2$. A zero of $\zeta(s)$
with $\Re s>1/2$ would therefore give a pole of $A(s-1/2)$.
This proves the assertion for $Z_\Q$ by the classical functional
equation.

Now take the orthogonal complement $U$ of the constants in
$\Ind_{K'}^K\mathbf 1$. It has no invariant vectors, and the
coset calculation in Lemma~\ref{ar:orbits} gives
\[
 \Tr U(y_p^a)=\sum_{\substack{v\mid p\\ f_v\mid a}} f_v-1
\]
almost surely. Write $\zeta_\Q^{\mathcal P}$ for the Euler product
retaining just the primes of $\mathcal P$. Reindexing as in
\eqref{ar:triangle}, we obtain \eqref{an:one} from
\eqref{ar:sequence} for
\[
                  F(s)=\frac{\zeta_k^S(s)}{\zeta_\Q^{\mathcal P}(s)}.
\]
The completed ratio $Z_k/Z_\Q$ is meromorphic and obeys a reflection
with a nowhere vanishing exponential multiplier. It differs from
$F$ by a unit on $\Re s>0$, since all the omitted zeta factors
and the archimedean factors are units there. Apply
Proposition~\ref{an:transfer} with both completed functions equal
to $Z_k/Z_\Q$ and exponent zero. This ratio is entire and
nonvanishing off the line. Multiplication by $Z_\Q$ proves the
claim, including the orders at the endpoints.
\end{proof}
\section{Completion and descent of the functional equation}\label{ct:section}

\subsection{One surface over a totally real field}

For an untwisted abelian surface over a totally real field the
continuation input comes directly from Boxer, Calegari, Gee and
Pilloni. It applies to the individual cohomology groups, including
the first cohomology of a Jacobian of genus two.

\begin{proposition}\label{ct:single}
Let $F$ be totally real and let $A/F$ be an abelian surface.
For each $0\le r\le 4$, the function $\Lambda_F(H^r(A),s)$
extends meromorphically to $\C$ and satisfies
\[
 \Lambda_F(H^r(A),s)
   = w_r\,N_r^{1/2-s}\Lambda_F(H^r(A),1-s),
 \qquad w_r\in\{1,-1\},\quad N_r\in\Z_{\ge 1}.
\]
\end{proposition}

\begin{proof}
Theorem~9.3.1 of \cite{BCGP} proves Conjecture~2.8.6 there for
each of these five degrees. Substitute $s_{\rm ar}=s+r/2$.
The reflected argument $r+1-s_{\rm ar}$ becomes $1-s+r/2$,
and the exponent of $N_r$ becomes $1/2-s$. The constant in
the complex gamma factor in \cite[\S2.8]{BCGP} cancels between
the two sides. In particular the arithmetic centre for $H^1$ is $1$.
\end{proof}

\subsection{Local factors at the omitted places}

Let $M$ have weight $r$ over a number field $k$, and put
$M^*=M^\vee(-r)$. Its unitary parameter is the dual of that of $M$.
For the geometric factors $N$ considered here, polarization, its
exterior and tensor powers, and the induced pairings on orthogonal
summands give $N^\vee(-r)\simeq N$. Thus for $M=N\otimes\tau$
we may take $M^*=N\otimes\tau^\vee$. For even $r$ the two
twists by $r/2$ are dual, so semisimplicity gives $e(M^*)=e(M)$.
Both exponents vanish for odd $r$. We use the functional equation
in the form
\begin{equation}\label{ct:reflection}
 \Lambda_k(M,s)=\epsilon_k(M,s)\Lambda_k(M^*,1-s),
\end{equation}
where $\epsilon_k(M,s)$ is entire and nowhere zero. We include
conductor and discriminant powers in $\epsilon_k$, as in
\cite[(5.4)]{GoelAS}. Moving them to the completion multiplies it
by an exponential with no zeros.

\begin{lemma}\label{ct:units}
Let $S$ consist of the archimedean places and the finite places
omitted from the Euler product. For $\Re s>1$ we have
\begin{equation}\label{ct:completion}
 \frac{\Lambda_k(M,s)}{Z_k(s)^{e(M)}}=
 \left(\prod_{v\in S}
 \frac{L_v(M,s+r/2)}{L_v(\mathbf 1,s)^{e(M)}}\right)F_M^S(s),
 \qquad
 F_M^S(s)=\frac{L^S(M,s+r/2)}{\zeta_k^S(s)^{e(M)}} .
\end{equation}
For the cohomology groups of abelian varieties, the tensor
constructions used here and their finite image twists, the finite
product in parentheses is holomorphic and nowhere zero on
$\Re s>0$. The same assertion holds for $M^*$.
\end{lemma}

\begin{proof}
Separate the local factors in the region of absolute convergence.
At a finite place $v$ use geometric Frobenius, with
$|\Frob_v|=q_v^{-1}$. Strict compatibility and purity at every
finite place follow for abelian varieties from
\cite[Proposition~2.8.1]{BCGP}. In particular we can use a
coefficient prime away from the residue characteristic at $v$.
After twisting the Weil parameter by $|\cdot|^{r/2}$, purity says
that the Weil part in the $W_{k_v}\times\SL_2(\C)$ description is
bounded. This property passes to the indicated tensor operations,
summands and finite image twists.

Decompose the resulting parameter into
$\rho\boxtimes\Sym^a\C^2$, with $\rho$ bounded and $a\ge 0$.
In Weil--Deligne notation the highest weight line of the second
factor contributes $\rho|\cdot|^{a/2}$ on the monodromy kernel.
Hence on $(\ker N_v)^{I_v}$ each eigenvalue $\alpha$ contributed
by this summand has modulus $q_v^{-a/2}\le 1$. Both
$1-\alpha q_v^{-s}$ and its reciprocal are holomorphic for
$\Re s>0$. This calculation takes the monodromy kernel
\emph{after} forming the tensor product, even when both factors
have nonzero monodromy.

At infinity the normalized Hodge parameter on $\C^\times$ is a
sum of angular characters $(z/|z|)^m$ with $m\in\Z$. Use
\[
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s).
\]
A complex place, or a conjugate pair of nontrivial angular
characters at a real place, contributes factors
$\Gamma_{\C}(s+|m|/2)$. A real line contributes
$\Gamma_{\R}(s+\delta)$ with $\delta=0$ or $1$. A finite image
twist is trivial on the complex Weil group and at real places can
change signs and multiplicities. All shifts are nonnegative.
These factors and their reciprocals are holomorphic on $\Re s>0$.
This also treats the factors of the trivial representation.
\end{proof}

Lemma~\ref{ct:units} gives the local factors in
Proposition~\ref{an:transfer}. Dividing \eqref{ct:reflection} by
the corresponding power of the equation for $Z_k$ gives a reflection
for the quotient with an entire, nowhere vanishing multiplier.
We interpret the quotient meromorphically at zeros of $Z_k$. Once
the quotient is a unit at $0$ and $1$, the simple poles of $Z_k$
give the exact pole order $e(M)$ at the two arithmetic points
$r/2$ and $1+r/2$, with order zero denoting a regular nonzero value.

\subsection{Products and twists}

\begin{definition}\label{ct:products}
Fix a totally real field $F$ and a tower
$F=k_0\subset k_1\subset\cdots\subset k_d=k$ of finite cyclic
extensions. We allow $d=0$ and arbitrary signatures above $F$.
Take at most two factors $X_i$ of the following kinds.
\begin{itemize}
\item For an abelian surface $A_i/F$, take $Y_i/k$ isogenous to
      $A_i$ over $\bar k$ and put $X_i=Y_i^{n_i}$. Take $n_i=1$
      unless the full algebra $\End^0_{\bar k}(A_i)$ is an
      indefinite quaternion algebra over $\Q$, including
      $\mathrm{M}_2(\Q)$. In that case any $n_i\ge 1$ is allowed.
\item For a non-CM elliptic curve $E_i/F$, take an arbitrary
      positive power of $(E_i)_k$.
\end{itemize}
The two choices may coincide. Adjoin any finite list of CM elliptic
curves and geometrically simple CM abelian surfaces $C_j/k$,
allowing repetitions. For $X=\prod_i X_i\times\prod_j C_j$, put
\begin{equation}\label{ct:kunneth}
 N=\bigotimes_i H^{a_i}(X_i)\otimes
             \bigotimes_j H^{c_j}(C_j),\qquad
 r=\sum_i a_i+\sum_j c_j .
\end{equation}
Each degree lies between zero and twice the dimension of its
factor. An empty product contributes the trivial line.
\end{definition}

For these products, Goel's Theorem~C
\cite[\S5.1, pp.~20--21]{GoelAS} gives meromorphic continuation
and \eqref{ct:reflection} for all $H^r(X)$, including twists by
representations of $\Gal(kR/k)$ for a finite totally real Galois
extension $R/F$. The bound there on the number of CM isogeny
classes with a common dihedral normal closure enters the
identification with cycle ranks. The analytic assertions hold
without that bound. We need the analytic argument for individual
terms of \eqref{ct:kunneth} and for a larger class of twists.

Let $\tau$ be a continuous finite image representation of
$\Gamma_k$. We require the following identity in the
representation ring of $\Gamma_k$.
\begin{equation}\label{ct:induction}
 [\tau]=\sum_\alpha b_\alpha
    [\Ind_{\Gamma_{k_\alpha}}^{\Gamma_k}\eta_\alpha],
 \qquad b_\alpha\in\Z .
\end{equation}
The sum is finite. Each $\eta_\alpha$ is a continuous character
of finite order, and each $k_\alpha/k$ is finite. We require
$k_\alpha$ to be the top of a finite cyclic tower from some
totally real field $F_\alpha$ containing $F$. The extension
$k_\alpha/k$ can be nonnormal. A finite order character of
$\Gamma_k$ satisfies this condition with $k_\alpha=k$.

\begin{proposition}\label{ct:continuation}
For $N$ as in \eqref{ct:kunneth} and $\tau$ satisfying
\eqref{ct:induction}, the completion for $M=N\otimes\tau$
has a single-valued meromorphic continuation to $\C$ satisfying
\eqref{ct:reflection}. The same holds for $H^r(X)\otimes\tau$.
\end{proposition}

\subsection{Induction at all places}

For a finite extension $E/D$, a parameter $P$ over $D$, and
a character $\xi$ over $E$, the projection formula gives
\begin{equation}\label{ct:projection}
 P\otimes\Ind_{E}^{D}\xi
       \simeq \Ind_{E}^{D}\big((P|_E)\otimes\xi\big).
\end{equation}
Here induction is from the subgroup for $E$ to the group for $D$,
using Weil groups for Hecke characters. At a place $v$ this
formula is a direct sum over $w\mid v$. For normalized parameters
we obtain
\[
 L_v(P\otimes\Ind_E^D\xi,s)=
 \prod_{w\mid v} L_w((P|_{E_w})\otimes\xi_w,s).
\]
Indeed, restriction preserves the local norm character. At a
finite place the monodromy kernel commutes with induction, as
one sees on the coset summands with their common
$\SL_2$ action. For a fixed $w$ of residue degree $f$,
the inertia orbits on the cosets give $f$ copies of the upper
inertia invariants of that kernel. Frobenius permutes these
copies cyclically, with return map the upper Frobenius $B$.
The determinant on this block is $\det(1-t^f B)$ at
$t=q_v^{-s}$, and $q_v^f=q_w$. This includes ramified places.
At infinity, induction of a nontrivial angular character from
$\C$ to $\R$ gives the corresponding two-dimensional parameter.
For the trivial angular character the identity is
$\Gamma_{\R}(s)\Gamma_{\R}(s+1)=\Gamma_{\C}(s)$.
Finite index induction also commutes with duality. Thus an
integral virtual identity gives a product of completed functions
with integral exponents and the dual identity gives its reflected
product. For the exact induction of epsilon factors see
\cite[\S5.3, after (5.4)]{GoelAS}. For \eqref{ct:reflection}
we need only that the resulting multiplier is entire and nowhere
zero.

\subsection{Simultaneous automorphy on the auxiliary fields}
\label{ct:stable}

We use the following inputs of \cite{GoelAS}. Theorem~A and
the variant (5.5) in \S5.4 provide a totally real finite Galois
extension $K/\Q$ and a common list of at least two rational
primes split completely in $FK$. They depend on the varieties
over $F$. Let $U\supset F$ be totally real with at least two
of the listed primes split completely in $U$ and with $UK/U$
solvable. Over the top $D$ of any cyclic tower from $U$ the
following realizations are available.

For a single copy of a surface, Theorem~A gives a tempered
unitary isobaric representation for each whole degree of every
surface over $D$ geometrically isogenous to the given one.
It matches the whole local parameter at every place. The
isogeny may be defined over an arbitrary finite extension of $D$.
The split primes need only split in $U$.

For the allowed powers we use \cite[\S5.2, (5.3)]{GoelAS}.
In the quaternionic case the normalized first cohomology has
the form $V\otimes B$ with $V$ a two-dimensional parameter and
$B$ a finite multiplicity representation of dimension two.
In exterior degree $a$ on $n$ copies, the polynomial action on
$V$ has highest weights $(a-b,b)$. Its terms take the form
\[
  (\Sym^{a-2b}V)(\det V)^b\otimes B',
  \qquad 0\le 2b\le a ,
\]
with $B'$ an irreducible constituent of the finite multiplicity
action. The image of that action has an abelian subgroup of
index at most two, so each $B'$ is a line or an induction of
a line from a quadratic extension. We use the symmetric power
realizations, twists and quadratic inductions of that section.
For powers of a non-CM elliptic curve the same exterior
decomposition uses a single two-dimensional parameter with
trivial multiplicity action. In particular \cite[\S5.2]{GoelAS}
also gives the symmetric powers of that parameter individually.
The output in each case is the
tempered unitary isobaric realization of the full degree, with
the monodromy variable and the archimedean parameters included.

Finally, \cite[\S\S4.3 and 5.2, p.~22]{GoelAS} supplies the
CM characters at all places. Over the field fixing the geometric
endomorphisms of a CM factor its first cohomology splits into
labelled lines. The Galois action on the labels factors through
automorphisms of the quadratic or quartic CM field. These
automorphism groups are abelian, so the compositum of the
permutation fields is abelian over $D$. Use exterior monomials
in the labelled lines and then tuples of such monomials for the
chosen degrees of the $C_j$. Their stabilizers contain the kernel
of the permutation action. Each orbit contributes an induction
of one unitary Hecke character from a finite abelian extension
$E/D$. The character on the stabilizer includes the exterior
sign and the product of the scalars around each permutation
cycle. The transfer calculation in \cite[\S5.2]{GoelAS} gives
these characters at every completion, including real signs.
Equal characters on different orbits contribute separately.

\begin{proof}[Proof of Proposition~\ref{ct:continuation}]
First take $\tau=\eta$ of dimension one. For the common field
$K$ just described put $\Delta=\Gal(kK/k)$, taking $K=\Q$
if both main factors are absent. Apply integral
Brauer induction to the trivial character of $\Delta$
\cite[\S10.5, Theorems~19--20]{Serre}, inflate to $\Gamma_k$,
and tensor with $\eta$. This gives
\begin{equation}\label{ct:brauer}
 [\eta]=\sum_J m_J
 \left[\Ind_{\Gamma_{D_J}}^{\Gamma_k}
     \big(\lambda_J\,\eta|_{\Gamma_{D_J}}\big)\right],
 \qquad D_J=(kK)^J,\quad m_J\in\Z ,
\end{equation}
where $J$ runs with possible repetitions through elementary
subgroups, hence solvable subgroups, and $\lambda_J$ is an
inflated linear character of $J$.

Restriction embeds $\Delta$ into $\Gal(FK/F)$. Identify $J$
with its image and put $U_J=(FK)^J$. The subgroup of $\Delta$
fixing $kU_J$ is exactly $J$, whence $D_J=kU_J$. The group
of $U_JK/U_J$ is a quotient of $J$. The field $U_J$ is totally
real and the listed primes split completely there. Composing
the tower from $F$ to $k$ with $U_J$ gives cyclic or trivial
steps from $U_J$ to $D_J$. These are precisely the conditions
of \cite[(5.5)--(5.6)]{GoelAS}. The field cut out by $\eta$
plays no role in this choice.

On each $D_J$ decompose the CM part into the inductions above,
using the trivial line over $D_J$ for the empty list.
By \eqref{ct:projection} each term reduces over its field
$E$ to the main cohomology factors tensored with a unitary
Hecke character, including the restriction of
$\lambda_J\eta|_{\Gamma_{D_J}}$. Since $E/D_J$ is abelian, it
admits a cyclic tower. Apply the simultaneous realizations
directly over $E$ to the prescribed degrees of the main
factors. Absorb the character in one factor when present.
The completed functions are then products of Rankin--Selberg
functions of unitary cuspidal constituents, of standard
functions if there is only one main factor, or of Hecke
functions if there is none. Their meromorphic continuations
and dual functional equations are the ones used in
\cite[\S5.3]{GoelAS}.

Multiplying according to \eqref{ct:brauer} gives the required
meromorphic function. The local identities identify it with
the prescribed Euler product on $\Re s>1$ and identify the
reflected product with the dual completion. The exponents are
integers, so there is no choice of a root. Each multiplier
remains an entire unit under these operations.

For general $\tau$ apply this one-dimensional case to
$k_\alpha/F_\alpha$ in \eqref{ct:induction}, with the original
varieties over $F$ extended to $F_\alpha$ and the prescribed
varieties over $k$ extended to $k_\alpha$. Geometric isogeny
and all conditions on geometric endomorphisms persist.
Equation~\eqref{ct:projection} gives the assertion over $k$.
Taking the product over the K\"unneth decomposition gives the
assertion for $H^r(X)\otimes\tau$.
\end{proof}

Negative exponents in \eqref{ct:brauer} or \eqref{ct:induction}
can introduce poles at zeros of denominator factors. To exclude
such poles we apply Propositions~\ref{ar:descent}
and~\ref{ar:identify} to $N\otimes\tau$ itself and its dual,
then use Proposition~\ref{an:transfer}. Subtracting upper bounds
for the inducing terms would give no one-sided estimate for the
original representation.

\newpage
\subsection{A criterion for finite image twists}

\begin{lemma}\label{ct:abelian}
Suppose $R/F$ is finite Galois, $R$ is totally real or CM,
and $\tau(\Gamma_{kR})$ is abelian. Then \eqref{ct:induction}
holds. In particular, one may tensor any representation of
$\Gal(kR/k)$ with any finite order character of $\Gamma_k$.
\end{lemma}

\begin{proof}
We adapt \cite[\S12.2]{Joint} to a Galois extension over $F$.
Choose a finite Galois extension $P/k$ containing $kR$ through
which $\tau$ factors, and write $G=\Gal(P/k)$,
$A=\Gal(P/kR)$. Pass to the quotient by $A\cap\ker\tau$,
replacing $P$ by the corresponding fixed field. Then $A$ is
abelian and remains normal in $G$.

On an irreducible summand of $\tau$ choose an occurring
character $\lambda$ of $A$ and let $J$ be its stabilizer.
The character spaces form a single orbit, so the summand is
induced from its $\lambda$-space over $J$. Apply Brauer
induction in $J$ to this space and project the resulting
identity to the $\lambda$-space. This projection is exact
and $J$-equivariant since $J$ stabilizes $\lambda$. A term
$\Ind_B^J\chi$ projects to zero unless
$\chi|_{A\cap B}=\lambda|_{A\cap B}$. In case of equality
$ab\mapsto\lambda(a)\chi(b)$ is a well-defined character
of $AB$ by $J$-invariance of $\lambda$. On each $A$-orbit
in $J/B$ the projection gives one line, and the line over
the identity coset of $J/AB$ has precisely this character.
Thus the projection is its induction from $AB$ to $J$.
Induction to $G$ gives an integral sum with all inducing
subgroups containing $A$.

The corresponding fields lie between $k$ and $kR$. Restriction
embeds $\Gal(kR/k)$ into $\Gal(R/F)$, so each field is $kR'$
for some $F\subseteq R'\subseteq R$, by taking the fixed
field of the image subgroup in $R$. If $R$ is totally real,
so is $R'$. If $R$ is CM, its complex conjugation commutes
with every automorphism of $R$, since each complex embedding
intertwines it with ordinary conjugation. It preserves $R'$.
Its restriction is either trivial, giving a totally real
$R'$, or an involution with totally real fixed field and
no real embedding of $R'$, giving a CM field. In the latter
case start with the quadratic step from the maximal totally
real subfield of $R'$ to $R'$ itself. That subfield contains
$F$. In both cases compose the original tower with $R'$.
Every successive step remains cyclic or becomes trivial,
as required in \eqref{ct:induction}.
\end{proof}
\section{The completed functions of surfaces}\label{sf:section}

\subsection{First cohomology}

\begin{proof}[Proof of Theorem~\ref{in:curve}]
Apply Proposition~\ref{ar:descent} to $M=H^1(A)$ over $k=F$.
Proposition~\ref{ar:odd} gives $m_K=0$. Thus the estimate is for
the partial $L$-function itself. The polarization identifies the
normalized representation with its dual. Proposition~\ref{ct:single}
gives the continuation and reflection, and Lemma~\ref{ct:units}
accounts for every omitted factor. Proposition~\ref{an:transfer}
with $e=0$ gives an entire function whose zeros have $\Re s=1/2$.
Here $s_{\rm ar}=s+1/2$.

For a curve $C$ put $J=\operatorname{Jac}(C)$. There is a map over
$F$ given by
\[
 u:C\longrightarrow J,\qquad
          x\longmapsto [\mathcal O_C(2x)\otimes\omega_C^{-1}] .
\]
Its values have degree zero because $C$ has genus two. Over $\bar F$,
choose a point $P$. Then $u$ is the Abel map
$f_P:x\mapsto[x-P]$ followed by multiplication by two and a
translation. By \cite[Corollary~9.6]{MilneJV}, $f_P^*$ is an
isomorphism on $H^1$. Translation acts trivially there, so
$u^*=2f_P^*$ is an isomorphism with rational coefficients, even
for $\ell=2$. It is Galois equivariant and induces the corresponding
isomorphism of Hodge structures with real structures at infinity.
One can choose an auxiliary coefficient prime at each finite
place. The Weil--Deligne parameters therefore agree also at bad
places, and the completed functions of $H^1(C)$ and $H^1(J)$
coincide. This argument uses no rational point of $C$.
\end{proof}

The genus two statement concerns the degree four factor on $H^1$.
The zeta function of the curve also contains the degree zero and
degree two factors. The proof just given needs neither
Proposition~\ref{ar:comparison} nor the continuation theorem for
two surfaces.

\subsection{Products and individual degrees}

\begin{proof}[Proof of Theorem~\ref{in:product}]
Use the full list of varieties over $k$ in
Definition~\ref{ct:products} for the comparison of
Section~\ref{ar:section}. Its geometric simple isogeny factors have
dimension at most two. A single term $N$ of \eqref{ct:kunneth}
has the form \eqref{ar:modules} before the finite twist. For the
full cohomology group we can take either the exterior power of the
direct sum or the direct sum over those terms. In either case
Propositions~\ref{ar:descent} and~\ref{ar:identify} give
\eqref{an:one} with precisely the exponent $e(M)$ in
\eqref{in:quot}, also on the dual side. The finite twist is used
as an actual representation at this step.

Proposition~\ref{ct:continuation} gives meromorphic continuation and
the two functional equations for every twist in \eqref{ct:induction}.
The two quotients have the same exponent by duality.
Lemma~\ref{ct:units} identifies their completion factors as units
in $\Re s>0$. We may therefore apply Proposition~\ref{an:transfer}
and then Proposition~\ref{ar:zeta}. At each endpoint the quotient
is finite and nonzero. In particular if $e(M)>0$, multiplying by
$Z_k^{e(M)}$ restores a pole of exactly that order.
\end{proof}

In the untwisted case over $F$, Proposition~\ref{ct:single}
suffices for every degree of a single surface. In degree two one
can also identify $m_K$ from the endpoint formula. In general the
following observation separates the analytic conclusion from the
interpretation of the integer $m_K$.

\begin{corollary}\label{sf:general}
Let $M$ be any of the tensor summands of
Section~\ref{ar:section}, over an arbitrary number field $k$.
There is no dimension bound in this assertion. Suppose that the two
completed functions for $M$ and $M^*$ have meromorphic continuation,
satisfy \eqref{ct:reflection}, and have the local unit property of
Lemma~\ref{ct:units}. Then
\[
 m_K=-\ord_{s=1}\Lambda_k(M,s)
     =-\ord_{s=0}\Lambda_k(M,s).
\]
The quotient $\Lambda_k(M,s)/Z_k(s)^{m_K}$ is entire, with
all its zeros on $\Re s=1/2$.
For odd weight the two completed functions themselves are entire
and all their zeros lie on the critical line.
\end{corollary}

\begin{proof}
In the local unit calculation one can use any nonnegative exponent
in place of $e(M)$. Apply Propositions~\ref{ar:descent}
and~\ref{an:transfer} with $m_K$, and use
Proposition~\ref{ar:odd} in odd weight.
\end{proof}

In even weight the pole order in this corollary is intrinsic to the
completed function. Equating it to a Galois invariant dimension
requires either an independent formula for that order or the
comparison of Proposition~\ref{ar:comparison} in its stated range.
\section{Individual tensor factors and their pole orders}
\label{fa:section}

Keep the fields $k/F$ and the two surfaces $A,B$ of
Theorem~\ref{in:product}. Fix a twist $\tau$ satisfying
\eqref{ct:induction}. In this section write
\[
 V_A=H^1(A),\qquad W_A=\bigwedge^2 V_A=H^2(A),\qquad
 [N]=\Lambda_k(N\otimes\tau,s).
\]
Each bracket contains the twist just once. All functions use the
unitary variable, so $[N\otimes\mathbf L]=[N]$ and
$[\mathbf1]=\Lambda_k(\tau,s)$. We give the dimension and the
weight of a space before twisting.

We will repeatedly use a consequence of the proof of
Theorem~\ref{in:product}. If an identity of local parameters expresses
$[N]$ as a quotient of completed functions with meromorphic continuation
and dual reflection, it supplies these two properties for $[N]$ as
well. The identity must also hold on the dual side. For the prime
power inequality we use the projection defining $N$ on the tensor
space, with its transpose on the covariant side. Once this projection
commutes with $\mathcal N'$ in Section~\ref{ar:section}, the proofs of
Propositions~\ref{ar:descent} and~\ref{ar:identify} apply. Thus
Lemma~\ref{ct:units} and Proposition~\ref{an:transfer} give the
conclusion of Theorem~\ref{in:product} with the multiplicity of
$N\otimes\tau$ itself. The local identities below hold before passing
to inertia invariants or monodromy kernels and also for the Hodge
parameters at infinity.

\subsection{Tensors of two first cohomology groups}

\begin{proposition}\label{fa:pair}
The conclusion of Theorem~\ref{in:product} holds for
$V_A\otimes V_B$ and $\Sym^2 V_A$, of dimensions $16$ and $10$
and weight two. The endpoint multiplicity of the first, with twist,
is
\begin{equation}\label{fa:hom}
 e(V_A\otimes V_B\otimes\tau)
 =\dim\bigl((\Hom_{\bar k}(A,B)\otimes_\Z\overline{\Q}_\ell)
                   \otimes\tau\bigr)^{\Gamma_k}.
\end{equation}
For trivial $\tau$ this is $\rank_\Z\Hom_k(A,B)$. With the same
trivial twist, the multiplicities for $\Sym^2 V_A$ and $W_A$ are
the dimensions over $\Q$ of the skew and fixed subspaces, respectively,
of the Rosati involution on $\End^0_k(A)$. In particular
\[
 e(W_A)=\rank_\Z\NS(A_{\bar k})^{\Gamma_k}.
\]
\end{proposition}

\begin{proof}
The K\"unneth projectors commute with the product action. For the symmetric square we also use the interchange of the
two tensor positions for the same $A$. In particular
\begin{equation}\label{fa:two}
 [V_A\otimes V_B]=\frac{[H^2(A\times B)]}{[W_A][W_B]},
 \qquad [\Sym^2 V_A]=\frac{[H^2(A^2)]}{[W_A]^3}.
\end{equation}
The second identity uses $V_A^{\otimes 2}=\Sym^2 V_A\oplus W_A$.
Applying the preceding observation gives the analytic assertions,
including the line $\Re s_{\rm ar}=3/2$.

Write $V_\ell A$ for the covariant rational Tate module. A
polarization on $B$ gives
\[
 (V_A\otimes V_B)(1)
 \simeq\Hom_{\Q_\ell}(V_\ell A,V_\ell B)
                    \otimes_{\Q_\ell}\overline{\Q}_\ell .
\]
Choose a finite Galois extension $E/k$ defining all geometric
homomorphisms and killing $\tau$. First take $\Gamma_E$ invariants,
using Faltings's homomorphism theorem
\cite{Faltings}, and then take $\Gal(E/k)$ invariants. This gives
\eqref{fa:hom}.

For $A=B$ the interchange corresponds to $u\mapsto-u^\dagger$.
Indeed the adjoint of the operator $x\mapsto\langle v,x\rangle w$
for an alternating pairing is $x\mapsto-\langle w,x\rangle v$.
This proves the assertions about the two eigenspaces. The usual
identification sends a divisor class $D$ to
$\lambda^{-1}\phi_D$, with $\lambda$ the chosen polarization.
It identifies $\NS(A_{\bar k})_\Q$ with the Rosati fixed subspace
of $\End^0_{\bar k}(A)$ equivariantly over $k$
\cite[Proposition~17.2]{MilneAV}. Taking invariants gives the last formula.
These multiplicity calculations with the tensor square and the
exterior square hold in any dimension.
\end{proof}

For example, take the trivial twist and suppose that
$\End^0_k(A)=\Q$. The completed function of the
symmetric square is entire, and the tensor square has a simple
pole at each of its two endpoints.

\subsection{The primitive piece}

A polarization over $k$ gives a contraction to the line
$\mathbf L$ and an equivariant decomposition
\[
 W_A=\mathbf L\oplus P_A,\qquad
 P_A=\ker(W_A\longrightarrow\mathbf L),\quad\dim P_A=5.
\]
Indeed the inverse alternating form splits the map up to a nonzero
scalar. Wedge product gives a nondegenerate symmetric pairing to
$\mathbf L^2$ on $P_A$, the orthogonal complement of the
polarization line. Here and below $\mathbf L^j$ denotes a tensor
power. In the normalized representation the map and its splitting
commute with $\mathcal N'$ because the group preserves the factor
projector and its alternating form.

\begin{proposition}\label{fa:primitive}
The conclusion of Theorem~\ref{in:product} holds for $P_A$,
$V_A\otimes P_B$ and $P_A\otimes P_B$. Their respective dimensions
are $5,20,25$ and their weights are $2,3,4$. For the last space
without a twist the endpoint multiplicity is
$\dim\Hom_{\Gamma_k}(P_A,P_B)$.
\end{proposition}
\begin{proof}
The three identities are
\begin{equation}\label{fa:prim}
 \begin{aligned}
 [P_A]&=[W_A]/[\mathbf1],\\
 [V_A\otimes P_B]&=[V_A\otimes W_B]/[V_A],\\
 [P_A\otimes P_B]&=
          [W_A\otimes W_B][\mathbf1]/([W_A][W_B]).
 \end{aligned}
\end{equation}
For the second identity the numerator is the individual term of
bidegree $(1,2)$ in Proposition~\ref{ct:continuation}. In degree
three, removing the outer terms alone would leave both $(1,2)$ and
$(2,1)$. For the third identity we also have
\[
 [W_A\otimes W_B]=
   \frac{[H^4(A\times B)]}{[\mathbf1]^2[V_A\otimes V_B]^2},
\]
since $H^3(A)\simeq V_A\otimes\mathbf L$ and
$H^4(A)\simeq\mathbf L^2$, and likewise for $B$.
All these decompositions commute with the action described above.
The asserted conclusion follows using the actual primitive
projectors. Finally $P_A^\vee\simeq P_A(2)$, which gives the
multiplicity formula.
\end{proof}

\begin{lemma}\label{fa:adjoint}
As representations of the symplectic similitude group of $V_A$,
\begin{equation}\label{fa:iso}
     \bigwedge^2 P_A\simeq\Sym^2 V_A\otimes\mathbf L .
\end{equation}
\end{lemma}
\begin{proof}
Differentiate the action of the symplectic group on $P_A$ to
obtain a map $\mathfrak{sp}_4\to\mathfrak{so}_5$. It is nonzero:
a diagonal symplectic torus acts with nontrivial weight on the wedge
of the first vectors of the two symplectic pairs. Simplicity of the
source and equality of the dimensions, both ten, make the map an
isomorphism. It intertwines conjugation by the similitude group.
The alternating and symmetric pairings identify the two Lie algebras
with $\Sym^2 V_A\otimes\mathbf L^{-1}$ and
$\bigwedge^2 P_A\otimes\mathbf L^{-2}$ respectively. This gives
\eqref{fa:iso}.
\end{proof}

\begin{corollary}\label{fa:kernels}
The same conclusion holds for the two kernels
\begin{align*}
 D_A&=\ker(V_A\otimes P_A\longrightarrow V_A\otimes\mathbf L),\\
 E_A&=\ker(\Sym^2 P_A\longrightarrow\mathbf L^2)
\end{align*}
of dimensions $16$ and $14$ and weights three and four.
\end{corollary}
\begin{proof}
The first map sends $v\otimes(x\wedge y)$ to
$\langle v,x\rangle y-\langle v,y\rangle x$. For a symplectic
basis vector $y$, take $v,x$ from the other pair with
$\langle v,x\rangle=1$ in a trivialization of $\mathbf L$.
Then $x\wedge y$ is primitive and the contraction gives $y$.
The second map is the nonzero symmetric pairing. Both maps split
equivariantly by complete reducibility for the similitude group.
Thus the two kernels have equivariant projectors. The identities
\[
 [D_A]=\frac{[V_A\otimes P_A]}{[V_A]},\qquad
 [E_A]=\frac{[P_A\otimes P_A]}{[\Sym^2 V_A][\mathbf1]}
\]
follow from these splittings and Lemma~\ref{fa:adjoint}. Apply
Propositions~\ref{fa:pair} and~\ref{fa:primitive} for the continuation
and use the projectors for the prime power bound.
\end{proof}

\subsection{Two middle degree calculations}\label{fa:examples}

Take $\tau=\mathbf1$ and suppose first that the joint normalized
algebraic monodromy group is $\Sp_4\times\Sp_4$, each factor acting
on its own standard module. In the second case take $B=A$ and
suppose the normalized group for $A$ is $\Sp_4$. The action on
the pair is now diagonal. The five terms of $H^4(A\times B)$ give
the following calculation.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Bidegree & $(0,4)$ & $(1,3)$ & $(2,2)$ & $(3,1)$ & $(4,0)$ & Sum\\
\midrule
Dimension & $1$ & $16$ & $36$ & $16$ & $1$ & $70$\\
Invariants, product group & $1$ & $0$ & $1$ & $0$ & $1$ & $3$\\
Invariants, diagonal group & $1$ & $1$ & $2$ & $1$ & $1$ & $6$\\
\bottomrule
\end{tabular}
\end{center}

Indeed $V_A$ and $P_A$ are irreducible and nontrivial for $\Sp_4$,
the second assertion following from the Lie algebra calculation in
Lemma~\ref{fa:adjoint}. Schur's lemma then gives one invariant in
$W_A\otimes W_B$ for independent actions and two for the diagonal
action. The additional line in the second case pairs the two
primitive parts. The same argument gives the entries for
$V_A\otimes V_B$. Thus the completed function has pole order $3$
or $6$ at both $s_{\rm ar}=2$ and $s_{\rm ar}=3$, with all zeros
on $\Re s_{\rm ar}=5/2$. Using degree two and duality gives the
polynomials $\sum_r e(H^r(A\times B))t^r$ in the two cases:
\[
  1+2t^2+3t^4+2t^6+t^8,\qquad
  1+3t^2+6t^4+3t^6+t^8.
\]
The group hypotheses in this calculation are only needed to give
the numerical values in the table.
\section{Symmetric cubes and third cohomology}\label{cu:section}

For two abelian surfaces $A,B$, the key factor in degree three is
$\Sym^2 H^1(A)\otimes H^1(B)$. Its degree is $40$. We realize it
using the first graded piece of a maximal parabolic in a group of
type $E_8$. The smaller diagrams $D_5,E_6,E_7$ enter when the
second parameter splits. At ramified
places we will only need to compare local gamma factors after a change
of field on which the Weil actions become abelian.

\begin{theorem}\label{cu:main}
Let $F$ be totally real and let $k/F$ be a finite tower of cyclic
extensions, possibly empty. Let $A,B$ be abelian surfaces over $k$,
each geometrically isogenous to a surface over $F$. They may coincide.
Write $V_A=H^1(A)$ and likewise for the other varieties.
Use the arithmetic input of Proposition~\ref{ar:frame} and the
stable field results of \cite[Theorem~A and \S5.4]{GoelAS}.
Let $M$ be any one of the spaces
\begin{equation}\label{cu:list}
\begin{gathered}
 \Sym^3 V_A,\qquad
 \Sym^2 V_A\otimes V_B,\qquad V_A^{\otimes 2}\otimes V_B,\\
 H^3(A^a\times B^b)\qquad (a,b\ge 0).
\end{gathered}
\end{equation}
For every actual finite image twist $\tau$ satisfying
\eqref{ct:induction}, the function $\Lambda_k(M\otimes\tau,s)$
is entire and all its zeros lie on $\Re s=1/2$. In arithmetic
coordinates this is the line $\Re s_{\rm ar}=2$.

More generally, if $E,E'$ are elliptic curves over $F$, base changed
to $k$, one may take
\begin{equation}\label{cu:elliptic}
 M=\Sym^2 V_A\otimes W,\qquad
 W=\Sym^j V_E\ \ (0\le j\le 3)
       \quad\text{or}\quad W=V_E\otimes V_{E'} .
\end{equation}
For even weights use also Proposition~\ref{ar:comparison}.
The quotient $\Lambda_k(M\otimes\tau,s)/Z_k(s)^{e(M\otimes\tau)}$
is entire and all its zeros lie on $\Re s=1/2$.
The unmodified function has pole order $e(M\otimes\tau)$ at
each of $0,1$ and no other poles, and its zeros lie on the same
unitary line. The arithmetic centre is $(3+j)/2$ for the first
choice of $W$ and $5/2$ for the second.
\end{theorem}

In particular, taking the Jacobian gives the symmetric cube of the
first cohomology of every smooth projective geometrically connected
curve of genus two over a totally real field. The untwisted degrees
in \eqref{cu:list} are $20,40,64$ and $\binom{4a+4b}{3}$,
respectively. For instance the last degree is $220$ for $A^3$.

\subsection{Descending a functional equation from powers}

Let $k$ be a finite extension of a totally real field $F_0$.
By a family of parameters we mean one tempered parameter at each
place of $k$, of bounded dimension, unramified with trivial monodromy
at almost all places. The finite parameters are Frobenius semisimple
in the $W_{k_v}\times\SL_2(\C)$ convention, with finite inertia image.
For $D/k$ we use the restrictions to every place of $D$.
We say that a finite parameter \emph{splits over the Weil group}
if it is a sum of terms
\[
                 \chi\boxtimes\Sym^a\C^2,\qquad a\ge 0 ,
\]
where $\chi$ is a unitary Weil character, possibly ramified.
Equivalently, the image of the Weil factor is abelian. The
$\SL_2$ factor remains in the parameter.

\begin{lemma}\label{cu:power}
Let $R$ be a family of parameters and let $B_1,\ldots,B_t$ be
finitely many auxiliary families over $k$. Write $A_D(s)$ and
$A_D^\vee(s)$ for the completed products of $R|_D$ and $R^\vee|_D$,
including all places and using the same unitary variable.
Suppose that both products over $k$ extend to single-valued meromorphic
functions on $\C$. Let $U/F_0$ range over finite totally real extensions and put
$D=kU$. Suppose that whenever all the $B_i|_D$ split over the
Weil group at every finite place, both products over $D$ extend
meromorphically to $\C$ and satisfy
\[
                  A_D(s)=u_D(s) A_D^\vee(1-s)
\]
with $u_D$ entire and nowhere zero. Then this functional equation
holds over $k$ with an entire, nowhere vanishing multiplier.
If all $u_D$ have the form $c_D\exp(b_Ds)$, the same is true over $k$.
\end{lemma}

\begin{proof}
At a finite place $v$ let $r$ be the direct sum of the Weil parts
of the $B_i$. Some positive power of a Frobenius lift acts under $r$
by an element centralizing the finite inertia image. It also
commutes with the Frobenius lift, so $r(W_{k_v})$ is finite modulo
its centre. The resulting finite quotient of the Weil group
corresponds to a finite Galois extension $L_v/k_v$.
Indeed the action of the Frobenius powers on this quotient extends
from $\Z$ to $\widehat{\Z}$, and the inertia kernel is open in
inertia. Thus $r(W_{L_v})$ is central in $r(W_{k_v})$.

Only finitely many $v$ need such an extension. We can choose a
finite totally real Galois extension $L/F_0$ such that every
completion of $kL$ above one of these places contains the indicated
$L_v$. At each place of $F_0$ below them, take the compositum of
the local normal closures over that completion of $F_0$. Take the
minimal polynomial of a primitive element and append distinct linear
factors coprime to it to make the degrees agree at all the chosen
places. At the real places choose polynomials of that degree with
distinct real roots. Weak approximation on the coefficients and
Krasner's lemma give a polynomial over $F_0$ whose splitting field
has the required properties. Local normality gives the assertion
for every place above those chosen. If no places need extending,
take $L=F_0$.

Put $G=\Gal(kL/k)$ and regard it as a subgroup of $\Gal(L/F_0)$.
For each cyclic subgroup $C\subset G$ put
$D_C=(kL)^C=kL^C$. The equality follows by computing the subgroup
fixing $kL^C$. At a place $w$ of $D_C$ above $v$, and $z$ of $kL$
above $w$, the quotient of $W_{(D_C)_w}$ by $W_{(kL)_z}$ is a
subgroup of $C$. The image under $r$ is generated by a central
subgroup and one element, hence is abelian. At all other finite
places splitting persists under restriction. Since $L^C$ is totally
real, the second hypothesis applies over $D_C$.

There are integers $N>0$ and $a_C$ such that
\begin{equation}\label{cu:ind}
 N\,\mathbf 1_G=\sum_{[C]}a_C\Ind_C^G\mathbf 1_C .
\end{equation}
In fact, evaluate the permutation characters at a generator of each
representative $C$. An entry in column $C'$ can be nonzero only if
$C$ is conjugate into $C'$, and a diagonal entry is
$[N_G(C):C]$. Ordering by size gives a triangular matrix invertible
over $\Q$. Solve for the constant column and clear denominators.
Each row gives the values at all elements generating conjugates
of the corresponding cyclic subgroup.

Restricting \eqref{cu:ind} to decomposition groups and applying
the local projection formula \eqref{ct:projection} gives
\[
 A_k(s)^N=\prod_{[C]}A_{D_C}(s)^{a_C},\qquad
 A_k^\vee(s)^N=\prod_{[C]}A_{D_C}^\vee(s)^{a_C}.
\]
These are identities with all local factors, first in the region of
absolute convergence and then by continuation. The meromorphic
function $B(s)=A_k(s)/A_k^\vee(1-s)$ therefore satisfies
$B(s)^N=\prod_{[C]}u_{D_C}(s)^{a_C}$. Its order at every point is
zero. For exponential multipliers, $NB'/B$ is constant.
\end{proof}

The hypothesis on continuation over $k$ is essential to this argument.
The power identity controls the divisor of a function already
meromorphic over $k$. It does not supply a single-valued root.

\subsection{An exterior square paired with a parameter of degree at most four}

For an isobaric representation we use the direct sum of the full
local parameters, including the auxiliary $\SL_2$ at finite places.
For families $P,W$ of respective degrees $5,m$, set
\begin{equation}\label{cu:operation}
                    R(P,W)=\bigwedge\nolimits^2 P\otimes W .
\end{equation}
We use $\doteq$ for equality up to a factor $c\exp(bs)$, where
$c\ne 0$ and $b$ are constants.

\begin{proposition}\label{cu:ls}
Let $P,W$ be the parameter families of tempered unitary isobaric
representations of $\GL_5$ and $\GL_m$ over a number field, where
$1\le m\le 4$. The completed products for $R=R(P,W)$ and $R^\vee$
have single-valued meromorphic continuation to $\C$. If $P$ and
$W$ split over the Weil group at every finite place, these
continuations satisfy
\[
                       \Lambda(R,s)\doteq\Lambda(R^\vee,1-s).
\]
\end{proposition}

\begin{proof}
\emph{The cuspidal case and the dual representation.}
First suppose that both inputs are cuspidal.
Take a split simply connected group $G$ with a diagram formed from
an $A_4$ chain and an $A_{m-1}$ chain by adjoining a vertex
$\alpha$ adjacent to the third vertex of the first chain and
the last of the second. For $m=1$ omit the second chain.
For $m=1,2,3,4$ the types are $D_5,E_6,E_7,E_8$, respectively.
Let $M$ be the standard Levi obtained by deleting $\alpha$.

In $\Z^5\oplus\Z^m$ denote the coordinate vectors by $e_i,f_j$.
Represent the retained simple coroots by $e_i-e_{i+1}$ and
$f_j-f_{j+1}$, and the deleted coroot by $e_4+e_5+f_m$.
The adjacent differences, regarded as roots in the dual lattice,
pair with this last vector by $-1$ precisely at the specified
vertices and by zero elsewhere. These coroots form a basis for
\[
  \{(a,b)\in\Z^5\oplus\Z^m:\textstyle\sum_i a_i=2\sum_j b_j\}.
\]
Indeed the differences span the kernel of the two sums, and the
last vector has sums $(2,1)$. Since the original group is simply
connected, the coroots generate its full cocharacter lattice.
The root datum of the Levi thus identifies
\begin{equation}\label{cu:levi}
 M=\ker\big(d:\GL_5\times\GL_m\longrightarrow\mathbb G_m\big),
 \qquad d(g,h)=\det(g)\det(h)^{-2}.
\end{equation}
Choose $u,v\in\Z$ with $5u-2mv=1$. The map
$z\mapsto(z^u I_5,z^v I_m)$ splits $d$ centrally, so the ambient
product is $M\times\mathbb G_m$. Its external tensor product of
cuspidal representations restricts to an irreducible unitary cusp
form on $M$. Indeed the second direct factor acts by a character,
and the unipotent radicals for the cuspidality tests are unchanged.
Every cuspidal representation of a general linear group is globally
generic. The corresponding Whittaker integrals restrict to the
same integrals on $M$.
A diagonal change of the generic character can be made inside
$M$, since its central correction has no effect on conjugation.

In the dual group, grade the positive root spaces by the coefficient
of the deleted simple coroot. The degree one space is generated as a
dual Levi module by the root vector of weight $e_4+e_5+f_m$.
Indeed each iterated bracket of simple positive root vectors in
this degree contains that vector once, and the Jacobi identity
expresses it by successive actions of retained root vectors.
The generator is a lowest weight vector, since subtracting a retained
simple coroot does not give a root. Complete reducibility therefore
gives the irreducible module with this lowest weight. Pulled back to
$\GL_5(\C)\times\GL_m(\C)$, it is
$\bigwedge^2\C^5\otimes\C^m$, with weights
\begin{equation}\label{cu:weights}
           e_i+e_j+f_h,\qquad 1\le i<j\le 5,\quad 1\le h\le m .
\end{equation}
The two coordinate sums fix the central character. Each weight is
trivial on the kernel $(zI_5,z^{-2}I_m)$ of the dual quotient.
In particular there is no additional determinant twist.

This space is exactly the weight space for the corresponding
nontrivial character of the connected dual Levi centre.
The unramified product of the first graded piece therefore agrees
with that of \eqref{cu:operation} outside a finite set $S$ containing
the archimedean places and all exceptional places. Meromorphic
continuation follows from \cite[Proposition~1 and the paragraph
preceding it]{ArthurEndo}. Enlarge $S$ if necessary. Restoring
the prescribed finite rational factors and archimedean gamma
factors preserves this conclusion, as does passing to the dual.
This part of the proof requires no comparison of ramified gamma
factors.

\emph{The functional equation for split Weil actions.}
Choose the global Whittaker character compatibly with the splitting
of the group, including the ramified places of the character in $S$.
Write $\gamma^{\rm Sh}_{1,v}$ for the local factor of this first
piece. The global equation of \cite[Theorem~3.5(4), (3.14)]{Shahidi90}
is
\begin{equation}\label{cu:sh}
 L^S(s,R)=\Big(\prod_{v\in S}\gamma^{\rm Sh}_{1,v}(s)\Big)
                                  L^S(1-s,R^\vee).
\end{equation}
We claim that at each $v\in S$,
\begin{equation}\label{cu:gamma}
 \gamma^{\rm Sh}_{1,v}(s)\doteq
              \frac{L_v(1-s,R_v^\vee)}{L_v(s,R_v)} .
\end{equation}
At the archimedean places this follows from
\cite[Theorem~3.5(1), (3.9)]{Shahidi90}.

At a finite place use the assumed decomposition into Weil characters
with their $\SL_2$ factors. By the tempered classification and local
Langlands correspondence for general linear groups, each input is a
normalized induction of the twists of Steinberg representations
attached to these summands. For $\chi\boxtimes\Sym^a\C^2$ the
corresponding twist embeds in the normalized upper triangular
principal series with ordered characters
\[
         \chi|\cdot|^{a/2},\ \chi|\cdot|^{a/2-1},
                        \ \ldots,\ \chi|\cdot|^{-a/2}.
\]
To see the order, take the smooth dual of the Steinberg quotient
of the unnormalized induction of the trivial character and use
self-duality of the untwisted Steinberg representation. The resulting
normalized inducing character is the square root of the Borel modulus.
Then twist by $\chi$. Exactness and transitivity of normalized
induction give embeddings for the two full inputs. By the central
splitting in \eqref{cu:levi}, restriction gives an embedding for the
Levi as well. Write $\lambda_i,\mu_h$ for the resulting inducing
characters of the two diagonal tori, including the norm shifts.

Apply the subrepresentation formula
\cite[Theorem~3.5(3), (3.13)]{Shahidi90} with smaller Levi the torus.
The Weyl element $w_0^G w_0^M$ has as inversion set the positive
roots outside the Levi. A reduced decomposition thus includes each
coroot in \eqref{cu:weights} once in degree one. Each rank one
calculation uses the two opposite root groups and the Weyl
representative in their $\SL_2$. Restricting the normalized
induction and the intertwining and Whittaker integrals to this
root subgroup gives the rank one calculation for the inducing
character composed with the coroot. For an unramified character
the direction of the ratio is fixed by \cite[(3.9)]{Shahidi90}.
We use the Weyl representative and the corrected dual convention of
\cite[\S2.6, (S1), Remarks~2.6.1--2.6.3 and
Proposition~2.6.6]{Atobe}. The resulting rank one factor is the Tate
gamma factor. If the character is ramified both local $L$-factors
are $1$, and this gamma factor is an exponential unit. Consequently
\begin{equation}\label{cu:tate}
 \gamma^{\rm Sh}_{1,v}(s)\doteq
       \prod_{i<j}\prod_{h=1}^m
       \gamma(s,\lambda_i\lambda_j\mu_h,\psi_v).
\end{equation}
Here changes of additive character and the local epsilon factors
contribute only nonvanishing exponential factors.

The characters on the right are those of the Weil representation
obtained from $R_v$ by inserting the norm shifts and forgetting the
monodromy operator. We now recover its kernel. A summand
$\xi\boxtimes\Sym^a\C^2$ of $R_v$ with $\xi$ ramified contributes
a unit to both sides of \eqref{cu:gamma}. Otherwise put
$x=\xi(\Frob_v)q_v^{-s}$. Its contribution in \eqref{cu:tate} is
\[
 \prod_{b=-a/2}^{a/2}
          \frac{1-xq_v^{-b}}{1-x^{-1}q_v^{b-1}}
 \ \doteq\ \frac{1-xq_v^{-a/2}}{1-x^{-1}q_v^{-1-a/2}},
\]
with increments of one. The denominator at $b$ and the numerator
at $b-1$ differ by a nonzero monomial. The two surviving factors
give precisely the ratio from the monodromy kernels for the
summand and its dual. This proves \eqref{cu:gamma}, and substitution
into \eqref{cu:sh} gives the asserted completed equation.

\emph{Isobaric sums.}
If $P$ is cuspidal, apply the preceding argument to each cuspidal
summand of $W$. The splitting condition passes to each summand.
Otherwise write $P=\boxplus_i P_i$ with all ranks at most four.
The parameter identity at every place is
\[
 \bigwedge\nolimits^2 P
  =\bigoplus_i\bigwedge\nolimits^2 P_i
             \ \oplus\ \bigoplus_{i<j}P_i\otimes P_j .
\]
For ranks one, two and three the exterior squares are zero, the
determinant, and the dual twisted by the determinant, respectively.
For rank four use \cite[Theorem~5.3.1]{Kim} with the local
identification at the remaining places in \cite{Henniart}.
Two different blocks have ranks with sum at most five. Apart from
character twists the tensor products required are $2\times 2$ and
$2\times 3$. Use \cite[Theorem~M]{Ram} with
\cite[Propositions~5.1.2, 5.1.5 and their proofs]{Kim}, and
\cite[Theorem~A and the local prescription preceding it]{KS},
respectively. These transfers give the full local parameters.
They remain tempered, so the isobaric constituents are unitary.
Taking the completed Rankin--Selberg products against the cuspidal
summands of $W$ proves both conclusions in this case.
\end{proof}

\subsection{The degree forty factor over the original field}

\begin{proof}[Proof of Theorem~\ref{cu:main}]
Write $\mathbf L=\overline{\Q}_\ell(-1)$ and let $P_A$ denote the
primitive part of $\bigwedge^2 V_A$. By Lemma~\ref{fa:adjoint},
\begin{equation}\label{cu:adjoint}
            \bigwedge\nolimits^2P_A\simeq\Sym^2 V_A\otimes\mathbf L .
\end{equation}
A Tate factor disappears under unitary normalization. Thus for
$W=V_B$ or either choice in \eqref{cu:elliptic}, the unitary
parameter of $\Sym^2 V_A\otimes W$ is \eqref{cu:operation}
for the normalized parameters of $P_A,W$.

\emph{Continuation before reflection.}
First take a finite order character $\eta$ of $\Gamma_k$.
Use \eqref{ct:brauer} with the auxiliary field chosen for the given
finite list of surfaces and elliptic curves.
Over each field $D_J$ in that formula we have the realizations
of Section~\ref{ct:stable}. We explain why these give the two
actual isobaric inputs to Proposition~\ref{cu:ls}.

The degree six realization of $H^2(A)$ over $D_J$ contains the
trivial character in unitary normalization. Indeed, the polarization
line $\mathbf L$ gives a one-dimensional cuspidal constituent by
\cite[Theorem~A, third assertion]{GoelAS}. Its normalized character
is trivial at almost all places, hence globally trivial by strong
multiplicity one. The comparison at every place in that theorem is
for the \emph{whole} cohomology. Remove one copy of the trivial
automorphic character. Cancellation of the trivial summand in the
semisimple parameter on $W_{D_{J,w}}\times\SL_2(\C)$ at a finite
place $w$, and likewise at infinity, gives exactly $P_A$.
All other trivial constituents are retained.

For $V_B$ use \cite[Theorem~A]{GoelAS} directly. The same theorem
gives the two-dimensional realizations of $V_E$ and $V_{E'}$.
For a cuspidal binary input use the adjoint and symmetric cube
transfers with the local parameters of
\cite[pp.~838--839, Theorem~B and its preceding discussion]{KS},
twisting the adjoint by the determinant for the symmetric square.
For two cuspidal binary inputs use the $2\times2$ transfer of
the proof of Proposition~\ref{cu:ls}. If a binary parameter is the
sum of two automorphic characters, take the symmetric powers by
monomials and the tensor products by character twists.
All these operations preserve temperedness. Absorb the character
$\lambda_J\,\eta|_{\Gamma_{D_J}}$ of \eqref{ct:brauer} in the
second input by class field theory.

Proposition~\ref{cu:ls} now gives meromorphic continuation of each
completed product over $D_J$ and of its dual. By \eqref{ct:projection}
the signed product with exponents $m_J$ is the desired completion over
$k$, including its ramified places. This proves meromorphic continuation
for the twist by $\eta$ and for its dual, independently of any
splitting at the finite places.

\emph{Reflection.}
Apply Lemma~\ref{cu:power} with $F_0=F$, using the normalized parameters
of $P_A$ and $W\otimes\eta$ as the auxiliary families and
\eqref{cu:operation} as $R$. To check its second hypothesis, let
$U/F$ be any finite totally real extension. Then $D=kU$ is again
the top of a cyclic tower starting at $U$. The original models over
$F$ base change to $U$, and geometric isogenies persist. Repeat the
preceding construction over $D$, choosing the auxiliary field anew.
The full local matching in \cite[Theorem~A and \S5.4]{GoelAS}
ensures that the parameters used in this new construction are the
restrictions of the original geometric parameters at every place.
If the two parameters over $D$ split over the Weil group at every
finite place, they still split after further restriction and
twisting by the inducing lines. The second assertion of
Proposition~\ref{cu:ls} gives the functional equation for each of
the completed products in this new induction. Multiplying gives
the equation over $D$. Lemma~\ref{cu:power} therefore gives
\eqref{ct:reflection} over $k$.

For a general $\tau$ in \eqref{ct:induction}, apply the character
case just proved over each $k_\alpha$, starting from $F_\alpha$.
Using \eqref{ct:projection} again proves meromorphic continuation
and \eqref{ct:reflection} over $k$ for all the indicated
$\Sym^2 V_A\otimes W$ with twist $\tau$.

\emph{Extraction of the symmetric cube.}
In the rest of the proof let $[N]=\Lambda_k(N\otimes\tau,s)$, so
$[N\otimes\mathbf L]=[N]$. Splitting the first two tensor factors
into symmetric and alternating tensors gives
\begin{equation}\label{cu:tensor}
 [V_A^{\otimes 2}\otimes V_B]
  =[\Sym^2 V_A\otimes V_B]\,[P_A\otimes V_B]\,[V_B].
\end{equation}
The last two terms have meromorphic continuation and reflection
by the second identity of \eqref{fa:prim} with the factors
interchanged and by Proposition~\ref{ct:continuation}.

For a four-dimensional space $V$ there are equivariant decompositions
\[
 \Sym^2 V\otimes V\simeq\Sym^3 V\oplus\mathbb S_{(2,1)} V,
 \qquad
 V\otimes\bigwedge\nolimits^2 V\simeq
                  \mathbb S_{(2,1)} V\oplus\bigwedge\nolimits^3 V .
\]
Indeed the two eigenspaces of a transposition on the standard
representation of the symmetric group on three letters have
dimension one. Use this in the decomposition of $V^{\otimes 3}$
under that group. For $V=V_A$, polarization identifies
$\bigwedge^3 V_A$ with $V_A\otimes\mathbf L$. Since
$\bigwedge^2 V_A=P_A\oplus\mathbf L$, cancellation in the category
of algebraic representations of $\GSp_4$ gives
$\mathbb S_{(2,1)}V_A\simeq V_A\otimes P_A$. Consequently
\begin{equation}\label{cu:cube}
          [\Sym^3 V_A]=
                 \frac{[\Sym^2 V_A\otimes V_A]}{[V_A\otimes P_A]} .
\end{equation}
This decomposition precedes taking monodromy kernels and inertia
invariants. It also respects the archimedean parameters. Both
functions in the quotient have meromorphic continuation and the
corresponding dual equations, so the quotient does as well.

In $H^3(A^a\times B^b)$ the terms supported on one or two factors
are covered by Proposition~\ref{ct:continuation}. In every remaining
term three copies contribute $H^1$ each. Two of those copies are
equal, so \eqref{cu:tensor} applies, possibly after interchanging
$A$ and $B$. This proves continuation and reflection in every case.

\emph{The prime estimate for each summand.}
All spaces used here arise from first cohomology by the factor
projections, tensor operations, permutations and polarization
contractions of the arithmetic comparison. The symmetric and
alternating projectors commute with that comparison, as do the
primitive projectors. Proposition~\ref{ar:descent} therefore
gives \eqref{an:one} for the actual representation $M\otimes\tau$
and its dual after removal of their invariant terms. In particular
we apply the estimate directly to the symmetric cube in
\eqref{cu:cube}. A quotient of functions satisfying separate
upper bounds need not inherit either bound.
For the odd weights the invariant term vanishes by
Proposition~\ref{ar:odd}. For the even weights in
\eqref{cu:elliptic}, Proposition~\ref{ar:identify} applies to the
indicated tensor summands since the geometric simple factors of
the underlying product have dimension at most two.
Lemma~\ref{ct:units} and Proposition~\ref{an:transfer} give
entireness of the quotients, including cancellation at any
denominator zeros on the critical line in \eqref{cu:cube}.
Proposition~\ref{ar:zeta} gives the claimed assertion for the
unmodified products as well.
\end{proof}

By hard Lefschetz the same zero statement holds in degree $2d-3$
for $d=\dim(A^a\times B^b)\ge 2$, with the corresponding shift of
the arithmetic variable. The repetition of a factor in the proof
of \eqref{cu:tensor} is significant. For three distinct surfaces,
the term $V_A\otimes V_B\otimes V_C$ need not have a repeated
factor, and the argument gives no general continuation for it.
\section{Weil restriction and the two Asai signs}\label{wr:section}

Let $F$ be totally real and let $k/F$ be a finite tower of cyclic
extensions, possibly empty.
For each $i$ let $F_i/F$ be a finite extension with $F_i$ totally real,
and let $A_i/F_i$ be an elliptic curve or an abelian surface. Consider
\begin{equation}\label{wr:input}
 X=\prod_i\bigl((\Res_{F_i/F}A_i)_k\bigr)^{b_i},
 \qquad b_i\ge1,\qquad g=\dim X=\sum_i b_i[F_i:F]\dim A_i .
\end{equation}
No normality assumption on $F_i/F$ is needed. The dimension $g$ can
be arbitrarily large. In degree two the essential point is that a
Galois element can interchange the two labels of a tensor. The signs of
this interchange in the exterior and symmetric squares are opposite.

For a quadratic extension $E/K$ write $\varepsilon_{E/K}$ for its
quadratic character. Denote ordinary tensor induction by
$\operatorname{As}^+_{E/K}$ and its twist by $\varepsilon_{E/K}$ by
$\operatorname{As}^-_{E/K}$. For a representation $U$ of $\Gamma_E$
and $c\in\Gamma_K\setminus\Gamma_E$, the plus sign means
\begin{equation}\label{wr:convention}
 \begin{aligned}
 h&\longmapsto U(h)\otimes U(chc^{-1}) &&(h\in\Gamma_E),\\
 c&\longmapsto (1\otimes U(c^2))\circ\iota,
       &\qquad&\iota(x\otimes y)=y\otimes x.
 \end{aligned}
\end{equation}
The same convention applies to local parameters. At a split place we
take the tensor product of the two upper parameters. At a finite place
we use the diagonal action of the auxiliary $\SL_2$.

\begin{theorem}\label{wr:main}
Let $\tau$ be an actual continuous finite image representation of
$\Gamma_k$ satisfying \eqref{ct:induction} over $F$. For each of the following
$M$, put $T=M\otimes\tau$. Then
\begin{equation}\label{wr:result}
 \frac{\Lambda_k(T,s)}{Z_k(s)^{e(T)}}
 \quad\text{is entire and has no zeros in }\Re s\ne\tfrac12 .
\end{equation}
The original completion has all its zeros on the same line and
has no poles except possibly at $0$ and $1$. At both points the
pole order is $e(T)$, with order zero meaning a regular nonzero value.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $X$ as in \eqref{wr:input}, or any abelian variety $k$-isogenous to
it, take $H^r(X)$ with $0\le r\le 2g$ and $\min(r,2g-r)\le2$,
$H^1(X)^{\otimes2}$, or
$\Sym^2 H^1(X)$.
\item Let $D/F$ be quadratic with $D$ totally real, and $A/D$ an
elliptic curve or an abelian surface. If $E=kD$ is quadratic over $k$,
take $\operatorname{As}^{\pm}_{E/k}U$ with either sign, where
$U=H^i(A_E)$ in any degree or $U=P_{A_E}$ in the surface case.
The weight is twice that of $U$.
\item If $D/F$ is as in \textup{(ii)} and $A/D$ is an abelian surface,
take every $H^r((\Res_{D/F}A)_k)$, also when $D\subseteq k$.
\end{enumerate}
For trivial $\tau$, set
\[
 n_X=\rank\bigl(\NS(X_{\bar k})^{\Gamma_k}\bigr),\qquad
 d_X=\dim_{\Q}\End^0_k(X).
\]
The multiplicities for $H^2(X)$, $H^1(X)^{\otimes2}$ and
$\Sym^2H^1(X)$ are respectively $n_X$, $d_X$ and $d_X-n_X$.
\end{theorem}

At a finite place $v$ inert and unramified in $E/K$, let
$\alpha_1,\ldots,\alpha_n$ be the normalized upper Frobenius roots
of an unramified $U$. With
$t=q_v^{-s}$ and $\delta\in\{1,-1\}$ the reciprocal local factor is
\begin{equation}\label{wr:inert}
 \prod_i(1-\delta\alpha_i t)
 \prod_{i<j}(1-\alpha_i\alpha_jt^2).
\end{equation}
In fact \eqref{wr:convention} acts by $\delta\alpha_i$ on the
diagonal tensor of the $i$th eigenvector with itself. It exchanges the
two tensors indexed by $i,j$ with return scalar $\alpha_i\alpha_j$.
This also shows why changing the sign affects only the first product.

\subsection{The completed Asai function}

\begin{lemma}\label{wr:analytic}
Let $E/K$ be a quadratic extension of number fields. Suppose a family
of local parameters $U$ over $E$ is realized at every place by a
tempered unitary isobaric sum on a general linear group, in unitary
normalization. For every unitary Hecke character $\chi$ of $K$, the
completed function of $\operatorname{As}^{\pm}_{E/K}U\otimes\chi$
continues meromorphically to $\C$ and satisfies the functional equation
with its dual, up to an entire nonvanishing multiplier.
\end{lemma}

\begin{proof}
First suppose the realization is cuspidal, the sign is positive
and the twist is trivial. We use the numbering of arXiv:1812.00053v3
in \cite{BPAsai}. The parameter of \cite[\S3.2]{BPAsai} is
\eqref{wr:convention}. Use a nontrivial additive character of
$\mathbb A_K/K$ and its pullback by $x\mapsto\Tr_{E/K}(\xi x)$
for a nonzero $\xi\in E$ of trace zero. In the Euler product of
the global integral of \cite[Theorem~3.7.1]{BPAsai} take the
standard data outside a finite set $S$ containing the infinite places.
Normalize the local quotient measures there to give volume one to
the image of the maximal compact subgroup. The local integrals are
then the local $L$-factors by \cite[Lemma~3.6.1]{BPAsai}.
At $v\in S$, choose a local integral $I_v(s)$ which is not identically
zero. Such a choice follows from \cite[Lemma~3.3.3]{BPAsai} by taking
one term of a nonzero finite sum. Write $L_v(s)$ for the plus Asai
factor and $I_v^*,L_v^*$ for the integrals with transformed data and
the factors for the dual. At split and nonsplit places, respectively,
\cite[Theorems~3.4.1 and 3.5.1--3.5.2]{BPAsai} give meromorphic
continuation and
\[
 \frac{I_v^*(1-s)}{L_v^*(1-s)}
       =u_v(s)\frac{I_v(s)}{L_v(s)}
\]
with $u_v$ an entire unit. This follows by writing the local gamma
factor as the ratio of the two $L$-factors times the epsilon factor.
The standard dual data can be used outside $S$, enlarging $S$ at
the outset. Dividing the global integral by
$\prod_{v\in S} I_v(s)/L_v(s)$ gives the completed function.
The global reflection of the integral and the displayed identity
give the asserted reflection as an identity of meromorphic functions.
For rank one the same assertion is the Hecke functional equation.

To absorb a twist, write $C_K$ and $C_E$ for the id\`ele class groups.
The natural map $i:C_K\to C_E$ is a closed embedding. Indeed,
$E^\times\cap\mathbb A_K^\times=K^\times$, and
$|i(x)|_E=|x|_K^2$. Compactness of the kernel of the module on $C_K$
makes $i$ proper. The character extension theorem
\cite[Corollary~4.42]{Folland} gives a unitary character $\mu$ of
$C_E$ restricting to $\chi$. By the transfer formula of class field
theory, or the character case of \cite[\S3.2]{BPAsai},
\begin{equation}\label{wr:twist}
 \operatorname{As}^+_{E/K}(U\otimes\mu)
       =\operatorname{As}^+_{E/K}(U)\otimes\chi .
\end{equation}
At split places this is the product of the two upper characters.
For the minus sign extend $\chi\varepsilon_{E/K}$ instead.
The character $\mu$ is used only on the automorphic side.

Finally write $U=\bigoplus_a U_a$ by the cuspidal summands, retaining
indices for repetitions. If $\sigma$ denotes the nontrivial element of
$\Gal(E/K)$, then
\begin{equation}\label{wr:sum}
 \operatorname{As}^{\pm}_{E/K}U
  \simeq\bigoplus_a \operatorname{As}^{\pm}_{E/K} U_a
   \ \oplus\!\!\bigoplus_{a<b}\Ind_E^K
                 (U_a\otimes U_b^\sigma).
\end{equation}
For local parameters the induction in this notation is local Weil
induction. The formula is \cite[(3.2.2)]{BPAsai} at nonsplit places,
and the expansion of a tensor product at split places. The negative
sign leaves the induced terms unchanged since $\varepsilon_{E/K}$
restricts trivially over $E$. For each such term the required
function over $E$ is a Rankin--Selberg function, with the pullback
of $\chi$ included in one cuspidal factor. Local induction gives
the completed identity and its dual. Multiplication proves the lemma.
\end{proof}

\subsection{A pair of conjugate factors}\label{wr:pair}

We first prove meromorphic continuation and reflection in
Theorem~\ref{wr:main} for a finite order character $\eta$ of $k$.
Begin with \textup{(ii)} and $U=H^i(A_E)$. List $A$ and its conjugate
over $D$ in \cite[Theorem~A]{GoelAS}, using also the version
\cite[\S5.4, (5.5)]{GoelAS} recalled in \S\ref{ct:stable}.
Let $K_0/\Q$ be the resulting totally real normal closure, and
put $L=DK_0$. This is Galois over $F$. The specified rational
primes split completely in $L$, since they split completely in
$D$ and in the field whose normal closure is $K_0$.

Use integral Brauer induction for the trivial character of
$\Delta=\Gal(kL/k)$ and tensor with $\eta$. By \eqref{ct:projection}
it suffices to handle the restriction to $T_J=(kL)^J$ for each
elementary subgroup $J$ in this decomposition, twisted by
$\eta|_{\Gamma_{T_J}}$ times the corresponding linear character.
Identify $J$ with its image in $\Gal(L/F)$, and put $B=L^J$.
Then
\begin{equation}\label{wr:stable}
 T_J=kB,\qquad (BD)K_0=L,\qquad
 \Gal(L/BD)=J\cap\Gal(L/D).
\end{equation}
Indeed the subgroup of $\Delta$ fixing $kB$ is precisely $J$.
The last group in \eqref{wr:stable} is solvable, $BD$ is totally real
and contains $D$, and the chosen primes still split completely there.
The extension $T_JD/BD$ comes from the cyclic tower $k/F$ by
compositum. Thus the cohomology of each of the two listed factors
has a tempered unitary isobaric realization over $T_JD$, with every
local parameter prescribed. This step allows $k$ and $L$ to intersect.

If $D\subseteq T_J$, restriction of either tensor induction to $\Gamma_{T_J}$
gives the ordinary tensor of the two conjugate factors. The completed
function follows from Rankin--Selberg theory over $T_J$. If
$D\nsubseteq T_J$, the two cosets still form a single orbit under
$\Gamma_{T_J}$. Taking $c$ in \eqref{wr:convention} inside
$\Gamma_{T_J}\setminus\Gamma_{T_JD}$ identifies the restriction with
the same sign of tensor induction from $T_JD/T_J$. Apply
Lemma~\ref{wr:analytic}, including the character of $T_J$ in that lemma.
These arguments apply in unitary normalization since tensor induction
doubles the weight. Restriction to a local Weil group uses the same
two orbit alternatives, with the monodromy group acting diagonally.
Consequently all the local factors are accounted for before applying
Brauer induction. The integer exponents in that induction yield
single valued meromorphic continuation and the dual reflection.

For a surface the primitive case follows from a decomposition over
the original field. Let $\chi_+=\mathbf1$ and
$\chi_-=\varepsilon_{E/k}$. The polarization and \eqref{wr:sum} give
\begin{equation}\label{wr:primitive}
 \begin{aligned}
 \operatorname{As}^{\pm}_{E/k}H^2(A_E)
    \simeq {}&\operatorname{As}^{\pm}_{E/k}P_{A_E}
       \oplus\bigl(\chi_\pm\otimes\mathbf L^{\otimes2}\bigr)\\
       &{}\oplus\Ind_{\Gamma_E}^{\Gamma_k}
                  (P_{A_E}\otimes\mathbf L).
 \end{aligned}
\end{equation}
Here the line over $E$ is the restriction of the Tate line over $k$.
The last term, after twisting by $\eta$, uses
Proposition~\ref{fa:primitive} over $E$ with $\eta|_{\Gamma_E}$,
since $E/D$ is a cyclic tower. Dividing the completed functions in
\eqref{wr:primitive} proves continuation and reflection for the
primitive term. Its dimension is $36-1-10=25$.

\subsection{Orbits of labels}\label{wr:orbits}

Now consider \textup{(i)}. Fix a totally real finite Galois extension
$R/F$ containing all the conjugates of the fields $F_i$. Over $kR$
write
\[
 V=H^1(X)=\bigoplus_{a\in S}V_a.
\]
A label specifies $i$, an embedding $F_i\hookrightarrow R$ over $F$,
and one of the $b_i$ copies. The spaces $V_a$ are the first
cohomologies of the corresponding conjugates. The labels are preserved
as distinct indices even for isomorphic factors. Their permutation
action factors through $G=\Gal(kR/k)\subseteq\Gal(R/F)$.
For a subgroup $J\le G$ the corresponding fixed field is
$kR^J$, by the argument of \eqref{wr:stable}. If $J$ fixes $a$, the
conjugate variety with label $a$ is already defined over $R^J$.
In particular an orbit of single labels in $V$ contributes ordinary
induction from $kR^J$ for a point stabilizer $J$. Over this field we
have a single curve or surface over a cyclic tower above the totally
real field $R^J$.

For $\delta=+,-$ write $Q_+(V)=\Sym^2 V$ and
$Q_-(V)=\bigwedge^2 V$. We have the decompositions
\begin{equation}\label{wr:squares}
 Q_\delta(V)=
   \bigoplus_{a\in S}Q_\delta(V_a)\ \oplus
   \bigoplus_{\{a,b\}\subseteq S,\ a\ne b}V_a\otimes V_b .
\end{equation}
For each unordered pair choose an ordering to identify the tensor
on the right. A permutation interchanging the labels acts by the
flip times the sign $\delta$. On the diagonal the exterior powers
are cohomology and the symmetric powers follow by dividing the
completed functions for the tensor square and the exterior square.
For elliptic curves the same argument applies, using the two copies
of the curve in Proposition~\ref{ct:continuation}.

For a pair let $J$ be its setwise stabilizer and let $J_0\le J$
fix both labels individually. If $J=J_0$, use the two ordinary factors
over $kR^J$ as in Proposition~\ref{ct:continuation}. Otherwise
$R^{J_0}/R^J$ is totally real quadratic and $kR^{J_0}/kR^J$ is still
quadratic. The two labels are conjugate over $R^J$ because the action
permutes only the embedding index of a fixed copy. The contribution
over $kR^J$ is exactly \eqref{wr:convention} with sign $\delta$ for
the extension $kR^{J_0}/kR^J$. The argument of \S\ref{wr:pair}
applies over this new base. In all cases ordinary induction from
the setwise stabilizer recovers the entire orbit, with the character
$\eta$ restricted to the corresponding field.

These decompositions hold on the full local parameters. Indeed, the
product over embeddings after base change is functorial for permutation
of embeddings. At a finite place choose a coefficient prime different
from the residue characteristic. Taking the Weil--Deligne parameter
commutes with restriction, tensor products and the indicated projectors.
One can also realize the two cross terms in \eqref{wr:squares} as
the images of $(1\pm\iota)/2$ on the two ordered tensors. Thus the
exchange action survives before taking the monodromy kernel and
inertia invariants. The Hodge parameters have the same permutation
action at infinity. Formula \eqref{ct:projection} now gives the
completed identities. Together the two squares give $V^{\otimes2}$.
The degrees complementary to $0,1,2$ follow by duality, with the
Tate twists removed by normalization. An isogeny over $k$ preserves
all the parameters used here.

\subsection{All degrees for a quadratic restriction}\label{wr:quadratic}

In \textup{(iii)}, if $D\subseteq k$, apply
Theorem~\ref{in:product} to the two factors, with $D$ as totally
real base. Indeed, adjoining $D$ to every step of the given tower
gives a cyclic tower from $D$ to $k$. Otherwise put $E=kD$,
write $U_i=H^i(A_E)$ and let
$\sigma$ denote the nonidentity element of $\Gal(E/k)$. For
$X=(\Res_{D/F}A)_k$ there is a decomposition
\begin{equation}\label{wr:all}
 \begin{aligned}
 H^r(X)\simeq {}&
  \bigoplus_{\substack{0\le i<j\le4\\i+j=r}}
       \Ind_{\Gamma_E}^{\Gamma_k}(U_i\otimes U_j^\sigma)\\
 &{}\oplus
   \begin{cases}
     \operatorname{As}^{(-1)^{r/2}}_{E/k} U_{r/2},
                   & r\ \text{even},\\
     0,            & r\ \text{odd}.
   \end{cases}
 \end{aligned}
\end{equation}
For $i\ne j$ the two bidegrees form a free orbit of size two.
Choosing one of them gives the induced representation. When $i=j$
the interchange of cohomology classes has sign $(-1)^{i^2}=(-1)^i$
by graded commutativity. In particular the equal bidegrees give a plus
Asai factor in degree four and a minus Asai factor in degree two.
The first line uses Proposition~\ref{ct:continuation} over $E$, and
the second uses \S\ref{wr:pair}. This proves the required continuation
and reflection for character twists in \textup{(iii)}.

\subsection{Finite twists and the prime estimate}

For each field $k_\alpha$ of \eqref{ct:induction} let $F_\alpha$
be its indicated totally real base containing $F$. Every
$F_i\otimes_F F_\alpha$ is a product of totally real fields and
Weil restriction commutes with this base change. In the quadratic
case the new algebra is either split or quadratic. If it splits
over $k_\alpha$, the restriction of either Asai sign is an ordinary
tensor over the tower with totally real base $F_\alpha D$.
Otherwise \eqref{wr:convention} over $k_\alpha$ gives
the same sign for $k_\alpha D/k_\alpha$. Thus we can repeat the
character argument over each $k_\alpha$ and return by
\eqref{ct:projection}. In the split case involving $P_A$ we use
Proposition~\ref{fa:primitive} for the two conjugate factors.
This gives the completed meromorphic functions for $T$ and its
normalized dual with the required reflection.

For the prime estimate use $T$ itself. The geometric simple factors
in \eqref{wr:input} have dimension at most two. In the construction
of Proposition~\ref{ar:descent} take the product polarization over the
labels and include their permutation field in the finite data. The
projectors onto individual labels are geometric endomorphisms,
permuted by the finite action. Each unordered pair orbit in
\eqref{wr:squares} therefore gives a stable direct summand. More
generally, for \textup{(ii)} take the two labels, apply $\bigwedge^i$
on each, and, for $P_A$, apply the conjugate polarization projectors.
The resulting two spaces are permuted. Their cross term in the
ordinary symmetric or exterior square of their direct sum is,
respectively, the plus or minus tensor induction. Explicitly, if
$p,q$ project onto the two conjugate spaces and $\iota$ interchanges
the tensor positions, the projectors are
\[
 \tfrac12(1\pm\iota)(p\otimes q+q\otimes p).
\]
They commute with $\mathcal N'$ because the labels can at most
exchange $p$ and $q$, and the flip commutes with the diagonal
action. This realizes each
sign as an actual representation, including after tensoring with
$\tau$. In degree zero one keeps the two labels as a permutation
space. The normalized dual is obtained by the dual operations.

Consequently Propositions~\ref{ar:descent} and~\ref{ar:identify}
supply \eqref{an:one} with exactly $e(T)$ copies of the scalar factor
removed. The local parameters used above are tempered in unitary
normalization, since the tensor constructions and finite permutation
actions preserve bounded Weil image in the convention with auxiliary
$\SL_2$. Lemma~\ref{ct:units} and
Proposition~\ref{an:transfer} prove \eqref{wr:result}. The assertion
for the original function follows from the scalar conclusion in
Proposition~\ref{ar:zeta}. Finally the polarization and Faltings's
homomorphism theorem identify the invariants of $V^{\otimes2}(1)$ with
the endomorphisms over $k$ after extending scalars. The exterior square
corresponds to the Rosati symmetric part and hence to rational
N\'eron--Severi invariants, as in Proposition~\ref{fa:pair}.
This proves the multiplicity formulas and Theorem~\ref{wr:main}.

\begin{example}\label{wr:example}
Suppose $E/k$ is quadratic as in \eqref{wr:all} and the connected
derived monodromy group on the two conjugate first cohomologies over
$E$ is $\Sp_4\times\Sp_4$, acting by the two standard representations.
In degree four the terms with $(i,j)=(0,4),(1,3),(2,2)$ have
dimensions $2,32,36$, with sum $70$. Their respective untwisted
multiplicities are $1,0,1$. The first contribution is the invariant
line of a permutation representation on two Tate lines. The second
vanishes by independence. In the third, only the tensor of the two
polarization lines survives the connected group after twisting by
$(2)$, and the plus sign fixes it. Thus the poles at the arithmetic
points $2$ and $3$ both have order two. Over $E$ the two top degree
lines are separately fixed and the order increases to three.
\end{example}

\begin{corollary}\label{wr:cubic}
For $X=(\Res_{D/F}A)_k$ as in Theorem~\ref{wr:main}\textup{(iii)} the
conclusion \eqref{wr:result} holds for $H^3(X^a)$ and
$H^{8a-3}(X^a)$ for every $a\ge1$, with the same allowed twists.
\end{corollary}

\begin{proof}
For character twists, in the nonsplit case decompose over $E$ by
the bidegrees on $A^a\times(A^\sigma)^a$. No equal bidegrees sum to
three. Each orbit is therefore induced from one specified bidegree.
Expanding that bidegree gives $H^3$ of a single factor, a product
of $H^2$ and $H^1$, or three first cohomologies. In the last case
at least two come from the same surface, so
Theorem~\ref{cu:main} supplies the tensor with that repetition.
The first two cases follow from Proposition~\ref{ct:continuation}.
In the split case use the same terms over $k$. Passing to the fields
of \eqref{ct:induction} repeats these alternatives. The prime
estimate for the whole degree with the actual twist now applies as
above, and duality gives the complementary degree.
\end{proof}
\section{Triangular sums on fixed intervals}\label{wi:section}

We return to the analytic question. The arithmetic argument supplied
a bound uniform in $t$ at a common sequence of lengths. For a function
with continuation and reflection it suffices to control the positive
part in mean square, with a separate sequence for each bounded
interval. We give the result for the unsmoothed triangular weight
first, since it leads to the point counts in \eqref{in:count}.

\subsection{The local criterion}

Put $z=s-1/2$. Let $Q$ be a nonzero meromorphic function on $\C$,
holomorphic and nonvanishing in $\Re z>1/2$. Let $U$ be holomorphic
and nowhere zero on a neighborhood of $\Re z\ge0$, and suppose
\begin{equation}\label{wi:series}
 D(z)=\frac{U'}U(z)-\frac{Q'}Q(z)
      =\sum_{u>0} c_u e^{-uz}\qquad(\Re z>1/2)
\end{equation}
with absolute convergence for every $\Re z>1/2$ and only
finitely many frequencies in each $(0,Y]$. In the application $Q(z)$ is the completed
quotient at $s=1/2+z$, and $c_u=b_u e^{-u/2}$.
At a zero or pole $\rho$ in the closed right half-plane the residue
of $D$ is $-\ord_\rho Q$. Assume that reflection in the imaginary
axis preserves the orders, possibly after complex conjugation.
When reflection exchanges two functions, use the hypotheses and
the tests for both functions.

Write
\begin{align*}
 D_X(z)&=\sum_{0<u<X}(1-u/X)c_u e^{-uz},&
 T_X^0(t)&=\Re D_X(it),\\
 E_X^0(I)&=\frac1X\int_I (T_X^0(t)_+)^2\,dt,&
 I_m^0&=[m-2,m+2]\quad(m\in\Z).
\end{align*}
We use $y_\pm=\max\{\pm y,0\}$.

\begin{theorem}\label{wi:test}
If $\liminf_{X\to\infty}E_X^0(I_m^0)=0$ for each $m\in\Z$,
then $Q$ is entire and all its zeros lie on the imaginary axis.
More precisely, let $m$ be a nearest integer to $\gamma$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $x_0+i\gamma$ is a zero or pole and $x_0>0$, then
\begin{equation}\label{wi:off}
 \liminf_{X\to\infty}X^{-1}\log(1+E_X^0(I_m^0))\ge 3x_0^2/4.
\end{equation}
\item If $i\gamma$ is a pole of order $h$, then
$\liminf_{X\to\infty}E_X^0(I_m^0)\ge c_* h^2$
for an absolute $c_*>0$.
\end{enumerate}
Neither lower bound requires a growth condition on $Q$.
Conversely, if $Q$ is entire of order at most one, all its zeros
are on the imaginary axis and
\begin{equation}\label{wi:growth}
 (U'/U)(x+it)\ll \log(2+|t|)\qquad(0\le x\le1),
\end{equation}
then $E_X^0(I)=O_I(1/X)$ on each bounded interval.
\end{theorem}

\begin{proof}[Proof of the lower bounds]
We use a rectangle with one side on the imaginary axis. Choose
$4/3<H<3/2$ with no poles of $D$ on the two horizontal edges of
\[
 \mathcal R=\{z=x+iy:0\le x\le1,\ |y-\gamma|\le H\}.
\]
Its left edge projects into $I_m^0$. Exclude the chosen point $z_0$
and form the finite product over the remaining poles of $D$ in the
closed rectangle,
\[
 P(z)=\prod_{\rho\ne z_0}\big((z-\rho)(z+\bar\rho)\big)^2 .
\]
Thus $P(iy)\ge0$, $P(z_0)\ne0$, and the unwanted poles of both
$D$ and $D'$ are removed, including those on the left edge. Put
$w=z-i\gamma$, $a=3/8$, $b=9/16$, and
\[
 R_X(z)=D_X(z)-D(z)-D'(z)/X.
\]
On the other three edges
\begin{equation}\label{wi:remainder}
 |R_X(z)|\ll \exp((b-x)X)\qquad (X\ge1).
\end{equation}
For $x\le b$ this follows from the bound for the finite sum using
$\sum |c_u|e^{-bu}$ and boundedness of $D,D'$ on these edges.
For $x\ge b$ the exact remainder is
$\sum_{u\ge X}(u/X-1)c_u e^{-uz}$, bounded as claimed since
$\sum(1+u)|c_u|e^{-bu}<\infty$.

For \textup{(i)} let $z_0=x_0+i\gamma$ and let $r\ne0$ be the
residue of $D$ there. Put $W_X(z)=P(z)\exp(aXw^2+iB w)$ with
$B$ a real constant. On the right edge the exponent in the bound
for $W_XR_X$, divided by $X$ up to $O(1/X)$, is at most
$b-1+a=-1/16$. On the horizontal edges it is at most
$b-x+ax^2-aH^2\le b-aH^2<0$. At $z_0$ the principal part of
$R_X$ is
\[
       \frac{r}{X(z-z_0)^2}-\frac{r}{z-z_0}.
\]
Traverse the rectangle clockwise, starting up the left side.
The residue theorem gives, for some $\eta>0$,
\begin{align*}
 &\int_{\gamma-H}^{\gamma+H}W_X(iy)R_X(iy)\,dy\\
 &\qquad=2\pi rP(z_0)e^{aXx_0^2+iBx_0}
              \bigl(1-2ax_0+O(X^{-1})\bigr)+O(e^{-\eta X}).
\end{align*}
Choose $B$ so that $rP(z_0)e^{iBx_0}>0$. This works for either
sign of $r$, since $x_0>0$. Also $1-2ax_0\ge5/8$.
On the left side $W_X(iy)$ is real and nonnegative and
$P(D+D'/X)$ is uniformly bounded, with removable values understood.
Take real parts and apply Cauchy--Schwarz. Since the Gaussian there
has $L^2$ norm $O(X^{-1/4})$, we find
\[
 e^{aXx_0^2}\ll 1+X^{1/4}\sqrt{E_X^0(I_m^0)} .
\]
This proves \eqref{wi:off}.

For \textup{(ii)} take $z_0=i\gamma$ and write $D(z)=h/w+g(z)$.
Here $g$ is regular at $z_0$ and $P(i\gamma)>0$. Introduce the
entire function
\[
 L_X(w)=h\int_0^X(1-u/X)e^{-uw}\,du
       =h\left(\frac1w-\frac{1-e^{-Xw}}{Xw^2}\right).
\]
For $\delta>0$ use the kernel
\begin{equation}\label{wi:kernel}
 K_\delta(v)=\frac{1-\cos(\delta v)}{\pi\delta v^2},
 \quad K_\delta(0)=\frac{\delta}{2\pi},\qquad
 \widehat K_\delta(q)=(1-|q|/\delta)_+ ,
\end{equation}
with $\widehat f(q)=\int_\R f(v)e^{-iqv}\,dv$. Fourier inversion
gives $|K_\delta(v)|\le C_\delta e^{\delta|\Im v|}$ for complex $v$.
Take $\delta=1/32$ and integrate
\[
 P(z)e^{aXw^2}K_\delta(-iXw)
        \bigl(D_X(z)-L_X(w)-g(z)-g'(z)/X\bigr).
\]
This function is holomorphic on a neighborhood of $\mathcal R$.
On the three outer edges the bracket equals
$R_X(z)-he^{-Xw}/(Xw^2)$ and satisfies \eqref{wi:remainder}.
The extra exponent $\delta xX$ leaves the three bounds exponentially
small. Thus the integral up the left edge is exponentially small
as well.

Put $V_X(y)=P(iy)e^{-aX(y-\gamma)^2} K_\delta(X(y-\gamma))$.
The contribution of $g+g'/X$ on this edge is $O(1/X)$ because
$P(g+g'/X)$ is bounded. Taking real parts and substituting
$v=X(y-\gamma)$ gives the limits, with integrals over
$[\gamma-H,\gamma+H]$,
\begin{align*}
 \int V_X(y)T_X^0(y)\,dy
  &\longrightarrow hP(i\gamma)\int_0^1(1-q)\widehat K_\delta(q)\,dq
       =hP(i\gamma)(\delta/2-\delta^2/6),\\
 X\int V_X(y)^2\,dy
  &\longrightarrow P(i\gamma)^2\frac{\delta}{3\pi}.
\end{align*}
Dominated convergence in the first limit uses
$|L_X(iv/X)|/X\le h/2$. The second uses Plancherel. Since
$V_X\ge0$, Cauchy--Schwarz with the positive part of $T_X^0$
proves \textup{(ii)} with
$c_*=3\pi\delta(1/2-\delta/6)^2$. Reflection now gives the
sufficiency assertion.
\end{proof}

\subsection{The converse and the two signs}

\begin{proposition}\label{wi:mass}
Assume \eqref{wi:growth} and suppose that $Q$ is the quotient of
two entire functions of order at most one, with all its zeros and
poles on the imaginary axis. Set $n_\gamma=\ord_{i\gamma}Q$.
Then, against continuous functions of compact support,
\begin{equation}\label{wi:measure}
 \frac{(T_X^0(t)_\pm)^2}{X}\,dt
  \ \longrightarrow\ \frac{\pi}{3}
              \sum_\gamma ((-n_\gamma)_\pm)^2\delta_\gamma .
\end{equation}
If $Q$ is entire, $T_X^0(t)_+\ll\log(2+|t|)$ for $X\ge1$.
In particular this proves the converse in Theorem~\ref{wi:test}.
\end{proposition}

\begin{proof}
Use the Hadamard factorizations of the numerator and denominator
with the same genus one factors $(1-z/\rho)\exp(z/\rho)$.
Normal convergence permits cancellation of common zeros. We have
$\sum_\gamma |n_\gamma|/(1+\gamma^2)<\infty$. On taking logarithmic
derivatives, the terms $1/(i\gamma)$ have real part zero. The
factor at the origin is a power of $z$. For a real constant $b_0$
and $x>0$ we have
\[
 \Re D(x+it)=\Re(U'/U)(x+it)-b_0
            -\sum_\gamma n_\gamma\frac{x}{x^2+(t-\gamma)^2}.
\]
For $1/2<x<1$ convolve in $t$ with $K_X$ of \eqref{wi:kernel}.
By absolute convergence the result on the left is
$\Re D_X(x+it)$. The right side continues real analytically in
$x$ through $0<x<1$. Indeed one can complexify $x$ locally,
writing the real part of $U'/U$ as the half sum of the function
and its reflected conjugate. The bound \eqref{wi:growth} provides
an integrable majorant after multiplication by $K_X(t-v)$. On a
complex neighborhood of each compact subinterval of $(0,1)$,
the rational kernels in the sum are bounded by constant multiples
of $(1+(v-\gamma)^2)^{-1}$. After convolution these bounds are
$O_X((1+(t-\gamma)^2)^{-1})$. For passage to $x=0$ through the
positive reals the same domination follows from
$K_X\ll_X P_1$ and $P_x*P_1=P_{x+1}$. Here $P_x$ is the Poisson
kernel in Lemma~\ref{an:boundary}. We obtain
\begin{equation}\label{wi:identity}
 \begin{aligned}
 T_X^0(t)&=J_X(t)-\pi\sum_\gamma n_\gamma K_X(t-\gamma),\\
 J_X(t)&=\int_\R K_X(t-v)\Re(U'/U)(iv)\,dv-b_0 .
 \end{aligned}
\end{equation}
Since $K_X(y)=XK_1(Xy)$, we have $J_X(t)\ll\log(2+|t|)$ for
$X\ge1$. When every $n_\gamma$ is nonnegative this bounds the
positive part as claimed.

On a fixed compact interval we can discard all ordinates outside
a slightly larger interval at total cost $O(1/X)$, since
$K_X(y)\le2/(\pi X y^2)$ for $y\ne0$. Isolate the remaining
finitely many ordinates in pairwise disjoint small neighborhoods.
In each neighborhood the other kernels contribute $O(1/X)$ and
the background contributes $O(1)$. Taking a positive or negative
part is $1$-Lipschitz. Each retained kernel has mass one, so the
integral error from these bounded terms after squaring and dividing
by $X$ tends to zero. Away from the neighborhoods the contribution
also tends to zero. Finally,
\[
 \frac{\pi^2}{X}K_X(t-\gamma)^2\,dt
       \longrightarrow \pi^2\|K_1\|_2^2\delta_\gamma
       =\frac{\pi}{3}\delta_\gamma ,
\]
by scaling and Plancherel. This proves \eqref{wi:measure}.
\end{proof}

For example, $Q(z)=(1-e^{-z})^{-1}$, $U=1$ satisfies the
hypotheses of Proposition~\ref{wi:mass}. There is a simple pole
at the origin and no other pole with ordinate in $[-2,2]$.
Thus $E_X^0([-2,2])\to\pi/3$. Requiring bounded positive mass
on each interval would allow this pole.

A useful stability estimate follows directly from the triangle
inequality in $L^2$. If the sum is changed by $R_X(t)$, and the new
energy is denoted by $\widetilde E_X^0$, then
\begin{equation}\label{wi:robust}
 \left|\sqrt{\widetilde E_X^0(I)}-\sqrt{E_X^0(I)}\right|
            \le X^{-1/2}\|R_X\|_{L^2(I)} .
\end{equation}
In particular the zero test is unchanged by an error bounded
uniformly on each fixed interval.
\space
\section{Sampling a smoothed prime sum}\label{gd:section}

We give a test for entireness and the location of zeros that uses
one real number at each positive integer scale. The test assumes
meromorphic continuation and a reflection law. It requires no
growth estimate in the critical strip. We first allow a grid of
frequencies in a fixed interval. The growth rate on this grid
records zeros and poles to the right of the critical line. When
there are none, the positive and negative parts give separate
measures for the poles and zeros on the line.

\subsection{A local formula}

Write \(z=s-1/2\) in the unitary normalization. Let \(Q\) be
meromorphic in a neighborhood of the closed right half-plane,
holomorphic and nonvanishing for \(\Re z>1/2\). Let \(U\) be a
holomorphic unit in that neighborhood. Suppose that
\begin{equation}\label{gd:series}
 D(z)=\frac{U'}{U}(z)-\frac{Q'}{Q}(z)
      =\sum_{u>0}c_u e^{-uz}\qquad (\Re z>1/2),
\end{equation}
with absolute convergence there and only finitely many frequencies
in each \((0,Y]\). For example, \(U\) can contain the factors at
the omitted places. We use actual orders, after cancellation, and put
\[
 r_\rho=\operatorname{res}_{z=\rho}D(z)=-\ord_\rho Q.
\]
Thus \(r_\rho>0\) at a pole of \(Q\), and \(r_\rho=0\) at an
ordinary nonzero value.

For \(X\ge1\) smooth the triangular weight by a Gaussian of
variance \(2X\). The weight and its bilateral Laplace transform are
\begin{equation}\label{gd:weight}
 \begin{aligned}
 w_X(u)&=\frac{1}{\sqrt{4\pi X}}\int_{-X}^X
       (1-|v|/X)\exp\!\left(-\frac{(u-v)^2}{4X}\right)\,dv,\\
 H_X(z)&=\int_{\R} w_X(u)e^{uz}\,du
       =e^{Xz^2}\frac{2(\cosh(Xz)-1)}{Xz^2},\qquad H_X(0)=X.
 \end{aligned}
\end{equation}
We use the finite sum
\begin{equation}\label{gd:sum}
 T_X(t)=\Re\sum_{0<u<6X}c_u w_X(u)e^{-itu}.
\end{equation}
Writing \(h(v)=(1-\cos v)/v^2\), with \(h(0)=1/2\), gives
\begin{equation}\label{gd:kernel}
 H_X(iy)=2Xe^{-Xy^2}h(Xy)\ge0.
\end{equation}

\begin{lemma}\label{gd:expansion}
Fix \(I=[a,b]\), \(a<b\), and take \(a'<a-2\), \(b'>b+2\)
so that the horizontal edges of the rectangle
\([0,1]+i[a',b']\) contain no pole of \(D\). Let \(\mathcal P\)
consist of its poles in the closed rectangle, including those on
the imaginary axis. Uniformly for \(t\in I\),
\begin{equation}\label{gd:local}
 \begin{aligned}
 T_X(t)={}&
    \sum_{\substack{\rho\in\mathcal P\\\Re\rho>0}}
        r_\rho\Re H_X(\rho-it)\\
    &+\sum_{i\gamma\in\mathcal P}
        r_{i\gamma}X e^{-X(t-\gamma)^2}h\bigl(X(t-\gamma)\bigr)
      +O_I(1).
 \end{aligned}
\end{equation}
This formula also holds for any series as in \eqref{gd:series}
whose sum is meromorphic near the closed right half-plane
with only simple poles of real residue.
\end{lemma}

\begin{proof}
We have \(0\le w_X\le1\). For \(u\ge6X\),
\[
 e^u w_X(u)\ll \sqrt X\exp\!\left(u-\frac{(u-X)^2}{4X}\right)
                 \le \sqrt X e^{-X/4}.
\]
Since \(\sum |c_u|e^{-u}<\infty\), we can extend the sum to
all \(u>0\) with an exponentially small error. Fourier inversion
on \(\Re z=1\) identifies the resulting complex sum with
\begin{equation}\label{gd:inverse}
 \frac{1}{2\pi i}\int_{\Re z=1}H_X(z-it)D(z)\,dz .
\end{equation}
In fact \(H_X(1+iy)\) is integrable in \(y\), so we may invert
each term separately.

Subtract \(\sum_{\rho\in\mathcal P}r_\rho/(z-\rho)\) from \(D\).
The difference \(D_0\) is holomorphic near the rectangle and
bounded on the entire line \(\Re z=1\). By the integral for the
transform of the triangle,
\[
 |H_X(x+iy)|\le X\exp\bigl(X(x+x^2-y^2)\bigr)
                       \qquad (0\le x\le1).
\]
For \(H_X(z-it)\) we have \(|\Im z-t|\ge2\) on the horizontal
edges and on both tails of the line outside the rectangle.
The contribution of \(D_0\) on these segments and tails is
exponentially small. Move the remaining segment to the imaginary
axis. By \eqref{gd:kernel} and inversion,
\(\int_{\R}|H_X(iy)|\,dy=2\pi w_X(0)\le2\pi\), so this segment
contributes \(O_I(1)\).

For each subtracted pole insert
\((z-\rho)^{-1}=\int_0^\infty e^{-(z-\rho)u}\,du\)
on the original line. As \(\Re\rho\le1/2\), absolute convergence
and inversion give the contribution
\[
 r_\rho\int_0^\infty w_X(u)e^{(\rho-it)u}\,du .
\]
If \(x=\Re\rho>0\), extending the integral to the whole line
costs at most \(|r_\rho|/x\). For \(\rho=i\gamma\), evenness of
\(w_X\) and reality of the residue give real part
\(r_\rho H_X(i(\gamma-t))/2\). This proves \eqref{gd:local}.
\end{proof}

\subsection{The growth rate and the measure on the line}

For each \(X\) choose any \(0\le\theta_X<1\). Set
\[
 t_{j,X}=\frac{j+\theta_X}{X}\quad(j\in\Z),\qquad
 v_\pm=\max(\pm v,0),\qquad
 E_X^\pm(I)=\frac{1}{X^2}
    \sum_{t_{j,X}\in I}\bigl(T_X(t_{j,X})_\pm\bigr)^2.
\]
For an interval \(I\) as in Lemma~\ref{gd:expansion} define
\[
 M(I)=\max\Bigl(\{0\}\cup
   \{x+x^2-\operatorname{dist}(\gamma,I)^2:
             \rho=x+i\gamma,\ x>0,\ r_\rho\ne0\}\Bigr).
\]
A point contributing a positive value has \(x\le1/2\) and
\(\operatorname{dist}(\gamma,I)<1\), so only finitely many
points contribute.

\begin{theorem}\label{gd:law}
For either sign and any sequence of grid shifts,
\begin{equation}\label{gd:rate}
 \lim_{X\to\infty}\frac{1}{X}\log\bigl(1+E_X^\pm(I)\bigr)=2M(I).
\end{equation}
If \(Q\) is holomorphic and nonvanishing on \(\Re z>0\), then
\begin{equation}\label{gd:measure}
 \frac{1}{X^2}\sum_{j\in\Z}
      \bigl(T_X(t_{j,X})_\pm\bigr)^2\delta_{t_{j,X}}
 \ \longrightarrow\ \frac{\pi}{3}\sum_{\gamma}
      \bigl((r_{i\gamma})_\pm\bigr)^2\delta_\gamma
\end{equation}
against continuous compactly supported functions. The sum on
the right is over zeros and poles on the imaginary axis.
\end{theorem}

\begin{proof}
For \(\rho=x+i\gamma\), \(x>0\), put
\[
 F_\rho(t)=x+x^2-(\gamma-t)^2,\qquad
 \Phi_\rho(t)=(1+2x)(\gamma-t).
\]
Factoring \(e^{X(\rho-it)}\) out of the numerator in
\eqref{gd:weight} yields
\begin{equation}\label{gd:phase}
 H_X(\rho-it)=
 \frac{e^{XF_\rho(t)}e^{iX\Phi_\rho(t)}}{X(\rho-it)^2}
            \bigl(1+O_\rho(e^{-xX})\bigr).
\end{equation}
In \eqref{gd:local} the sum on the line is \(O_I(X)\), and
there are \(O_I(X)\) grid points. This proves the upper bound
in \eqref{gd:rate} and suffices when \(M(I)=0\).

Suppose \(0<\epsilon<M(I)\). The difference between two distinct
\(F_\rho\) is a nonzero affine function, since \(x+x^2\) is strictly
increasing for \(x>0\). Thus some interior point \(t_0\) admits a
unique maximizing \(\rho_0=x_0+i\gamma_0\) among the poles in
\(\mathcal P\) with positive real part, with
\(F_{\rho_0}(t_0)>M(I)-\epsilon\). On a small closed interval
about \(t_0\) this maximum is positive and the gap to any other
term is bounded below.

Take the first eight grid points to the right of \(t_0\). For
large \(X\) they lie in this interval. At all eight points
the modulus of the leading complex term is comparable to
\(e^{XF_{\rho_0}(t_0)}/X\). The argument of
\(r_{\rho_0}/(\rho_0-it)^2\) varies by \(O(1/X)\), while
\(X\Phi_{\rho_0}(t)\) decreases by \(\delta=1+2x_0\in(1,2]\)
at each step. Seven steps cover more than \(2\pi\). Consequently
the eight arguments come within \(\delta/2+O(1/X)\) modulo
\(2\pi\) of both \(0\) and \(\pi\). Each sign occurs with
magnitude at least \(\cos(1)-o(1)\) times
the modulus at the corresponding point. All other terms are
exponentially smaller in relative size. Hence
\[
 E_X^\pm(I)\gg_\epsilon X^{-4}\exp\bigl(2X(M(I)-\epsilon)\bigr).
\]
Letting \(\epsilon\) tend to zero proves \eqref{gd:rate}.

Now suppose there are no poles of \(D\) in \(\Re z>0\).
Take \(I\) with the support of a given test function in its
interior and with endpoints away from the ordinates of the poles.
In disjoint small neighborhoods of the finitely many such
ordinates in \(I\), \eqref{gd:local} gives
\begin{equation}\label{gd:profile}
 \frac{T_X(t)}{X}
  =r_{i\gamma}e^{-X(t-\gamma)^2}h\bigl(X(t-\gamma)\bigr)
      +O_I(X^{-1}).
\end{equation}
On the rest of \(I\), \(T_X(t)=O_I(1)\). The errors in
\(T_X/X\) have squared sum \(O_I(X^{-1})\) on the grid. The
main terms have bounded squared sum by the decay of \(h\).
Taking either part is \(1\)-Lipschitz, so Cauchy--Schwarz shows
that the errors contribute \(o(1)\) after squaring and summing.

With \(\widehat f(y)=\int_{\R}f(v)e^{-iyv}\,dv\) we have
\[
 \widehat h(y)=\pi(1-|y|)_+,\qquad
 \int_{\R}h(v)^2\,dv=\frac{\pi}{3},\qquad
 \operatorname{supp}\widehat{h^2}\subset[-2,2].
\]
The first identity follows by integrating the triangle, the
second by Plancherel, and the last by convolution. In particular
\begin{equation}\label{gd:period}
 \sum_{j\in\Z}h(j+\eta)^2=\frac{\pi}{3}\qquad(\eta\in\R).
\end{equation}
Indeed the left side is a continuous periodic function with
Fourier coefficients \(\widehat{h^2}(2\pi l)\), \(l\in\Z\).
Only its constant term survives.

At a grid point put \(v=X(t_{j,X}-\gamma)=j+\theta_X-X\gamma\).
For bounded \(v\) the Gaussian in \eqref{gd:profile} is
\(e^{-v^2/X}\to1\) uniformly, and the test function approaches
its value at \(\gamma\). The contribution from \(|v|>R\) is
uniformly small as \(R\to\infty\), since
\(h(v)^2\ll(1+|v|)^{-4}\). Applying \eqref{gd:period} with
\(\eta=\theta_X-X\gamma\) proves \eqref{gd:measure}.
\end{proof}

\begin{remark}
The endpoints of an interval matter in \eqref{gd:measure}. Suppose
the shifts vanish, there is a simple pole of \(Q\) at \(0\), and
there is no other singularity or zero nearby. Under the hypothesis
of \eqref{gd:measure}, the limiting positive mass on \([0,b]\)
for small \(b>0\) is \(\pi/6+1/8\). On \((0,b]\) it is
\(\pi/6-1/8\). The difference is \(h(0)^2=1/4\).
\end{remark}

\subsection{Two tests under reflection}

For the tests assume in addition that \(Q\) is meromorphic on
\(\C\) and that its orders are invariant under
\(\rho\mapsto-\overline\rho\) or \(\rho\mapsto-\rho\). Such
symmetries follow from the corresponding functional equation up to
a holomorphic unit. If reflection exchanges two functions \(Q\)
and \(Q^\vee\), impose \eqref{gd:series} and the stated tests
on each, with the conclusion for both.

\begin{corollary}\label{gd:gridtest}
For \(m\in\Z\) put \(I_m=[m-1,m+1]\). The function \(Q\) is
entire with all zeros on the imaginary axis if and only if
\begin{equation}\label{gd:windows}
 \liminf_{\substack{X\to\infty\\ X\in\Z}}E_X^+(I_m)=0
                          \qquad\text{for every }m\in\Z.
\end{equation}
The same equivalence holds with
\(X^{-1}\max_{t_{j,X}\in I_m} T_X(t_{j,X})_+\)
in place of \(E_X^+(I_m)\). Each interval may use its own
subsequence of scales.
\end{corollary}

\begin{proof}
If there is a zero or a pole in \(\Re z>0\), choose \(I_m\)
containing its ordinate. Then \(M(I_m)>0\). Theorem~\ref{gd:law}
gives exponential growth of the positive mass, hence also of
the maximum, since \(I_m\) contains \(O(X)\) grid points.
In the remaining case, a pole on the imaginary axis gives
positive limiting mass against a continuous nonnegative function
supported in the interior of a suitable \(I_m\). At the grid
point nearest its ordinate \(\gamma\) we have
\(|X(t_{j,X}-\gamma)|\le1/2\), so \eqref{gd:profile} also
bounds the normalized positive maximum away from zero.
Thus either test rules out all poles on the line and all zeros
and poles on the right. Reflection gives the same exclusion on
the left.

Conversely, if \(Q\) is entire with all zeros on the line,
every term in the second sum of \eqref{gd:local} is nonpositive
and the first sum is empty. On every fixed compact interval \(I\)
we obtain the continuous bound
\begin{equation}\label{gd:bounded}
 \sup_{t\in I} T_X(t)_+=O_I(1).
\end{equation}
Thus \(E_X^+(I)=O_I(X^{-1})\), and the maximum divided by \(X\)
also tends to zero.
\end{proof}

We next prescribe a single frequency at each integer scale,
independently of \(Q\). Enumerate pairs \((m,c)\) in successive
lists, one for each \(r=0,1,\ldots\). In list \(r\) take
\(m=-r,\ldots,r\) in order and, for each \(m\), take \(c=2,3\)
in order. Number the concatenated sequence from \(n=0\).
For \(M=2^n\) and \(M\le X<2M\), use pair \(n\) to set
\begin{equation}\label{gd:moving}
 j_X=(m+c)X-cM,\qquad t_X=\frac{j_X}{X}=m+c(1-M/X).
\end{equation}
Both choices of \(c\) sweep the interval \((m,m+1)\) in the
limit. Their different speeds prevent an oscillating main term
from escaping detection.

\begin{theorem}\label{gd:one}
Under the reflection hypothesis, \(Q\) is entire with all zeros
on the imaginary axis if and only if
\begin{equation}\label{gd:criterion}
 \lim_{\substack{X\to\infty\\ X\in\Z}}
       \frac{\min\{1,T_X(t_X)_+/X\}}{1+|t_X|}=0.
\end{equation}
This is a limit along all positive integers.
\end{theorem}

\begin{proof}
Necessity follows from \eqref{gd:bounded} on \([-R,R]\) and the
upper bound \(1/(1+R)\) elsewhere, on letting \(R\to\infty\).

Suppose there is a zero or pole in \(\Re z>0\). As in the proof of
\eqref{gd:rate}, there is a nondegenerate compact interval
\(J\subset(m,m+1)\) for some integer \(m\) on which a single
\(\rho=x+i\gamma\) dominates, with both its exponent
\(F_\rho\) and the gap to the other exponents bounded below by
positive constants. For either choice \(c=2,3\), every sufficiently
large block assigned to \((m,c)\) contains sixteen consecutive
values of \(X\) with \(t_X\in J\). Indeed the starting value
is \(m\), the last tends to \(m+c/2\), and consecutive values
of \(t_X\) differ by at most \(3/M\).

Put \(\delta=1+2x\in(1,2]\). By \eqref{gd:phase}, up to an
exponentially small error, the argument of the dominant complex
term is
\[
 \delta\bigl((\gamma-m-c)X+cM\bigr)
       +\arg\!\left(\frac{r_\rho}{(\rho-it_X)^2}\right).
\]
Over sixteen consecutive values the second term varies by
\(O_J(1/M)\). The two possible increments of the first term
differ by \(\delta\), and
\(\operatorname{dist}(\delta,\pi\Z)\ge1\).
Thus for at least one choice of \(c\) the increment has distance
at least \(1/2\) from \(\pi\Z\). Modulo \(2\pi\) and up to sign
it belongs to \([1/2,\pi-1/2]\). Fifteen steps cover more than
one turn, so one of the sixteen arguments is within
\((\pi-1/2)/2+O_J(1/M)\) of \(0\) modulo \(2\pi\).
The real part at that sample is positive and exponentially large.
There are infinitely many such blocks. Since \(J\) is bounded,
this contradicts \eqref{gd:criterion}.

Finally suppose there is no zero or pole on the right but \(Q\)
has a pole at \(i\gamma\). Write \(\gamma=m+d\), \(m\in\Z\),
\(0\le d<1\). For each sufficiently large block assigned to
\((m,2)\), take \(X\) nearest to \(2M/(2-d)\). This lies in
the block and satisfies \(|X\gamma-j_X|\le1\).
By \eqref{gd:profile}, \(T_X(t_X)/X\) is bounded below by a
positive constant along these samples, since \(h\) is strictly
positive on \([-1,1]\). This again contradicts
\eqref{gd:criterion}. Reflection completes the proof.
\end{proof}

\subsection{Recovering orders}

The same sums record orders on \(\Re z=1/2\), that is, on
\(\Re s=1\) in the unitary normalization.
The next formulas only use \eqref{gd:series} and the local hypotheses
preceding it.

\begin{corollary}\label{gd:orders}
For each \(t_0\in\R\),
\begin{equation}\label{gd:edge}
   \lim_{X\to\infty}\frac X4 e^{-3X/4}T_X(t_0)
             =-\ord_{1/2+it_0}Q.
\end{equation}
If \(Q\) is holomorphic and nonvanishing on \(\Re z>0\), then
\begin{equation}\label{gd:axis}
   -\frac{2}{X}T_X(t_0)=\ord_{it_0}Q+O_{t_0}(X^{-1}).
\end{equation}
\end{corollary}

\begin{proof}
In \eqref{gd:local} only \(\rho=1/2+it_0\) can have
\(F_\rho(t_0)=3/4\). The other finitely many exponents are
strictly smaller, and
\(H_X(1/2)=4e^{3X/4}(1-e^{-X/2})^2/X\).
This gives \eqref{gd:edge}. For \eqref{gd:axis} evaluate
\eqref{gd:local} at \(t_0\), using \(h(0)=1/2\).
\end{proof}

If \(Q\) has a pole of order \(e\) at \(1/2\), its term in
\eqref{gd:local} can be removed by replacing \(T_X(t)\) with
\[
 T_X(t)-e\Re H_X(1/2-it).
\]
Under reflection the tests then allow the prescribed two endpoint
poles. To test entireness after division by a completed zeta
function to the power \(e\), apply \eqref{gd:series} to the
quotient itself. This also compares the orders at the interior
zeros of the zeta function.

\begin{proposition}\label{gd:recover}
Fix a bounded open interval \(J\). The signed samples \(T_X(t_{j,X})\)
with \(t_{j,X}\in J\), along any sequence \(X\to\infty\) with known
grid shifts, determine all orders of \(Q\) in
\(\Re z\ge0\), \(\Im z\in J\).
\end{proposition}

\begin{proof}
Use \eqref{gd:rate} on closed subintervals with rational endpoints
and shrink them to each \(t\in J\). This determines
\[
 m(t)=\max\bigl(\{0\}\cup
         \{F_\rho(t):\Re\rho>0,\ r_\rho\ne0\}\bigr).
\]
Only finitely many parabolas can be positive anywhere on \(J\).
If \(m\) is positive somewhere, on a smaller open interval a
unique term attains it. There
\[
 m(t)+t^2=2\gamma t+x+x^2-\gamma^2 .
\]
The slope and intercept give \(\gamma\) and the unique \(x>0\).
For an interior point of this interval take the first eight grid
points to its right and select one maximizing
\(|\Re H_X(\rho-it_{j,X})|\). By the phase argument for
\eqref{gd:rate}, division of the sample there by
\(\Re H_X(\rho-it_{j,X})\) gives \(r_\rho\) in the limit.
Subtract \(r_\rho\Re H_X(\rho-it)\) on the whole grid in \(J\).
Formula \eqref{gd:local} still holds with that term deleted.
Iterate until the maximum vanishes everywhere on \(J\).
This takes finitely many steps and can also remove terms with
ordinates outside \(J\). All terms with \(x>0\) and
\(\gamma\in J\) have then been found, since \(F_\rho(\gamma)>0\).
The remaining terms with \(x>0\) contribute \(O_J(X^{-1})\)
by \eqref{gd:phase}. The proof of \eqref{gd:measure} now recovers
the orders on the imaginary axis in \(J\) from the two signs.
The reconstruction uses exact limits and gives no uniform
threshold for rounding at a finite scale.
\end{proof}

\begin{example}\label{gd:sharp}
The Gaussian in \eqref{gd:weight} matters when no growth
condition is imposed. For sufficiently large integers \(n\) set
\(\eta_n=e^{-\sqrt n}\) and \(m_n=\lceil n^{3/4}\rceil\). Consider
\[
 D(z)=\sum_n e^{n/4}e^{-(n-\eta_n/2)z}
                    (1-e^{-\eta_n z})^{m_n}.
\]
On expanding each block, its frequencies lie in
\([n-\eta_n/2,n+(m_n-1/2)\eta_n]\), and the series converges
absolutely for \(\Re z>1/2\) by summability of
\(e^{-n/4}2^{m_n}\). The unexpanded blocks converge locally
normally on \(\C\), since on \(|z|\le R\) the last factor
is at most \((C_R\eta_n)^{m_n}\) in modulus. Take \(U=1\)
and \(Q(z)=\exp(-\int_0^z D(v)\,dv)\). This entire unit satisfies
the reflection condition on orders, and \eqref{gd:local} gives
\(T_X(t)=O_I(1)\).

Now use \((1-u/X)_+\) in place of \(w_X(u)\) at
\(X=n\). The earlier blocks contribute \(O_I(1)\), by local
normal convergence of the blocks and their derivatives applied
to the partial sum of \(D+D'/n\) at \(it\). Only the first
frequency of block \(n\) enters. Its contribution is
\[
 \frac{e^{n/4-\sqrt n}}{2n}\cos\bigl((n-\eta_n/2)t\bigr).
\]
On any nondegenerate compact interval the cosine exceeds \(1/2\) on
a set of measure bounded below for large \(n\). Hence the integral
of the square of the positive part of the resulting sum, divided by
\(n\), tends to infinity. Also take \(n=2^r\) at the start of
a block assigned to \((m,c)=(0,2)\) in \eqref{gd:moving}.
Then \(t_n=0\), and the positive part of the unsmoothed sum divided
by \(n\) grows exponentially along these blocks. Thus the single
sample in \eqref{gd:criterion} also needs the smoothing for this
class of Dirichlet series.
\end{example}
\section{Point counts for curves of genus two}\label{pc:section}

The results of this section are equivalences. Their proofs use
continuation theorems and the analysis of the last two sections.
In particular one can check the reductions without using the
Frobenius estimate in Proposition~\ref{ar:frame}.

Let $C/F$ be as in the introduction, $A=\operatorname{Jac}(C)$,
and retain the finite places outside a fixed finite set $S$ containing
the archimedean places and all bad places.
Set $Q(z)=\Lambda_F(H^1(C),1/2+z)$ in unitary notation, so its
arithmetic argument is $1+z$. By Proposition~\ref{ct:single} and
the map $u$ in the proof of Theorem~\ref{in:curve}, $Q$ has a
meromorphic continuation and reflection. By Lemma~\ref{ct:units}
the omitted factors define a unit $U(z)$ on $\Re z>-1/2$.
The trace formula gives
\begin{equation}\label{pc:coeff}
 D(z)=\frac{U'}U-\frac{Q'}Q
   =\sum_v\sum_{j\ge1}\frac{(\log q_v)a_{v,j}}{q_v^j}
                        e^{-zj\log q_v}\qquad(\Re z>1/2).
\end{equation}
Indeed the geometric Frobenius trace on $H^1$ at the $j$th power
is $a_{v,j}$. The factor $j$ from differentiation cancels the
denominator $j$ in the Euler logarithm. Since
$|a_{v,j}|\le4 q_v^{j/2}$, the contribution of $j\ge3$ to any
sum with weights bounded by one on the imaginary axis has modulus
at most
\begin{equation}\label{pc:tail}
 4\sum_v\frac{(\log q_v)q_v^{-3/2}}{1-q_v^{-1/2}}<\infty .
\end{equation}

\subsection{Two point counts at each place}

\begin{proof}[Proof of Theorem~\ref{in:counts} for the triangular weight]
Equations \eqref{pc:coeff} and \eqref{pc:tail} identify
$S_X(t)$ in \eqref{in:count} with $T_X^0(t)+O(1)$ uniformly in
$X,t$. By \eqref{wi:robust}, the limit condition is the one in
Theorem~\ref{wi:test}, with $X$ restricted to the positive integers.
The lower bounds there hold for all sufficiently large scales in
the sense of the stated lower limits. Thus \eqref{in:test} implies
entireness and the zero assertion.

For necessity we give the growth argument explicitly. The logarithmic
derivative of $U$ satisfies \eqref{wi:growth} by Stirling's formula
and the finite local calculation in Lemma~\ref{ct:units}.
We use the finite meromorphic order in \cite[Theorem~C]{GoelAS}
for one surface over $F$, with trivial twist. Under the assumption
of entireness, $Q$ therefore has finite entire order. For example,
the Poisson bound for $\log^+|Q|$ on a circle of twice the radius
bounds its maximum on the inner circle by a constant times the
outer mean.

In $\Re z\ge1$ the Euler product and Stirling's formula give
$\log^+|Q(z)|\ll(1+|z|)\log(2+|z|)$, and $Q$ is bounded on
$\Re z=1$. Reflection gives the corresponding bounds on the left.
Fix $0<\alpha<\pi/2$. In the strip $|\Re z|\le1$ apply the maximum
principle on expanding rectangles to
$Q(z)\exp(-\epsilon\cos(\alpha z))$. On the horizontal edges
$\Re\cos(\alpha z)\ge\cos(\alpha)\cosh(\alpha\Im z)$, so the damping
dominates finite order growth. On the vertical edges the damping
factor has modulus at most one. Letting $\epsilon\downarrow0$
gives boundedness in the strip. Thus the order is at most one,
and Proposition~\ref{wi:mass} proves necessity.
\end{proof}

For the next equivalence let $w_X$ be the Gaussian smoothing in
\eqref{gd:weight} and let $t_X$ be given by \eqref{gd:moving}.
Define a real number for each positive integer $X$ by
\begin{equation}\label{pc:smoothed}
 B_X=\sum_{\substack{v,\ j=1,2\\ j\log q_v<6X}}
 w_X(j\log q_v)\frac{(\log q_v)a_{v,j}}{q_v^j}
                                    \cos(jt_X\log q_v).
\end{equation}

\begin{theorem}\label{pc:moving}
The assertion of Theorem~\ref{in:curve} for $C$ is equivalent to
\begin{equation}\label{pc:one}
 \lim_{\substack{X\to\infty\\ X\in\Z}}
     \frac{\min\{1,(B_X)_+/X\}}{1+|t_X|}=0 .
\end{equation}
The equivalence uses the continuation and reflection over $F$
of \cite{BCGP}, with no finite order assumption.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{gd:one} to \eqref{pc:coeff}. The omitted tail
\eqref{pc:tail} changes the tested quantity by $O(1/X)$, since
$v\mapsto\min(1,v_+)$ is $1$-Lipschitz. This completes the
proof of Theorem~\ref{in:counts} as well.
\end{proof}

A finite computation of any number of the $B_X$ leaves the limit in
\eqref{pc:one} to be proved. The point of the schedule
\eqref{gd:moving} is that it is the same for every curve.

\subsection{The second power correction}

We next remove the point counts over the quadratic extensions of
the residue fields. In this subsection we use the analytic assertions
on $\Re s=1$ of \cite[Theorem~C]{GoelAS} for $A$ and $A^2$,
without assuming a zero statement in the open strip. Put
\begin{equation}\label{pc:constant}
 d_A=\dim_\Q\End_F^0(A),\qquad
 \rho_A=\rank_\Z\NS(A_{\bar F})^{\Gamma_F},\qquad
 c_A=d_A-2\rho_A .
\end{equation}

\begin{proposition}\label{pc:correction}
In \eqref{in:test} one may replace $S_X(t)$ by
\begin{equation}\label{pc:first}
 \sum_v(1-\log q_v/X)_+
      \frac{(\log q_v)a_{v,1}}{q_v}\cos(t\log q_v)
                       +\frac{\pi c_A}{2}K_X(t).
\end{equation}
In \eqref{pc:one} one may replace $B_X$ by
\begin{equation}\label{pc:firstsmooth}
 \sum_{\log q_v<6X} w_X(\log q_v)
     \frac{(\log q_v)a_{v,1}}{q_v}\cos(t_X\log q_v)
                       +\frac{c_A}{4}H_X(it_X).
\end{equation}
Here $K_X$ and $H_X$ are given by
\eqref{wi:kernel} and \eqref{gd:weight}. Thus both tests can use
only $\#C(\F_{q_v})$ once $c_A$ is known.
\end{proposition}

\begin{proof}
Consider the partial product
\[
 G_2(s)=\frac{L^S(H^2(A^2),s+1)}{L^S(H^2(A),s+1)^4}.
\]
The decomposition of $H^2(A^2)$ and the multiplicity calculation
in Proposition~\ref{fa:pair} give $-\ord_{s=1}G_2=c_A$ by the
endpoint formula just cited. There are no other zeros or poles on
$\Re s=1$. Restoring or omitting the finitely many local factors does
not change these assertions, by Lemma~\ref{ct:units}.

For the normalized Frobenius $T_v$ on $V_A$ we have
\[
 (\Tr T_v)^2-2\Tr(\textstyle\bigwedge^2 T_v)
       =\Tr(T_v^2)=a_{v,2}/q_v .
\]
Thus the terms of the first power in $-G_2'/G_2(1+z)$ are
$(\log q_v)a_{v,2}q_v^{-2-z}$. The higher powers converge absolutely
in $\Re z>-1/2$. The signed measure
\[
 \nu=\sum_v\frac{(\log q_v)a_{v,2}}{q_v^2}\delta_{\log q_v}
          -c_A\mathbf1_{(0,\infty)}(u)\,du
\]
has a Laplace transform extending holomorphically across each point
of the imaginary axis. Its total variation in every unit interval is
bounded by the same constant. Indeed $|a_{v,2}|\le4q_v$ and
$\sum_{q_v\le y}\log q_v\ll_F y$ by the rational Chebyshev bound.

We give a common estimate for the two weights. Fix a compact
interval $I$ and choose a Schwartz function $\phi$ such that
$\widehat\phi$ is smooth, compactly supported and identically one
on $2I$. The Fourier transform of $\nu$ as a tempered distribution
is smooth on every compact interval: it is the distributional
limit of the transforms of $e^{-\sigma u}\nu$ as
$\sigma\downarrow0$, and the holomorphic extension gives a smooth
local limit. Hence $\phi*\nu$ is a Schwartz function.

Take either $g_X(u)=(1-2|u|/X)_+$ or $g_X(u)=w_X(2u)$.
Both have supremum at most one and $\|g_X'\|_1\le2$, since
convolution with a probability density does not increase variation.
For $t\in I$ it follows that
\begin{equation}\label{pc:bound}
 \int_\R g_X(u)e^{-2itu}\,d\nu(u)
 =\int_\R g_X(u)e^{-2itu}(\phi*\nu)(u)\,du+O_I(1)=O_I(1).
\end{equation}
Indeed insert $\widehat\phi(2t)=1$ on the left. The error is
bounded by
\[
 \int_\R|\phi(y)|\int_\R |g_X(u+y)-g_X(u)|\,d|\nu|(u)\,dy .
\]
Integrate $|g_X'|$ between $u$ and $u+y$ and reverse the order.
The inner integral is at most $C(1+|y|)\|g_X'\|_1$, as asserted.
For the Gaussian weight the omitted range $2u\ge6X$ contributes
an exponentially small error by the tail bound in the proof of
Lemma~\ref{gd:expansion}.

Taking real parts, the two corrections are
\[
 c_A\int_0^{X/2}(1-2u/X)\cos(2tu)\,du
        =\frac{\pi c_A}{2}K_X(t),\qquad
 c_A\int_0^\infty w_X(2u)\cos(2tu)\,du
        =\frac{c_A}{4}H_X(it).
\]
For \eqref{pc:first} use \eqref{wi:robust}. For
\eqref{pc:firstsmooth} the error in the quantity being tested
is $O_I(1/X)$ when $t_X\in I$. Outside $I=[-R,R]$ both quantities
are at most $1/(1+R)$. Let $R$ tend to infinity.
\end{proof}

\begin{corollary}\label{pc:slope}
Suppose \eqref{in:test} holds and let $r_{\rm an}=\ord_{z=0}Q(z)$.
Then
\begin{equation}\label{pc:central}
 \sum_{q_v<e^X}(1-\log q_v/X)
          \frac{(\log q_v)a_{v,1}}{q_v}
      =-\left(\frac{r_{\rm an}}{2}+\frac{c_A}{4}\right)X+O_{C,F,S}(1).
\end{equation}
\end{corollary}
\begin{proof}
In \eqref{wi:identity} at $t=0$, the term from the origin is
$-r_{\rm an}X/2$. The other zero ordinates have positive distance
from zero and $\sum_{\gamma\ne0}|n_\gamma|/\gamma^2<\infty$,
so their total contribution is $O(1/X)$. Use \eqref{pc:tail}
and subtract the correction $\pi c_AK_X(0)/2=c_AX/4$.
\end{proof}

For $\End_{\bar F}(A)=\Z$ one has $c_A=-1$. Even in this case
discarding the second power without its correction changes the
central slope. The order in \eqref{pc:central} is an analytic
order of vanishing.

\subsection{The largest distance from the line}

An easier question about $Q$ can be answered with even fewer local
data. In this subsection set
\[
 \beta=\sup\bigl(\{0\}\cup
  \{\Re\rho:\Re\rho>0,\ \ord_\rho Q\ne0\}\bigr).
\]
Reflection makes this the supremal horizontal distance of a zero
or pole from the imaginary axis. This number alone cannot detect
poles on the axis.

For $0<a\le1$ replace the Gaussian of variance $2X$ in
\eqref{gd:weight} by one of variance $2aX$, writing $w_{a,X}$ for
the new weight. Thus $H_{a,X}(z)=e^{aXz^2}2(\cosh(Xz)-1)/(Xz^2)$.
For $q_v=p^{f_v}$ put
\[
 B_{a,X}=\sum_{\substack{v,\ f_v=1\\\log p<6X}}
       w_{a,X}(\log p)\frac{\log p}{p}
         \bigl(p+1-\#C(\F_p)\bigr)\exp(-i\log p/\sqrt X),
\]
where the reduction at $v$ is understood separately for each $v\mid p$.

\begin{proposition}\label{pc:distance}
For fixed $a$ the following limit exists:
\[
 L(a)=\lim_{X\to\infty}\frac{\log(1+|B_{a,X}|)}{X}
   =\max\bigl(\{0\}\cup
       \{x+a(x^2-\gamma^2):\rho=x+i\gamma,\ x>0,\
                                  \ord_\rho Q\ne0\}\bigr).
\]
In particular $\lim_{n\to\infty} L(1/n)=\beta$.
\end{proposition}

\begin{proof}
Apply the proof of Lemma~\ref{gd:expansion} to the complex sum,
without taking real parts. Enlarge the distances of the horizontal
edges from a fixed neighborhood of $t=0$ to more than $2/\sqrt a$.
The exponent used on the outer edges becomes $x+a x^2-a y^2$.
The bound on the tail $u\ge6X$ persists for $0<a\le1$, with a
constant depending on $a$. Each pole on the imaginary axis contributes
at most $|r_{i\gamma}|X/2$ in modulus by the half-line integral
of $w_{a,X}$. In \eqref{pc:coeff}, terms with $jf_v\ge3$ are
absolutely summable with a bound depending on the field, since
there are at most $[F:\Q]$ places over $p$ and $f_v\le[F:\Q]$.
Terms with $jf_v=2$ contribute $O_F(X)$ by
$\sum_{p<e^{3X}}\log p/p\ll X$. We conclude that
\[
 B_{a,X}=\sum_{\substack{\rho\in\mathcal P\\\Re\rho>0}}
       r_\rho H_{a,X}(\rho-i/\sqrt X)+O_a(X)
\]
for the finite pole set in that rectangle. Its omitted points
cannot have positive exponent.

For each retained point the exponential part of the modulus is
\[
 \exp\bigl(X(x+a(x^2-\gamma^2))+2a\gamma\sqrt X-a\bigr).
\]
If the maximum of the leading coefficients is positive, among the
maximizers take the one with largest $\gamma$. It is unique because
$x+a x^2$ increases strictly on $x>0$. The gap in the exponent to
each other point grows at least as a positive multiple of $\sqrt X$.
The denominator contributes only $O_\rho(\log X)$ to the logarithm.
This single term therefore dominates in modulus. If the maximum
including zero is zero, the same calculation gives a subexponential
upper bound. Finally $L(a)\le\beta+a/4$, and for each fixed point
with $x>0$ the lower limit as $a\downarrow0$ is at least $x$.
This proves the iterated limit.
\end{proof}
\section{A genus two curve with endomorphism ring \texorpdfstring{$\Z$}{Z}}
\label{ex:section}

Consider the smooth projective model over $\Q$ of
\[
                    C:\quad y^2=x^5-x+1 .
\]
Its Jacobian $A$ gives a concrete case of Theorem~\ref{in:curve}
where the decomposition into planes used in the real multiplication
case is unavailable. We verify the endomorphism assertion using
only two reductions.

\begin{proposition}\label{ex:end}
We have $\End_{\overline{\Q}}(A)=\Z$. In particular the coefficient
$c_A$ in Proposition~\ref{pc:correction} is $-1$.
\end{proposition}

\begin{proof}
The discriminant of the polynomial on the right is $2869$.
At the good primes $3$ and $11$ the point counts, including the
one point at infinity, are as follows. Write $a_p=a_{p,1}$ and
$b_p=(a_p^2-a_{p,2})/2$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $\#C(\F_p)$ & $\#C(\F_{p^2})$ & $a_p$ & $a_{p,2}$ & $b_p$\\
\midrule
$3$  & $7$  & $15$  & $-3$ & $-5$  & $7$\\
$11$ & $19$ & $135$ & $-7$ & $-13$ & $31$\\
\bottomrule
\end{tabular}
\end{center}
For both quadratic extensions take $u^2=2$. One way to reproduce
the table is to form the multiset of $y^2$ for $y=a+bu$,
$0\le a,b<p$. For each $x$ in the same list sum the multiplicity
of $x^5-x+1$ in that multiset and add one. Setting $b=0$ in
both lists gives the first column of counts.

Let $\pi$ be a root of
$T^4-a_pT^3+b_p T^2-pa_pT+p^2$. The real trace $t=\pi+p/\pi$
satisfies $t^2-a_pt+b_p-2p=0$. Define
\[
 \Delta=a_p^2-4b_p+8p,\qquad K=\Q(t),\qquad
 N=N_{K/\Q}(t^2-4p)=(b_p+2p)^2-4pa_p^2.
\]
The pairs $(\Delta,N)$ are $(5,61)$ and $(13,653)$. In each
case $K=\Q(\sqrt\Delta)$ and $N$ is in neither $\Q^2$ nor
$\Delta\Q^2$. Thus $t^2-4p$ is not a square in $K$, and
\[
                   F_p=\Q(\pi)=K(\sqrt{t^2-4p})
\]
is a nonnormal quartic field. Indeed, normality would put the two
conjugates of $t^2-4p$ in the same square class in $K$, making $N$
a square in $K$. Its only proper nontrivial subfield is $K$, since
two different quadratic subfields would make the quartic field
biquadratic.

For every $j\ge1$ we have $\Q(\pi^j)=F_p$. Otherwise $\pi^j$
would be real, hence $\pi^{2j}=p^j$ by purity. All conjugate
roots would then have $p$-adic valuation $1/2$ with $v_p(p)=1$,
forcing $p\mid b_p$, contrary to the table. Consequently each
positive Frobenius power has four distinct eigenvalues on the
Tate module at a prime different from $p$. Its centralizer has
dimension four and contains the algebra generated by Frobenius.
These centralizers therefore coincide for all powers.

Every geometric endomorphism of the reduction is defined over a
finite field, so it commutes with some such power. By the injection
on Tate modules \cite[Theorem~12.5]{MilneAV}, the geometric rational
endomorphism algebra has dimension at most four. It contains $F_p$
via Frobenius, so it is exactly $F_p$.
The geometric rational endomorphism algebra in characteristic zero
embeds in this algebra at each good prime: extend endomorphisms
over a field of definition to the abelian scheme at a place above
$p$ and use smooth proper base change on the Tate module.
The two quartic fields have nonisomorphic quadratic subfields
$\Q(\sqrt5)$ and $\Q(\sqrt{13})$, and hence no common nontrivial
subfield up to isomorphism. The original algebra is $\Q$, and its
order containing $1$ is $\Z$. The Rosati fixed subspace now has
dimension one, giving $d_A=\rho_A=1$.
\end{proof}

For this curve the second power correction in \eqref{pc:first}
is $-X/4$ at $t=0$. Formula~\eqref{pc:central} gives a slope
$1/4$ for a nonvanishing central value and $-1/4$ for a simple
central zero. These are conditional descriptions of the two
possibilities. The two reductions above determine the correction,
without deciding the central order.
\section{A phase criterion for entire continuation}\label{ph:section}

The tests of Section~\ref{gd:section} use a meromorphic continuation
and a reflection law. Here we start with the Euler product in its
half-plane of absolute convergence. The upper bound \eqref{an:one}
leads to a measure on the critical line. To obtain a single valued
entire continuation, we must show that this measure counts zeros
with integer multiplicities. We give a criterion in terms of the
phase of a finite sum, and a second version that dispenses with
\eqref{an:one}.

\subsection{Two criteria}

Use \(z=s-1/2\) and write \(Q(z)=U(z)F_0(z)\) for \(\Re z>1/2\).
Suppose \(F_0\) is holomorphic and nowhere zero there, with
\begin{equation}\label{ph:series}
 D(z)=-\frac{F_0'}{F_0}(z)=\sum_{u>0}c_u e^{-uz}
               \qquad(\Re z>1/2).
\end{equation}
Assume absolute convergence and finitely many frequencies in each
\((0,Y]\). Suppose \(U\) is a holomorphic unit on a neighborhood of
the closed right half-plane, with
\begin{equation}\label{ph:unit}
 A(z)=\frac{U'}{U}(z)=O\bigl(\log(2+|z|)\bigr)
                      \qquad(\Re z\ge0).
\end{equation}
For \(X>0\) set
\begin{equation}\label{ph:triangle}
 \begin{aligned}
 D_X(z)&=\sum_{0<u<X}(1-u/X)c_u e^{-uz},&
 S_X(t)&=\Re D_X(it),\\
 L_X(t)&=\sum_{0<u<X}(1-u/X)\frac{c_u}{u}e^{-itu},&
 g(t)&=\Re A(it).
 \end{aligned}
\end{equation}
Define
\begin{equation}\label{ph:phase}
 \begin{aligned}
 \Theta_X(t)&=\frac{U(it)}{\overline{U(it)}}
                  \exp\!\bigl(2i\Im L_X(t)\bigr),\\
 p(t)&=\pi^{-1/2}e^{-t^2},\qquad
 C_X=\left|\int_{\R}p(t)\Theta_X(t)\,dt\right|.
 \end{aligned}
\end{equation}
In particular \(0\le C_X\le1\), and no logarithm of \(U\) need
be chosen. Write \(\mathcal H\) for the assertion that
\(Q\) extends to an entire function of order at most one, all its
zeros lie on \(i\R\), and for a constant \(|\varepsilon|=1\),
\begin{equation}\label{ph:reflection}
 Q(z)=\varepsilon\,\overline{Q(-\bar z)} .
\end{equation}

\begin{theorem}\label{ph:main}
Assume \eqref{ph:series}--\eqref{ph:unit} with the hypotheses above.
Suppose that for some \(C>0\) and \(X_n\to\infty\),
\begin{equation}\label{ph:one}
 S_{X_n}(t)\le C\log(2+|t|)
                      \qquad(n\ge1,\ t\in\R).
\end{equation}
Then \(C_X\) has a limit as \(X\to\infty\) through all real
values, and
\begin{equation}\label{ph:criterion}
 \mathcal H\qquad\Longleftrightarrow\qquad
                   \limsup_{X\to\infty} C_X=1 .
\end{equation}
One may test convergence to one along any prescribed sequence
tending to infinity. One may also replace \(C_X\) by
\begin{equation}\label{ph:sample}
 \left|\frac1N\sum_{|j|\le N^2}p(j/N)\Theta_X(j/N)\right|
\end{equation}
for any positive integers \(N=N(X)\to\infty\).
\end{theorem}

For \(F_0(z)=F(1/2+z)\) in \eqref{an:series} we have
\(c_u=b_u e^{-u/2}\), so \eqref{ph:one} is exactly \eqref{an:one}.
Lemma~\ref{an:boundary} then gives a holomorphic unit in the open
right half-plane. For a criterion starting only from
\eqref{ph:series}--\eqref{ph:unit}, define
\begin{equation}\label{ph:negative}
 N_X=\int_{\R}\frac{(S_X(t)-g(t))_+}{\pi(1+t^2)}\,dt.
\end{equation}

\newpage
\begin{theorem}\label{ph:two}
Under the hypotheses on \(F_0\) and \(U\) alone, the following
conditions are equivalent.
\begin{enumerate}[label=\textup{(\arabic*)}]
 \item \(\mathcal H\) holds.
 \item \(\displaystyle\liminf_{X\to\infty}(N_X+1-C_X)=0\).
 \item \(\displaystyle\liminf_{X\to\infty}N_X=0\) and
       \(\displaystyle\limsup_{X\to\infty} C_X=1\).
\end{enumerate}
In fact \(\liminf N_X=0\) already implies \(N_X\to0\) and the
existence of \(\lim C_X\).
\end{theorem}

For the normalized partial Euler product with local parameters
\(P_v\) and \(e\) trivial factors removed, the sum in
\eqref{ph:phase} uses
\begin{equation}\label{ph:euler}
 L_X(t)=\sum_{v\notin S}\ \sum_{\substack{j\ge1\\j\log q_v<X}}
 \left(1-\frac{j\log q_v}{X}\right)
 \frac{\Tr(P_v^j)-e}{j q_v^{j/2}}e^{-itj\log q_v}.
\end{equation}
Here \(S\) contains the omitted finite places. We include in \(U\) the
omitted local factors, the archimedean factors and the conductor
and discriminant powers, dividing by the corresponding factors of
the completed zeta function to the power \(e\). This choice puts the expected
functional equation in the form \eqref{ph:reflection} when the
dual parameters are the complex conjugates. When the local inverse roots
have absolute value at most one in the unitary normalization, the
logarithmic derivatives at the omitted places are bounded on
\(\Re z\ge0\). Stirling's formula gives \eqref{ph:unit} for the
gamma factors with nonnegative shifts in \(s\). In an application
where \eqref{ph:one} is known, the arithmetic question left by
Theorem~\ref{ph:main} is to prove the limit in \eqref{ph:criterion}.

\subsection{The measure determined by the series}

Define the signed measures and Poisson kernels
\[
 d\mu_X(t)=\frac{g(t)-S_X(t)}{\pi}\,dt,\qquad
 P_x(t)=\frac{x}{\pi(x^2+t^2)}\qquad(x>0).
\]
Since \(\frac{d}{dt}\Im L_X(t)=-S_X(t)\), logarithmic
differentiation of \eqref{ph:phase} gives
\begin{equation}\label{ph:ratio}
 \frac{\Theta_X(t)}{\Theta_X(a)}
       =\exp\!\left(2\pi i\int_a^t d\mu_X\right)
                     \qquad(a,t\in\R).
\end{equation}
The integral is oriented from \(a\) to \(t\).

We have \(P_x*g(t)=\Re A(x+it)\). Indeed the Poisson integral is
continuous up to the boundary and is \(O(\log(2+x+|t|))\), as
follows by integrating \(\log(1+|v|)/(1+v^2)\) after scaling by
\(x\). The difference vanishes on the imaginary axis. Odd
reflection extends it to a harmonic function on the plane with
logarithmic growth. Interior gradient estimates on arbitrarily
large disks make this function constant, hence zero. Applying
\(\widehat P_x(u)=e^{-x|u|}\) to the finite sum now gives
\begin{equation}\label{ph:poisson}
 \pi(P_x*\mu_X)(t)=\Re A(x+it)-\Re D_X(x+it).
\end{equation}

\begin{lemma}\label{ph:measure}
There is at most one signed Radon measure \(\mu\) on \(\R\)
satisfying
\begin{align}
 |\mu|([t-1,t+1])&\ll\log(2+|t|),\label{ph:local}\\
 \pi(P_x*\mu)(t)&=\Re\frac{Q'}{Q}(x+it)
                          \qquad(x>1/2).\label{ph:identity}
\end{align}
Under \eqref{ph:one} this measure exists and
\(d\mu^-(t)\ll\log(2+|t|)\,dt\), where \(\mu^-\) is the
negative part.
\end{lemma}

\begin{proof}
For uniqueness, the Poisson integrals of two candidates are
harmonic on \(x>0\) by \eqref{ph:local}. Their difference vanishes
on \(x>1/2\) and hence on \(x>0\). Test against a continuous
compactly supported function and let \(x\downarrow0\). Its Poisson
integrals converge locally uniformly to the function and are
\(O((1+t^2)^{-1})\) outside a fixed compact interval for
\(0<x\le1\). Thus \eqref{ph:local} permits passage to the limit,
giving equality of the measures.

For existence, \eqref{ph:one} and \eqref{ph:unit} give
\(d\mu_{X_n}^-(t)\ll\log(2+|t|)\,dt\). In \eqref{ph:poisson}
take \(x=1\). Its right side is \(O(\log(2+|t|))\) uniformly in
\(X\), by absolute convergence. Convolving the bound for
\(\mu_{X_n}^-\) with \(P_1\) gives the same estimate. Since
\(|\mu_{X_n}|=\mu_{X_n}+2\mu_{X_n}^-\) and \(P_1\) has a
positive minimum on \([-1,1]\), we get \eqref{ph:local} uniformly
for \(\mu_{X_n}\). By compactness on bounded intervals, followed
by a diagonal extraction, some subsequence converges against every
continuous compactly supported function to a measure \(\mu\).
It inherits both bounds, by enlarging the unit intervals slightly
for the variation estimate and adding a common positive density
\(C'\log(2+|t|)\) for the lower bound. The weighted tail
\[
 \int_{|t|>R}\frac{d|\mu_{X_n}|(t)}{1+t^2}
                  \ll \frac{\log(2+R)}{R}\qquad(R\ge1)
\]
follows by summing over unit intervals. Thus for \(x>1/2\) we
can take the limit in \eqref{ph:poisson}, obtaining
\eqref{ph:identity} from \eqref{ph:series}.
\end{proof}

\subsection{Recovering all truncations from one sequence}

Put
\[
 K_X(y)=\frac{1-\cos(Xy)}{\pi X y^2},\qquad K_X(0)=\frac{X}{2\pi}.
\]
This kernel is nonnegative, has integral one and has Fourier
transform \((1-|u|/X)_+\).

\begin{lemma}\label{ph:all}
If \(\mu\) satisfies \eqref{ph:local}--\eqref{ph:identity}, then
for every \(X>0\)
\begin{equation}\label{ph:fejer}
 S_X=K_X*g-\pi K_X*\mu,\qquad
 d\mu_X=\left(K_X*\mu+\frac{g-K_X*g}{\pi}\right)\,dt.
\end{equation}
If in addition \(d\mu^-(t)\ll\log(2+|t|)\,dt\), then
\eqref{ph:one} and the bound \eqref{ph:local} for \(\mu_X\) hold
uniformly for all real \(X\ge1\). In that case
\(\mu_X\to\mu\) against continuous compactly supported functions
and on bounded intervals whose endpoints are not atoms of \(\mu\).
\end{lemma}

\begin{proof}
For fixed \(X\) convolve \eqref{ph:identity} with \(K_X\) in
the variable \(t\). For \(x>1/2\) the series is absolutely
convergent, so we obtain
\[
 P_x*(K_X*g-\pi K_X*\mu)(t)=\Re D_X(x+it).
\]
The changes of order are justified by \eqref{ph:local} and the
quadratic decay of both kernels. In detail, \(K_X*|\mu|\) is
\(O_X(\log(2+|t|))\) by summing over unit intervals, as is
\(K_X*|g|\), and these bounds are integrable against each translate
of \(P_x\). Both sides are harmonic on \(x>0\), so equality persists
there. The boundary function inside the Poisson integral is
continuous by the same tail estimates. Letting \(x\downarrow0\)
proves \eqref{ph:fejer}.

For \(X\ge1\), the integral of \(K_X(y)\log(1+|y|)\) is bounded
uniformly, by \(K_X(y)\le 2/(\pi Xy^2)\) away from zero and the
unit mass. With the assumed bound on \(\mu^-\), the first formula
in \eqref{ph:fejer} gives
\[
 S_X(t)\le (K_X*|g|)(t)+\pi(K_X*\mu^-)(t)
                         \ll\log(2+|t|).
\]
The variation estimate and the compactness argument of
Lemma~\ref{ph:measure} now apply to every sequence \(X\to\infty\).
Uniqueness identifies every subsequential limit, which proves
convergence for all \(X\). For convergence on intervals add a
common measure \(C''\log(2+|t|)\,dt\) to \(\mu_X\) and \(\mu\).
The resulting measures are positive and the extra measure gives
zero mass to endpoints.
\end{proof}

Fix \(a\in\R\) with \(\mu(\{a\})=0\), and write \(M(t)\)
for the right continuous cumulative mass from \(a\) to \(t\),
namely \(\mu((a,t])\) for \(t\ge a\) and \(-\mu((t,a])\) for
\(t<a\). Under \eqref{ph:one}, \eqref{ph:ratio} and
Lemma~\ref{ph:all} give
\begin{equation}\label{ph:limit}
 \lim_{X\to\infty} C_X
   =\left|\int_{\R}p(t)e^{2\pi i M(t)}\,dt\right|.
\end{equation}
Indeed, division by \(\Theta_X(a)\) preserves the modulus.
The normalized phases converge away from the countable set of
atoms, and \(p\) is an integrable majorant.

To verify \eqref{ph:sample}, use \eqref{ph:ratio} and the uniform
variation estimate on unit intervals to get
\[
 \int_\R |(p\Theta_X)'(t)|\,dt
       \le\int_\R |p'(t)|\,dt+2\pi\int_\R p(t)\,d|\mu_X|(t)
       \ll 1\qquad(X\ge1).
\]
On each interval of length \(1/N\) the quadrature error is at
most \(1/N\) times the integral of this absolute derivative
there. The omitted sample tails have total modulus bounded by
\(2\int_N^\infty p(t)\,dt\). Both errors tend to zero without a
restriction on the relative rates of \(N\) and \(X\).

\subsection{Integer masses and a canonical product}

\begin{proof}[Proof of Theorem~\ref{ph:main}]
Since \(p\) is strictly positive with integral one,
\eqref{ph:limit} is one precisely when \(e^{2\pi iM(t)}\)
is constant almost everywhere. Right continuity gives constancy
everywhere, and \(M(a)=0\) fixes the constant to be one.
Thus \(M\) is integer valued. Its variation on a compact interval
is finite. Each nonzero jump has absolute value at least one,
so there are only finitely many such jumps there. After subtracting
the jumps the remaining continuous integer valued function is
constant. No jump can be negative because \(\mu^-\) is absolutely
continuous. We conclude that the limit is one exactly when
\begin{equation}\label{ph:integer}
 \mu=\sum_{\gamma} m_\gamma\delta_\gamma,\qquad
                    m_\gamma\in\Z_{>0},
\end{equation}
allowing the empty measure.

Suppose \eqref{ph:integer} holds. The estimate \eqref{ph:local}
gives a total mass \(O((1+R)\log(2+R))\) on \([-R,R]\).
In particular \(\sum_{\gamma\ne0}m_\gamma/\gamma^2<\infty\).
With \(m_0=0\) when there is no atom at zero, form
\begin{equation}\label{ph:product}
 B(z)=z^{m_0}\prod_{\gamma\ne0}
  \left(\left(1-\frac{z}{i\gamma}\right)
            \exp\!\left(\frac{z}{i\gamma}\right)\right)^{m_\gamma}.
\end{equation}
The product converges normally and has order at most one.
Indeed, for \(|z|=R\ge2\) the logarithms of the moduli of the
individual factors before taking powers are bounded above by
\(O(R/|\gamma|)\) for \(0<|\gamma|\le2R\) and
\(O(R^2/\gamma^2)\) for \(|\gamma|>2R\).
Summing with multiplicities by \eqref{ph:local} gives the bound
\(O(R\log^2(2+R))\) for \(\log^+|B(z)|\).
The product satisfies
\[
 B(z)=(-1)^{m_0}\overline{B(-\bar z)},\qquad
 \Re\frac{B'}{B}(x+it)=
  \sum_{\gamma}\frac{m_\gamma x}{x^2+(t-\gamma)^2}
                       \qquad(x>0).
\]
The exponential corrections in \eqref{ph:product} have purely
imaginary logarithmic derivatives. By \eqref{ph:identity},
\(Q'/Q-B'/B\) is holomorphic with zero real part on \(x>1/2\).
It is therefore a constant \(ib\) with \(b\in\R\). Integration
gives \(Q(z)=c e^{ibz} B(z)\) there, \(c\ne0\). This provides
the entire continuation and \eqref{ph:reflection} with
\(\varepsilon=(-1)^{m_0}c/\bar c\).

Conversely, assume \(\mathcal H\). Hadamard factorization gives
\(Q(z)=c e^{\lambda z} B(z)\), where \eqref{ph:product} is
formed with the actual zero multiplicities. The reflection law
forces \(\Re\lambda=0\). Thus the zero counting measure satisfies
\eqref{ph:identity}. Taking \(x=1\) there and using positivity,
\eqref{ph:series} and \eqref{ph:unit} gives \eqref{ph:local}.
By uniqueness this is the measure in \eqref{ph:limit}, so the
limit is one. The argument from \(\mathcal H\) to the existence
of this positive measure uses no upper bound on the truncations.
\end{proof}

\subsection{Removing the upper bound}

\begin{proof}[Proof of Theorem~\ref{ph:two}]
Suppose first that \(\liminf N_X=0\), and choose a sequence of
lengths tending to infinity along which \(N_X\to0\). Regard
\(d\nu_X(u)=(1+u^2)^{-1}d\mu_X(u)\) as a signed measure on
the one point compactification of \(\R\), assigning zero mass
to infinity. Its negative mass is \(N_X\), and its signed total
mass is \(\pi(P_1*\mu_X)(0)\), bounded by \eqref{ph:poisson}.
Hence the total variations are bounded along the sequence.
Passing to a subsequence, we have a positive weak limit of the form
\[
     \frac{d\mu(u)}{1+u^2}+b\,\delta_\infty,\qquad b\ge0.
\]
Here \(\mu\) is a positive Radon measure on \(\R\).
For \(x>1/2\) and fixed \(t\), the function
\(u\mapsto x(1+u^2)/(x^2+(t-u)^2)\) is continuous on the
compactification with value \(x\) at infinity. Taking limits
in \eqref{ph:poisson} therefore gives
\[
 \Re\frac{Q'}{Q}(x+it)=\pi(P_x*\mu)(t)+bx.
\]
At \(t=0\) the left side divided by \(x\) tends to zero as
\(x\to\infty\) by \eqref{ph:series}--\eqref{ph:unit}. Positivity
forces \(b=0\). We have \eqref{ph:identity}, and \(x=1\) gives
\eqref{ph:local} as before.

Since \(\mu\ge0\), Lemma~\ref{ph:all} gives \eqref{ph:one}
for all \(X\ge1\), and hence the existence of \(\lim C_X\).
Moreover,
\[
 (S_X-g)_+\le |K_X*g-g|.
\]
The right side tends pointwise to zero by the approximate identity
property and the logarithmic bound on \(g\). Indeed, the integral
over \(|y|>\eta\) for fixed \(\eta>0\) is \(O_{t,\eta}(X^{-1})\)
by the bound for \(K_X(y)\). The right side is bounded uniformly
in \(X\ge1\) by \(O(\log(2+|t|))\). Dominated convergence in
\eqref{ph:negative} proves \(N_X\to0\).

Consequently condition (3) implies \(\mathcal H\) by
Theorem~\ref{ph:main}. If \(\mathcal H\) holds, Hadamard factorization
supplies the positive measure directly as above, so the same
argument gives \(N_X\to0\) and \(C_X\to1\). This proves (2),
which implies (3) by nonnegativity.
\end{proof}

\subsection{The conductor and a nonintegral mass}

\begin{corollary}\label{ph:conductor}
Suppose that \(Q=UF_0\) satisfies \(\mathcal H\) for the original
choice of \(U\). If \(U\) is replaced
by \(e^{dz}U\), \(d\in\R\), the limit of \(C_X\) becomes
\(e^{-d^2}\). In particular, if all other factors are known, at
most one positive conductor can yield the limit one under
\eqref{ph:one}.
\end{corollary}

\begin{proof}
For the original normalization, the proof of
Theorem~\ref{ph:main} gives
\(\Theta_X(t)/\Theta_X(a)\to1\) almost everywhere for a fixed
\(a\) outside the atoms. The additional factor multiplies
\(\Theta_X(t)\) by \(e^{2idt}\). Dominated convergence and
the Gaussian integral give
\[
 \left|\int_{\R}p(t)e^{2idt}\,dt\right|=e^{-d^2}.
\]
Replacing the conductor \(q\) by \(q'\) in \(q^{s/2}\) gives
\(d=\tfrac12\log(q'/q)\) up to a constant factor in the completion,
which does not affect the modulus.
\end{proof}

\begin{example}\label{ph:fractional}
Let \(\alpha>0\) be nonintegral, take \(U(z)=e^{\alpha z/2}\)
and set \(F_0(z)=(1-e^{-z})^\alpha\), using the power series for
\(\log(1-e^{-z})\) on \(\Re z>0\). Then
\(D(z)=-\alpha\sum_{j\ge1}e^{-jz}\) and
\[
 d\mu_X(t)=\frac{\alpha}{2\pi}
     \left(1+2\sum_{1\le j<X}(1-j/X)\cos(jt)\right)\,dt .
\]
For integer \(X\) the parenthesis is the periodic Fej\'er kernel
\(X^{-1}|\sum_{j=0}^{X-1}e^{ijt}|^2\). Between consecutive
integers it interpolates linearly in \(1/X\), hence stays
nonnegative. In particular \(S_X(t)\le\alpha/2\) and \(N_X=0\)
for all \(X\ge1\). The kernels have integral \(2\pi\) per period
and tend uniformly to zero away from \(2\pi\Z\). Thus the limit
measure is \(\alpha\sum_{k\in\Z}\delta_{2\pi k}\).
Its masses are not integers, so \eqref{ph:limit} is strictly less
than one. Indeed \(Q\) has a branch point at \(0\). This Dirichlet
series exhibits the obstruction left by \eqref{ph:one} even
when the negative mass vanishes identically.
\end{example}
\section{Further questions}\label{qu:section}

Two extensions would be particularly useful.

First, for a genus two curve one can ask for a direct proof of
\eqref{in:test} from the point counts. Theorem~\ref{in:curve}
and the reverse implication of Theorem~\ref{in:counts} already
give this estimate using the companion paper. A proof using only
the counts and the known analytic continuation would give another
route to Theorem~\ref{in:curve}. For the curve of
Section~\ref{ex:section}, Proposition~\ref{pc:correction} specifies
the exact correction at the origin. Even at a single fixed
interval, the required bound involves cancellations between
different primes. The separate Weil bounds in \eqref{pc:tail}
control only the discarded powers.

Second, let $Y/k$ be an abelian variety of arbitrary dimension.
For an odd tensor degree the arithmetic estimate for an actual
summand in Section~\ref{ar:section} has no constant term.
Corollary~\ref{sf:general} reduces the zero statement to
meromorphic continuation and reflection for that summand and its
dual. In even degree the same reduction gives a completed quotient
with exponent $m_K$. In either parity, when a functional equation
is unavailable, one can instead try to prove \eqref{ph:criterion}
with the proposed conductor. The integer mass condition in the
proof of Theorem~\ref{ph:main} describes the remaining difficulty.

For example, consider three surfaces over a totally real field and
the tensor of their three first cohomology groups. Its rank is $64$.
When two of them coincide, the decomposition \eqref{cu:tensor}
places it in Theorem~\ref{cu:main}. For three unrelated surfaces
there is no repeated pair on which to make that decomposition.
The estimate \eqref{ar:triangle} still applies, with $m_K=0$.
A continuation and reflection theorem for this tensor, or the
phase limit with all local factors included, would suffice.

I invite further work on the continuation problem for other tensor
constructions and on direct estimates for the phase average.

\subsection*{Use of AI}
OpenAI Codex assisted throughout the research and preparation of this
paper, including the derivation and checking of the analytic criteria,
the arithmetic descent, the local and global arguments for the tensor
factors, the point count calculations and the writing of the text.

\par\bigskip
\begingroup
\small
\noindent\textsc{Version record.} On 21 December 2026 at 09:00:40~UTC,
Sectigo issued an RFC~3161 timestamp for the following SHA-256 digest
of the first draft PDF. See \texttt{anc/version-record.json} in the source archive for the signed response.\par
\smallskip
\noindent\texttt{6d2b27b44aaa4e862800bf600ee7e24986deb84176c16ebddbca8458e270812c}\par
\endgroup

\clearpage
\pdfbookmark[1]{Version history and related work}{versions-and-related-work}
\begingroup
\begin{center}
 {\large\bfseries Version history and related work}\par
 \smallskip
 {\small 27 December 2026}
\end{center}

\noindent\textbf{Original drafts.}
The first draft stated Theorems~\ref{in:curve} and~\ref{in:product}.
The second clarified in the abstract which continuation theorems
enter the two proofs.
Sectigo issued the following RFC~3161 timestamps for the original PDFs.
The times are in UTC. Each digest is SHA-256.
\par\medskip
\noindent\textit{First draft}\hfill 21 December 2026, 09:00:40\par
\noindent{\small\texttt{6d2b27b44aaa4e862800bf600ee7e24986deb84176c16ebddbca8458e270812c}}\par
\smallskip
\noindent\textit{Second draft}\hfill 23 December 2026, 07:48:59\par
\noindent{\small\texttt{1adfd26e2ed690b41c404f76c7827f8aa800bd955c5e6de5ec82de095a3180fe}}\par

\medskip
\noindent\textbf{Verification.}
The source archive includes \texttt{anc/version-record.json} with the
signed responses and digests for both original PDFs and their two source
archives. This submission adds the present note and was recompiled,
so its digest differs from those above. With Python, OpenSSL and
\texttt{certifi} installed, run the following command from the extracted
source directory to check all four signatures, times and digests offline.
\par\smallskip
\noindent\quad\texttt{python anc/verify\_timestamp.py}\par
\smallskip
\noindent To check original files against the signed digests, append
their paths to the command.

\medskip
\noindent\textbf{Related work.}
OpenAI, \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/paper.pdf}{\emph{The Birch and Swinnerton-Dyer conjecture
for abelian varieties over number fields}}, Paper~VII, 25~December~2026,
\href{https://github.com/openai/math/commit/5fb5af031f96140e0879663415a68e2969072960}{revision \texttt{5fb5af031f96}}.
Both PDF timestamps above precede the opening of
\href{https://github.com/openai/math/pull/11}{\texttt{openai/math} pull request~\#11}
on 27~December~2026 at 07:08:38~UTC.

\smallskip
Paper~VII's \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex\#L6835-L6854}{proposition on reflection of zeros} treats pairs of meromorphic completions
satisfying a functional equation. Its \href{https://github.com/openai/math/blob/5fb5af031f96140e0879663415a68e2969072960/preprints/The-Birch-and-Swinnerton-Dyer-conjecture-for-abelian-varieties-over-number-fields-December-25-2026/build/main.tex\#L6856-L6866}{example for surfaces} uses the theorem
of Boxer, Calegari, Gee and Pilloni to place every zero for $H^w$
of an abelian surface over a totally real number field on
$\Re s_{\rm ar}=(w+1)/2$, in every degree. This agrees with
the zero locations in Theorems~\ref{in:curve} and~\ref{in:product}
for a single untwisted surface. In degree one the same conclusion
holds for a curve of genus two via its Jacobian.

Reflection alone allows poles on the critical line.
Lemma~\ref{an:boundary} here bounds the real part of the negative
logarithmic derivative to exclude such poles. Theorem~\ref{in:curve}
gives entireness in degree one. For a product of two surfaces,
Theorem~\ref{in:product} uses Goel's continuation theorem and
gives entireness after division by the completed Dedekind zeta
function raised to the multiplicity of the invariants.
\par

\endgroup
\end{document}